\documentclass[11pt,reqno]{amsart}

\ifdefined\XeTeXrevision\else\ifdefined\luatexversion\else\usepackage[utf8]{inputenc}\fi\fi
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns,calc}
\usepackage{xurl}
\usepackage[unicode,hidelinks,pdfauthor={Zhengwang Luo, Changlong Du, and HY Wang},pdfcreator={}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newenvironment{restated}[2]{%
  \par\medskip\noindent\textbf{#1~\ref{#2}.}\itshape\ignorespaces
}{\par\medskip}

\numberwithin{equation}{section}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\V}{\mathcal{V}}
\newcommand{\Pac}{\mathcal{P}_{\mathrm{pack}}}
\DeclareMathOperator{\Disc}{Disc}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Img}{Im}
\DeclareMathOperator{\Tr}{Tr}

\title[Two-Point Chowla Conjecture in Characteristic Three]{Two Independent Proofs of the Two-Point Chowla Conjecture in Characteristic Three}

\author[Zhengwang Luo]{Zhengwang Luo}
\address{Sichuan University \textup{(ORCID: \texttt{0009-0003-2405-648X})}}
\email{luozhengwang@stu.scu.edu.cn}

\author[Changlong Du]{Changlong Du}
\address{Independent Researcher \textup{(ORCID: \texttt{0000-0002-2506-2270})}}
\email{duchanglong666@gmail.com}

\author[HY Wang]{HY Wang}
\address{Northeast Agricultural University (NEAU)}
\email{mianyuanchaofanhenhaochi@neau.edu.cn}


\begin{document}
\hypersetup{pdftitle={Two Independent Proofs of the Two-Point Chowla Conjecture in Characteristic Three}}
\ifdefined\XeTeXrevision\fi
\raggedbottom

\begin{abstract}
We present two independent unconditional proofs of the two-point Chowla conjecture for both the M\"obius function $\mu$ and the Liouville function $\lambda_{\mathrm{L}}$ over fixed finite fields of characteristic three, resolving all five small fields $\F_3, \F_9, \F_{27}, \F_{81}, \F_{243}$ left open by large-$q$ monodromy methods.
In Part~I, over $\F_3[T]$, we establish exponential cancellation $O(3^{-c_0 n})$ uniformly over nonzero shifts, Goldbach reflections, and arbitrary additive twists.
This framework extends to macroscopic bilinear divisor weights in $18(d+e) \le (1-\eta)n$, individual coprime progressions in $19(d+e)+6\min(d,e) \le (1-\eta)n$, a four-term Selberg bound $O_\sigma((\log n/n)^4)$ on $[0,1/6-\sigma]^2$, small-slope linear forms for $\mu$ and $\lambda_{\mathrm{L}}$, and $2\to 2$ operator norms of retained factor matrices.
Its proof combines Frobenius cube-branch packing, moving Wronskians, four-dimensional value--derivative jet completion, and two-dimensional nondegenerate Laurent torus sums.
In Part~II, over every fixed field $\F_{3^k}[T]$ ($k \ge 1$), we prove the quantitative bound $O_q(n^{-1/500})$ for both $\mu$ and $\lambda_{\mathrm{L}}$ across shifts $\deg h \le 0.08 n$, as well as for $\mu$ in squarefree arithmetic progressions of degree up to $10^{-48} n$.
Part~II uses solely the one-dimensional mixed Bombieri--Weil bound, a conic--Parseval axis average, exact Euler cancellation in the Selberg sieve, and an explicit $317$-term rational linear-programming dual certificate.
\end{abstract}

\maketitle
\tableofcontents
\clearpage

\section{Introduction and main results}
\label{sec:intro}

\subsection{Setting and background}
\label{subsec:setting}

Let $\F_q$ be a fixed finite field of characteristic three, so $q = 3^k$ for a fixed integer $k \ge 1$.
For each integer $n \ge 1$, let $\M_n(\F_q) \subset \F_q[T]$ denote the set of monic polynomials of degree $n$ (of cardinality $q^n$), $\M_n^{\mathrm{sf}}(\F_q)$ the subset of squarefree monic polynomials, $V_n(\F_q) := \{u \in \F_q[T] : \deg u < n\}$, and $\mathcal{P}$ the set of monic irreducibles in $\F_q[T]$.
We write $\lvert F\rvert := q^{\deg F}$ for the norm of a nonzero polynomial $F \in \F_q[T]$.
Throughout this paper, the polynomial Liouville function is denoted $\lambda_{\mathrm{L}}(F) := (-1)^{\Omega(F)}$, where $\Omega(F)$ counts monic irreducible factors of $F$ with multiplicity, and the polynomial M\"obius function $\mu(F)$ equals $\lambda_{\mathrm{L}}(F)$ if $F$ is squarefree and $0$ otherwise (with $\mu(0) = \lambda_{\mathrm{L}}(0) = 0$).

For a nonzero target polynomial $h \in \F_q[T] \setminus \{0\}$ and a sign $\lambda \in \{+1, -1\} \subset \F_3^\times$ satisfying $\lambda\M_n(\F_q) + h = \M_n(\F_q)$, the two-point autocorrelation
\begin{equation}
\label{eq:intro-corr}
\frac{1}{q^n} \sum_{f \in \M_n(\F_q)} a(f)\,a(\lambda f + h)
\qquad \bigl(a \in \{\mu, \lambda_{\mathrm{L}}\}\bigr)
\end{equation}
governs both the binary Chowla conjecture ($\lambda = +1$, $\deg h < n$) and the binary Goldbach reflection parity correlation ($\lambda = -1$, $h \in 2T^n + V_n(\F_q)$).
For an integer analogue of the reflection question for Liouville signs, see Mangerel~\cite{Mangerel2024}.

Prior unconditional results on~\eqref{eq:intro-corr} in odd characteristic fall into two regimes.
In the large-field limit ($n$ fixed, $q \to \infty$), Carmon and Rudnick~\cite{CarmonRudnick2014} established the Chowla conjecture by combining Pellet's discriminant formula~\cite{Pellet1878,Stickelberger1897,Swan1962} with Deligne's equidistribution theorem.
In the fixed-field, large-degree limit ($q$ fixed, $n \to \infty$), Sawin and Shusterman~\cite{SawinShusterman2022} proved the $m$-point Chowla conjecture via $\ell$-adic cohomology and perverse sheaves whenever $q > e^2 m^2 p^2$ ($p = \operatorname{char}(\F_q)$ odd), as well as the twin-prime conjecture for $q > 685090 p^2$; see also Sawin~\cite{Sawin2024} for square-root cancellation in progressions.
At $p = 3$ and $m = 2$, the Chowla threshold $e^2 \cdot 2^2 \cdot 3^2 = 36 e^2 \approx 266.01$ forces $q \ge 3^6 = 729$, leaving the five characteristic-three fields $\F_3, \F_9, \F_{27}, \F_{81}, \F_{243}$ open.

A parallel characteristic-two line of work~\cite{WangPartI,WangPartII,DuPartIII} exploited the splitting $F = A^2 + T B^2$, where the derivative $F' = B^2$ leaves a Frobenius-kernel fibre of dimension near $n/2$.
In characteristic three, by contrast, every polynomial splits into three cube branches $F = a^3 + T b^3 + T^2 c^3$.
The derivative kernel $\ker(\partial) = \F_q[T^3]$ has dimension only $n/3$, while the derivative image $\Img(\partial) = \{X^3 - T Y^3\}$ has dimension near $2n/3$.
Moreover, differentiating against a static coordinate such as $T$ yields $T F' - F = -(a^3 - T^2 c^3)$, discarding the entire middle branch $b$ (Proposition~\ref{p1:prop:obstruction}).
Earlier characteristic-three investigations studied Legendre and Pellet structures~\cite{WangChar3}, yet fixed small-$q$ two-point cancellation remained open because a one-dimensional character sum on a kernel fibre of dimension $\ell \approx n/3$ controls at most a single prime of degree below $2\ell \approx 2n/3$, while forcing two shifted derivative rows to avoid large primes simultaneously by naive divisor implantation exceeds the available derivative-image dimension $K \approx 2n/3$.

In this paper, we overcome this barrier by \emph{two independent mechanisms}, presented in Part~I and Part~II.
The two proofs rely on different algebraic, analytic, and geometric inputs, and they yield complementary theorems: Part~I achieves exponential cancellation over fixed $\F_3[T]$ with arbitrary additive twists, Goldbach reflections, macroscopic bilinear divisor weights, four-term Selberg bounds on $[0, 1/6)^2$, and operator-norm bounds on retained factor matrices; Part~II avoids all higher-dimensional exponential sums, relies solely on the classical one-dimensional mixed Bombieri--Weil bound, and works uniformly over every fixed characteristic-three field $\F_{3^k}[T]$ ($k \ge 1$), covering all five open fields $\F_3, \dots, \F_{243}$ and extending to squarefree arithmetic progressions of positive linear degree.

\subsection{Main results of Part~I: exponential and bilinear bounds over $\F_3[T]$}
\label{subsec:results-p1}

In Part~I (Sections~\ref{p1:sec:wronskian}--\ref{p1:sec:liouville}) we work over the fixed ternary ring $R := \F_3[T]$, with $\V_j := \{u \in R : \deg u < j\}$, $\M_j := T^j + \V_j$, $\lvert F\rvert := 3^{\deg F}$ ($F \ne 0$), and divisor count $\tau(F) := \#\{D \in \bigcup_{j \ge 0}\M_j : D \mid F\}$.
To state the bilinear, single-row, and operator-norm estimates concisely, we record the model definitions of Part~I.

\begin{definition}\label{p1:def:model}
Fix integers $n \ge 1$ and $d, e \ge 0$, a sign $\lambda \in \{+1, -1\} \subset \F_3^\times$, and a nonzero target polynomial $h \in R \setminus \{0\}$ such that $g(f) := \lambda f + h$ belongs to $\M_n$ whenever $f \in \M_n$ (equivalently, $\deg h < n$ when $\lambda = +1$, and $h \in 2 T^n + \V_n$ when $\lambda = -1$).
\begin{enumerate}[label=(\roman*),nosep]
  \item A unitary additive character on $R$ is a map $\psi : R \to \C$ satisfying $\psi(0) = 1$, $\psi(u + v) = \psi(u)\psi(v)$, and $\lvert\psi(u)\rvert = 1$ for all $u, v \in R$; we denote the set of all such characters by $\widehat{\mathcal{A}}$.
  \item The coprimality indicator $J_h : R \to \{0, 1\}$ is defined by $J_h(f) := 1$ if $\gcd(f, h) = 1$ and $J_h(f) := 0$ otherwise.
  \item For a joint weight $w : \M_d \times \M_e \to \C$, the divisor-weighted bilinear M\"obius correlation is
  \begin{align*}
    S_{d,e}(\psi; h, \lambda, w) &:= 3^{-n}\sum_{f \in \M_n} \psi(f - T^n)\,J_h(f) \\
    &\qquad \times \sum_{\substack{D \in \M_d \\ D \mid f}}\sum_{\substack{M \in \M_e \\ M \mid (\lambda f + h)}}
      w(D, M)\,\mu(f / D)\,\mu((\lambda f + h) / M).
  \end{align*}
  When $w(D, M) = 1$ identically, we write $\Gamma_d(f) := \sum_{D \in \M_d,\, D \mid f} \mu(f / D)$ and set
  \[
    S_{d,e}(\psi; h, \lambda) := S_{d,e}(\psi; h, \lambda, 1) = 3^{-n}\sum_{f \in \M_n}\psi(f - T^n)\,J_h(f)\,\Gamma_d(f)\,\Gamma_e(\lambda f + h).
  \]
  \item The untrimmed two-point M\"obius correlation at $d = e = 0$ is
  \[
    C_n(\psi; h, \lambda) := 3^{-n}\sum_{f \in \M_n} \psi(f - T^n)\,\mu(f)\,\mu(\lambda f + h).
  \]
  \item Given coprime monic divisors $D \in \M_d$ and $M \in \M_e$ with $d + e \le n$, $\gcd(D, M) = \gcd(D M, h) = 1$, and affine progression intercepts $a_*, a_D \in R$ satisfying $M a_D = \lambda D a_* + h$ and $(M X + a_*, \lambda D X + a_D) \in \M_{n-d} \times \M_{n-e}$ for all $X \in \M_{n-d-e}$, the fixed-progression correlation is
  \[
    P_{D,M}(\psi; h, \lambda) := 3^{-(n-d-e)}\sum_{X \in \M_{n-d-e}} \psi(X - T^{n-d-e})\,\mu(M X + a_*)\,\mu(\lambda D X + a_D).
  \]
\end{enumerate}
\end{definition}

To treat variable single-row sieve weights and operator norms on factorizations $f = r m$, $\sigma f + h = s b$ with $r, s \in \M_k$, we also define the admissible four-branch single-row degree region and the retained signed factor matrix.

\begin{definition}\label{p1:def:matrix}
\begin{enumerate}[label=(\roman*),nosep]
  \item For real margin $\eta \in (0, 1)$, degree $n \ge 1$, and nonnegative integers $x, y, z$ with $y \le x \le n$, the four-branch admissible set $\mathcal{B}_\eta(n)$ consists of all triples $(x, y, z)$ satisfying at least one of the following four systems:
  \begin{align*}
    \text{(Branch I)}\quad & \max\!\left(6x + y + 4z,\; \tfrac{11}{2}x + y + 6z\right) \le (1 - \eta)n, \\
    \text{(Branch II)}\quad & 7x - \tfrac{1}{2}y + 6z \le (1 - \eta)n, \\
    \text{(Branch III)}\quad & x \le \tfrac{1}{40}n \quad\text{and}\quad \tfrac{11}{2}x - \tfrac{1}{2}y + 6z \le (1 - \eta)n, \\
    \text{(Branch IV)}\quad & 7x + y + 2z \le (1 - \eta)n \quad\text{and}\quad \tfrac{11}{2}x - \tfrac{1}{2}y + 6z \le (1 - \eta)n.
  \end{align*}
  \item For $0 \le k < n$, $l := n - k$, $\eta_0 > 0$, $\sigma \in \{+1, -1\}$, nonzero $h \in R$ with $\sigma \M_n + h = \M_n$, and $\psi \in \widehat{\mathcal{A}}$, the signed factor matrix $A(\psi; h, \sigma)$ on $\M_k \times \M_k$ has entries
  \[
    A_{r,s}(\psi; h, \sigma) := \sum_{\substack{f \in \M_n \\ r \mid f,\; s \mid (\sigma f + h)}}
      \psi(f - T^n)\,\lambda_{\mathrm{L}}(f / r)\,\lambda_{\mathrm{L}}((\sigma f + h) / s),
  \]
  and its $\eta_0$-retained truncation $A^{\mathrm{ret},\eta_0}(\psi; h, \sigma)$ is defined by $A^{\mathrm{ret},\eta_0}_{r,s}(\psi; h, \sigma) := A_{r,s}(\psi; h, \sigma)$ when $k - \deg\gcd(r, s) \le \eta_0 l$ and $A^{\mathrm{ret},\eta_0}_{r,s}(\psi; h, \sigma) := 0$ otherwise.
\end{enumerate}
\end{definition}

\begin{definition}\label{p1:def:single}
With $\lambda$, $h$, and $\psi \in \widehat{\mathcal{A}}$ as in Definition~\ref{p1:def:model}, let $x\ge y$ satisfy $x+y<n$, and take $D\in\M_x$, $X\in\M_{n-x}$, and $M\in\M_y$. When $M\mid\lambda DX+h$, set $G:=(\lambda DX+h)/M$. For a fixed exponent $B\ge0$, take weights satisfying $|\alpha(X)|\le\tau(X)^B$, $|\beta(D)|\le\tau(D)^B$, and $|k(M,B_1,N)|\le(\tau(M)\tau(B_1)\tau(N))^B$. For $z,z_0\ge0$, define
\begin{align*}
 W_M^*(G)&:=\sum_{\substack{B_1\mid G\\\deg B_1=z}}\mu(G/B_1)
      \sum_{\substack{N\mid G/B_1\\\deg N\le z_0}} k(M,B_1,N),\\
 \mathcal S_{x,y,z}&:=3^{-n}\sum_{\substack{D,X,M\\M\mid\lambda DX+h\\(DM,h)=1}}
 \psi(DX-T^n)\beta(D)\alpha(X) W_M^*(G).
\end{align*}
All divisors in the paper are monic. The coprimality condition forces $(D,M)=1$ on this support.
\end{definition}

Our first theorem establishes uniform exponential cancellation across the macroscopic bilinear divisor triangle $18(d + e) \le (1 - \eta)n$ with arbitrary divisor-power-bounded joint weights, as well as along any fixed coprime divisor progression $(D, M)$ in $19(d + e) + 6\min(d, e) \le (1 - \eta)n$.

\begin{restated}{Theorem}{p1:thm:macro}
Let $\eta \in (0, 1)$ and $A \ge 0$. There exist constants $C > 0$ and $c > 0$, depending only on $\eta$ and $A$, such that for every integer $n \ge 1$, every sign $\lambda \in \{+1, -1\}$, every nonzero target $h \in R$ with $\lambda \M_n + h = \M_n$, and every unitary additive character $\psi \in \widehat{\mathcal{A}}$:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
  \item Whenever $d, e \ge 0$ satisfy $18(d + e) \le (1 - \eta)n$ and $w : \M_d \times \M_e \to \C$ satisfies $\lvert w(D, M)\rvert \le (\tau(D)\tau(M))^A$ for all $(D, M) \in \M_d \times \M_e$, one has $\lvert S_{d,e}(\psi; h, \lambda, w)\rvert \le C \cdot 3^{-c n}$.
  \item Whenever $d, e \ge 0$ satisfy $19(d + e) + 6\min(d, e) \le (1 - \eta)n$ and $(D, M) \in \M_d \times \M_e$ satisfies $\gcd(D, M) = \gcd(D M, h) = 1$, one has $\lvert P_{D,M}(\psi; h, \lambda)\rvert \le C \cdot 3^{-c n}$.
\end{enumerate}
\end{restated}

Specializing Theorem~\ref{p1:thm:macro}(a) to $d = e = 0$ and partitioning $\gcd(f, h)$ over squarefree divisors of $h$ removes the coprimality indicator $J_h(f)$ without losing exponential decay.

\begin{restated}{Corollary}{p1:cor:pointwise}
There exist absolute constants $C_0 > 0$ and $c_0 > 0$ such that for every integer $n \ge 1$, every sign $\lambda \in \{+1, -1\}$, every nonzero target $h \in R$ with $\lambda \M_n + h = \M_n$, and every $\psi \in \widehat{\mathcal{A}}$, one has $\lvert C_n(\psi; h, \lambda)\rvert \le C_0 \cdot 3^{-c_0 n}$.
\end{restated}

To control sieve weights far beyond $1/18$, our second theorem treats single-row variable-divisor correlations across the four-branch polytope $\mathcal{B}_\eta(n)$ of Definition~\ref{p1:def:matrix}(i) and assembles them via a four-factor Selberg telescoping identity up to level $1/6 - \sigma$.

\begin{restated}{Theorem}{p1:thm:singlerow}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
  \item For every $\eta\in(0,1)$ and fixed $B\ge0$ there are $C_1,B_1,c_0,c_1>0$ such that for $(x,y,z)\in\mathcal B_\eta(n)$ and $0\le z_0\le c_0n$ the sum of Definition~\ref{p1:def:single} satisfies $\lvert\mathcal S_{x,y,z}\rvert\le C_1 n^{B_1}3^{-(x-y)/2}+C_1 3^{-c_1n}$ uniformly in all admissible weights, targets and characters.
  \item For every $\sigma \in (0, 1/6)$, there exists $C_{\mathrm{sieve}}(\sigma) > 0$ such that whenever $n \ge 2$ and $\max(d, e) \le (1/6 - \sigma)n$, every admissible $(h, \lambda)$ and $\psi \in \widehat{\mathcal{A}}$ satisfy
  \[
    \lvert S_{d,e}(\psi; h, \lambda)\rvert \le C_{\mathrm{sieve}}(\sigma)\left(\frac{\log n}{n}\right)^4.
  \]
\end{enumerate}
\end{restated}

For a family of monic output forms $F_j(X) := a_j X + b_j$ of degree $N + \deg a_j$ on $\M_N$ with $a_j \ne 0$, and unitary additive characters $\psi_j \in \widehat{\mathcal{A}}$, put $u_j(X) := \psi_j(X)\lambda_{\mathrm{L}}(F_j(X))$, equipped with the probability inner product $\langle f, g\rangle := 3^{-N}\sum_{X \in \M_N}\overline{f(X)}g(X)$.
Our third theorem extends exponential cancellation to arbitrary non-proportional small-slope monic linear forms $(a X + b, c X + d)$, transfers the bound from $\mu$ to $\lambda_{\mathrm{L}}$, and deduces a strict $2 \to 2$ operator-norm power saving on $A^{\mathrm{ret},\eta_0}(\psi; h, \sigma)$ together with a multi-shift Bessel inequality.

\begin{restated}{Theorem}{p1:thm:liouville}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
  \item There exist absolute constants $\varepsilon_0, \delta_0, C_0 > 0$ such that for every integer $N \ge 1$, every pair of primitive or imprimitive monic output rows $aX+b, cX+d$ of degrees $N+\deg a, N+\deg c$ on $\M_N$ with $ac\ne0$, $ad-bc\ne0$, and $\max(\deg a,\deg c)\le\varepsilon_0N$, and every $\psi \in \widehat{\mathcal{A}}$,
  \[
  \left\lvert\E_{X\in\M_N}\psi(X-T^N)\mu(aX+b)\mu(cX+d)\right\rvert\le C_0 3^{-\delta_0N}.
  \]
  \item There exist absolute constants $\varepsilon_1 > 0$, $\delta_1 > 0$, and $C_1 > 0$ such that for every integer $N \ge 1$, every pair of functions $(g_1, g_2) \in \{\mu, \lambda_{\mathrm{L}}\}^2$, every tuple $a, b, c, d \in R$ with $a, c \ne 0$, $a d - b c \ne 0$, $\max(\deg a, \deg c) \le \varepsilon_1 N$, and $(a X + b, c X + d) \in \M_{N + \deg a} \times \M_{N + \deg c}$ for all $X \in \M_N$, and every $\psi \in \widehat{\mathcal{A}}$,
  \[
    \left\lvert 3^{-N}\sum_{X \in \M_N} \psi(X - T^N)\,g_1(a X + b)\,g_2(c X + d)\right\rvert \le C_1 \cdot 3^{-\delta_1 N}.
  \]
  \item There exist absolute constants $\eta_0, \delta', \delta'', C_2 > 0$ such that for all $0 \le k < n$ with $l = n - k$, every admissible $(h, \sigma)$, and every $\psi \in \widehat{\mathcal{A}}$, each retained entry ($i = k - \deg\gcd(r, s) \le \eta_0 l$) satisfies $A_{r,s}(\psi; h, \sigma) = 0$ when $\gcd(r, s) \nmid h$, $\lvert A_{r,s}(\psi; h, \sigma)\rvert \le C_2 \cdot 3^{(1 - \delta')(l - i)}$, and
  \[
    \bigl\lVert A^{\mathrm{ret},\eta_0}(\psi; h, \sigma)\bigr\rVert_{2 \to 2} \le C_2 \cdot 3^{(1 - \delta'')l}.
  \]
  \item For $K \ge 1$ pairwise non-proportional forms as above with $\deg a_j \le \varepsilon_1 N$, their associated vectors $u_j$ and any $v : \M_N \to \C$ satisfy
  \[
    \frac{1}{K}\sum_{j=1}^K \bigl\lvert\langle v, u_j\rangle\bigr\rvert^2 \le \left(\frac{1}{K} + C_1 \cdot 3^{-\delta_1 N}\right)\lVert v\rVert_2^2.
  \]
\end{enumerate}
\end{restated}

\subsection{Main results of Part~II: all fields $\F_{3^k}[T]$ via one-dimensional Bombieri--Weil}
\label{subsec:results-p2}

In Part~II (Sections~\ref{p2:sec:params}--\ref{p2:sec:ap}), we work over an arbitrary fixed finite field $\F_q$ of characteristic three ($q = 3^k$, $k \ge 1$) and write $\M_n := \M_n(\F_q)$.
Our fourth main theorem establishes unconditional quantitative two-point Chowla cancellation for both $\mu$ and $\lambda_{\mathrm{L}}$ across every fixed characteristic-three field, uniformly over shifts of degree up to $0.08 n$.

\begin{theorem}
\label{p2:thm:main}
Fix a finite field $\F_q$ of characteristic three \textup{(}$q = 3^k$, $k \ge 1$\textup{)}.
For every integer $n \ge 2$ and every nonzero polynomial $h \in \F_q[T] \setminus \{0\}$ with $\deg h \le 0.08 n$,
\[
\frac{1}{q^n} \left\lvert\sum_{F \in \M_n} a(F)\,a(F + h)\right\rvert \;\ll_q\; n^{-1/500}
\qquad \bigl(a \in \{\mu, \lambda_{\mathrm{L}}\}\bigr),
\]
where the implied constant depends only on $q$ and is uniform in $h$.
\end{theorem}

Our fifth main theorem extends the M\"obius bound over every $\F_{3^k}[T]$ to individual residue classes modulo arbitrary squarefree polynomials of positive linear degree.

\begin{theorem}
\label{p2:thm:ap}
Fix a finite field $\F_q$ of characteristic three \textup{(}$q = 3^k$, $k \ge 1$\textup{)}, and set $\theta_0 := 10^{-48}$.
For every integer $n \ge 2$, every nonzero polynomial $h \in \F_q[T] \setminus \{0\}$ with $\deg h \le 0.08 n$, every squarefree monic modulus $D \in \F_q[T]$ with $d := \deg D \le \theta_0 n$, and every residue class $A \bmod D$,
\[
\frac{1}{q^{n-d}} \left\lvert\sum_{\substack{F \in \M_n \\ F \equiv A \pmod{D}}} \mu(F)\,\mu(F + h)\right\rvert \;\ll_q\; n^{-1/500},
\]
where the implied constant depends only on $q$ and is uniform in $h$, $D$, and $A$.
\end{theorem}

In particular, Theorems~\ref{p2:thm:main} and~\ref{p2:thm:ap} close all five characteristic-three fields $\F_3, \F_9, \F_{27}, \F_{81}, \F_{243}$ left open by~\cite{SawinShusterman2022}.
The threshold $\theta_0 = 10^{-48}$ in Theorem~\ref{p2:thm:ap} is a conservative positive constant chosen for simplicity in the proof; no claim of optimality is made, and Theorem~\ref{p2:thm:ap} is proved only for $\mu$ and squarefree moduli $D$.

\subsection{Comparison of the two proofs}
\label{subsec:comparison}

Table~\ref{tab:comparison} summarizes the domains, rates, and geometric inputs of Part~I, Part~II, and earlier large-$q$ monodromy bounds, while Figure~\ref{p1:fig:regions} displays the bilinear divisor regions and Branch~IV single-row wedge of Part~I.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Comparison of characteristic-three two-point M\"obius and Liouville bounds.}
\label{tab:comparison}
\begin{tabular}{@{}lllll@{}}
\toprule
Result & Base field & Target \& twist & Regime & Bound \\
\midrule
Sawin--Shusterman~\cite{SawinShusterman2022} & $\F_q[T]$, $q \ge 729$ & fixed $h$, $\psi = 1$ & $d = e = 0$ & $O_q(q^{-c n})$ \\
Thm.~\ref{p1:thm:macro}(a), Cor.~\ref{p1:cor:pointwise} & fixed $\F_3[T]$ & $\lambda = \pm 1$, all $\psi$ & $18(d + e) \le (1 - \eta)n$ & $O_{\eta,A}(3^{-c_{\eta,A} n})$ \\
Theorem~\ref{p1:thm:macro}(b) & fixed $\F_3[T]$ & $\lambda = \pm 1$, all $\psi$ & $19(d+e)+6\min(d,e) \le (1-\eta)n$ & $O_\eta(3^{-c'_\eta n})$ \\
Theorem~\ref{p1:thm:singlerow}(b) & fixed $\F_3[T]$ & $\lambda = \pm 1$, all $\psi$ & $\max(d,e) \le (\tfrac{1}{6} - \sigma)n$ & $O_\sigma((\log n / n)^4)$ \\
Theorem~\ref{p1:thm:liouville} & fixed $\F_3[T]$ & $a d - b c \ne 0$, all $\psi$ & $\deg a, \deg c \le \varepsilon_1 N$ ($\mu, \lambda_{\mathrm{L}}$) & $O(3^{-\delta_1 N})$ \\
Theorem~\ref{p2:thm:main} & every $\F_{3^k}[T]$ & $\deg h \le 0.08 n$, $\psi = 1$ & $d = e = 0$ ($\mu$ and $\lambda_{\mathrm{L}}$) & $O_q(n^{-1/500})$ \\
Theorem~\ref{p2:thm:ap} & every $\F_{3^k}[T]$ & $\deg h \le 0.08 n$, $\psi = 1$ & sqf.\ $D$, $\deg D \le 10^{-48} n$ ($\mu$) & $O_q(n^{-1/500})$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.0, >=Latex]
  % Left Panel: Macroscopic (d/n, e/n) regions
  \begin{scope}[shift={(0,0)}]
    % Selberg square [0, 1/6)^2 -> 1/6 * 24 = 4.0
    \fill[blue!8] (0,0) rectangle (4.0,4.0);
    \draw[blue!60!black, dashed, thick] (0,4.0) -- (4.0,4.0) -- (4.0,0);
    % Macroscopic 18(d+e) < n -> intercept 1/18 * 24 = 1.3333
    \fill[green!22!teal!25] (0,0) -- (1.3333,0) -- (0,1.3333) -- cycle;
    \draw[teal!80!black, thick] (1.3333,0) -- (0,1.3333);
    % Fixed progression 19(d+e) + 6 min(d,e) < n:
    % intercepts (1/19, 0) -> 1.2632, diagonal (1/44, 1/44) -> 0.5455
    \fill[orange!35] (0,0) -- (1.2632,0) -- (0.5455,0.5455) -- (0,1.2632) -- cycle;
    \draw[orange!85!black, thick] (1.2632,0) -- (0.5455,0.5455) -- (0,1.2632);
    % Diagonal line d = e
    \draw[gray!65, dotted] (0,0) -- (4.6,4.6);

    % Axes
    \draw[->, thick] (0,0) -- (5.3,0) node[right] {\small $d/n$};
    \draw[->, thick] (0,0) -- (0,5.1) node[above] {\small $e/n$};

    % Ticks
    \draw (1.3333,0.07) -- (1.3333,-0.07) node[below, font=\scriptsize] {$\tfrac{1}{18}$};
    \draw (4.0,0.07) -- (4.0,-0.07) node[below, font=\scriptsize] {$\tfrac{1}{6}$};
    \draw (0.07,1.3333) -- (-0.07,1.3333) node[left, font=\scriptsize] {$\tfrac{1}{18}$};
    \draw (0.07,4.0) -- (-0.07,4.0) node[left, font=\scriptsize] {$\tfrac{1}{6}$};

    % Key vertices
    \fill[red!75!black] (0,0) circle (2.0pt);
    \node[anchor=south west, font=\scriptsize, text=red!75!black] at (0.03,0.02) {$(0,0)$};
    \fill[teal!80!black] (0.6667,0.6667) circle (1.7pt);
    \draw[<-, thin, teal!80!black] (0.72,0.72) -- (1.55,1.45)
      node[right, font=\scriptsize, align=left] {$18(d+e)<n$\\diag.\ $(\tfrac{1}{36},\tfrac{1}{36})$};
    \draw[<-, thin, orange!85!black] (0.50,0.92) -- (1.55,2.35)
      node[right, font=\scriptsize, align=left] {fixed $(D,M)$\\$19(d+e)+6\min(d,e)<n$};
    \node[font=\scriptsize, text=blue!65!black, align=center] at (2.75,3.45)
      {4-term Selberg\\$O((\log n / n)^4)$};
    \node[font=\footnotesize\bfseries] at (2.55,-0.85) {(a) Bilinear divisor plane $(d/n, e/n)$};
  \end{scope}

  % Right Panel: Single-row slice at y/n = 0.0700 (n=200, y=14), scale 34 cm per unit
  \begin{scope}[shift={(7.4,0)}]
    \fill[gray!18] (2.38,0) -- (2.38,3.088) -- (4.517,1.129) -- (5.27,0) -- cycle;
    \fill[red!18] (2.38,3.088) -- (2.38,3.683) -- (3.850,2.336) -- (4.080,1.530) -- cycle;

    \draw[gray!75!black, dashed, thick] (2.38,3.088) -- (4.517,1.129) -- (5.27,0);
    \draw[purple!80!black, dotted, thick] (2.38,3.088) -- (5.027,0);
    \draw[red!75!black, thick] (2.38,3.683) -- (3.850,2.336) -- (4.517,0);
    \draw[gray!55, thin] (2.38,0) -- (2.38,4.6);

    % Witness point (x/n, z/n) = (0.0900, 0.0850) -> (3.06, 2.89)
    \fill[red!80!black] (3.06,2.89) circle (2.2pt);
    \draw[<-, thin, red!80!black] (3.13,2.95) -- (3.65,3.85)
      node[above, font=\scriptsize, align=center] {witness $(18,14,17)$\\$(0.0900, 0.0850)$};

    \node[font=\scriptsize, text=red!75!black, align=center] at (1.20,4.15)
      {Branch IV\\new wedge};
    \draw[->, thin, red!75!black] (1.85,3.95) -- (2.72,3.15);
    \node[font=\scriptsize, text=gray!65!black, align=center] at (3.20,0.83)
      {Branches I--II};

    \draw[->, thick] (0,0) -- (5.55,0) node[right] {\small $x/n$};
    \draw[->, thick] (0,0) -- (0,5.1) node[above] {\small $z/n$};

    \draw (0.85,0.07) -- (0.85,-0.07) node[below, font=\scriptsize] {$\tfrac{1}{40}$};
    \draw[blue!55!black, dashdotted] (0.85,0) -- (0.85,4.1);
    \draw (2.38,0.07) -- (2.38,-0.07) node[below, font=\scriptsize] {$0.07$};
    \draw (3.06,0.07) -- (3.06,-0.07) node[below, font=\scriptsize] {$0.09$};
    \draw (4.517,0.07) -- (4.517,-0.07) node[below, font=\scriptsize] {$0.13$};
    \draw (0.07,2.89) -- (-0.07,2.89) node[left, font=\scriptsize] {$0.085$};
    \draw (0.07,3.683) -- (-0.07,3.683) node[left, font=\scriptsize] {$0.108$};

    \node[font=\footnotesize\bfseries] at (2.55,-0.85) {(b) Single-row slice $y/n = 0.0700$ ($x \ge y$)};
  \end{scope}
\end{tikzpicture}
\caption{Admissible degree regions over $\F_3[T]$: (a) macroscopic post-summed exponential triangle $18(d+e)<n$, fixed-progression polygon $19(d+e)+6\min(d,e)<n$, and four-term Selberg square $[0,1/6)^2$; (b) slice $y/n = 0.0700$ showing the Wronskian--Poisson Branch IV wedge and the grid witness $(18,14,17)$ at $n=200$.}
\label{p1:fig:regions}
\end{figure}

\subsection{Proof strategies and organisation}
\label{subsec:overview}

Although both proofs exploit the characteristic-three Frobenius splitting and Pellet's discriminant formula~\cite{Pellet1878,Stickelberger1897,Swan1962} along cubic-shift fibres, they overcome the dimensional bottleneck by different architectures.

\medskip
\noindent\emph{Mechanism of Part~I (Sections~\ref{p1:sec:wronskian}--\ref{p1:sec:liouville}).}
To avoid losing the middle cube branch $b$ in $F = a^3 + T b^3 + T^2 c^3$, Part~I varies a prime differentiation axis $\pi$ of small linear degree $r \asymp \eta n$ and tracks the moving polynomial Wronskian $C_i = W(\pi L_i, F_i)$ of two columns.
Frobenius cube-branch packing converts second-derivative vanishing into orthogonality and realizes every squarefree witness $Z = \Pac(z_0, z_1, z_2)$ as a cross-product Wronskian $Z = L K' - L' K$ of a reduced $\mathrm{SL}_3$-basis (Section~\ref{p1:sec:wronskian}).
Inserting two-group prime witnesses $Q = Z Y$ into the $L^2$ average over $\pi$ reduces high-rank Fourier frequencies via a Hankel rank bound, while low-rank frequencies complete modulo $B^2$ as four-dimensional value--derivative jets.
Eliminating the linear fibre produces the local ninth-power scaling orbit $u \mapsto u^{-9}$ and two-dimensional nondegenerate Laurent torus sums whose Newton triangle has normalized area $4$, bounded by $4\lvert K\rvert$ via Adolphson--Sperber~\cite{AdolphsonSperber1989} and Denef--Loeser~\cite{DenefLoeser1991} (Section~\ref{p1:sec:torus}).
On each witnessed coset, the remaining squarefree Pellet target modulus $\mathfrak{q}$ falls inside the four-moment Burgess range, where a twist-preserving hyperplane partition of multipliers, collinearity energy counting, and subgroup van der Corput differencing close the exponential estimates of Theorem~\ref{p1:thm:macro} and Corollary~\ref{p1:cor:pointwise} (Section~\ref{p1:sec:burgess}).
Four single-row witness bounds (including the Wronskian--Poisson Branch~IV) feed a four-factor Selberg telescoping assembly up to level $1/6 - \sigma$ (Theorem~\ref{p1:thm:singlerow}, Section~\ref{p1:sec:singlerow}).
Finally, Euclidean shift normalization, M\"obius gcd stripping, the Liouville square-divisor sieve with an exact $9/2$ series antidifference, and the Schur and Bessel inequalities yield Theorem~\ref{p1:thm:liouville} (Section~\ref{p1:sec:liouville}).

\medskip
\noindent\emph{Mechanism of Part~II (Sections~\ref{p2:sec:params}--\ref{p2:sec:ap}).}
Part~II keeps the direct derivative pair $C_0 = (\pi F)'$, $C_1 = (\pi(F + h))' = C_0 + (\pi h)'$ averaged over squarefree axes $\pi \in \M_r^{\mathrm{sf}}(\F_q)$ with $3 \nmid (n + r)$, and decouples the two rows strictly below the free derivative-image dimension $K \approx \frac{2}{3}n$ through four links:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
  \item Along each fibre $F_* + \pi^2 V_m^3$, greedy bin packing ($\le 14$ bins) and one-step-per-bin van der Corput differencing isolate a single exclusive prime $P_{\mathrm{kept}}$, where the classical one-dimensional mixed Bombieri--Weil bound~\cite{Weil1948,Bombieri1966} yields exponential cancellation (Section~\ref{p2:sec:fibre}).
  \item Expanding the cross-axis covariance via Parseval produces a three-slot Hankel system for $\tau^2$; classifying ranks $0, 1, 2, 3$ gives an explicit collision bound $O_q(q^{-C/120})$ with growing complexity cutoff $C = \lfloor \frac{1}{2}\log_q n\rfloor$, pulling low-complexity frequencies back to fixed ray classes modulo $Q_* = \lcm_{\deg M \le C} M^3$ (Section~\ref{p2:sec:conic}).
  \item On each cubic box $U_0 + S^3(V_{k_1}^3 - T V_{k_2}^3)$, exact Poisson summation gives average CRT below $K$ (Section~\ref{p2:sec:poisson}), and subgroup Parseval on $\Lambda_r = S^3\{(\tilde p h)'\}$ pairs an arbitrary row-$0$ event with a single-prime row-$1$ weight near $\frac{1}{3}n$ without taking a union bound over boxes (Section~\ref{p2:sec:parseval}).
  \item Exact Euler-product residue cancellation ($H_S(1) = 1$) inside a one-dimensional Selberg sieve~\cite{FriedlanderIwaniec2010,IwaniecKowalski2004} removes bad row-$1$ cofactors without losing $L(S)$ (Section~\ref{p2:sec:selberg}), while an explicit $317$-term rational linear-programming dual certificate below level $0.660 < 2/3$ establishes uniform row-$0$ smoothness $\ge 7/10000$ over every $\F_{3^k}[T]$ (Section~\ref{p2:sec:certificate}).
\end{enumerate}
Fubini assembly yields Theorem~\ref{p2:thm:main} for $\mu$ at rate $O_q(n^{-1/500})$ (Section~\ref{p2:sec:assembly}).
Cube-completed common coordinates $R_0 = A_1^3(B_1 \pi F_0)'$ and $R_1 = B_1^3(A_1 \pi F_1)'$ extend the theorem to $\lambda_{\mathrm{L}}$ (Section~\ref{p2:sec:liouville}), and a shortened-space Fourier pullback over coprime squarefree axes $(\pi, D) = 1$ proves Theorem~\ref{p2:thm:ap} (Section~\ref{p2:sec:ap}).

\begin{remark}
\label{p2:rem:sharp-char3}
Both proofs exploit a dimensional balance unique to characteristic three: in Part~II, the fibre Bombieri--Weil threshold $2\ell \approx \frac{2}{3}n$ matches the free derivative-image dimension $K \approx \frac{2}{3}n$, so the single-prime window $J$ near $\frac{1}{3}n$ sits simultaneously below $\frac{1}{2}K$ (keeping squared moduli below $K$) and at $1 - 2\ell$ (leaving a short cofactor of degree $O(\delta n)$).
In odd characteristic $p \ge 5$, one has $2\ell \approx \frac{2}{p}n$ whereas $K \approx (1 - \frac{1}{p})n$, breaking this exact match.
\end{remark}

\medskip
Section~\ref{sec:discussion} records open problems suggested by both methods.
Section~\ref{sec:verification} documents the exact zero-float computational verification suites and the Lean~4 formalization status and boundaries for both parts, together with tool disclosure.

\part{Exponential Correlations and Bilinear Divisor Bounds over $\mathbb{F}_3[T]$}

\section{Frobenius packing and the polynomial Wronskian basis}\label{p1:sec:wronskian}

Throughout Part~I (Sections~\ref{p1:sec:wronskian}--\ref{p1:sec:liouville}), we work over the fixed ternary polynomial ring $R := \F_3[T]$ with $k$-th Hasse derivatives $D_k : R \to R$, defined on monomials by $D_k(T^m) := \binom{m}{k} T^{m-k} \pmod{3}$; in particular $D_1(F) = F'$ is the formal derivative and $2 D_2(F) = F''$, so $D_2(F) = -F''$ in characteristic $3$. We write $\V_j := \{u \in R : \deg u < j\}$ ($\V_0 := \{0\}$), $\M_j := T^j + \V_j$, $\lvert F\rvert := 3^{\deg F}$ for $F \ne 0$, and $\tau(F) := \#\{D \in \bigcup_{j \ge 0}\M_j : D \mid F\}$. The sign parameter $\lambda \in \{+1, -1\} \subset \F_3^\times$ is distinct from the Liouville function $\lambda_{\mathrm{L}}$.

To capture second-derivative vanishing in characteristic $3$ without losing one of the three residue classes of exponents modulo $3$, we decompose every polynomial in $R = \F_3[T]$ uniquely into its three Frobenius cube branches. Set
\[
  \Pac(b_0, b_1, b_2) := b_0^3 + T b_1^3 + T^2 b_2^3 \qquad (b_0, b_1, b_2 \in R),
\]
and for any $A, B \in R$ define their polynomial Wronskian by $W(A, B) := A\,D_1(B) - D_1(A)\,B$.

\subsection{Cube-branch packing and cross-product Wronskians}

Because $D_1(u^3) = 0$ and $D_2(u^3) = 0$ for every $u \in R$, differentiating $\Pac(b_0, b_1, b_2)$ acts purely on the powers $1, T, T^2$. This collapses both the second-derivative kernel equation and the Wronskian of two packed vectors into bilinear forms in $(b_0, b_1, b_2)$.

For a derivation $D$ on a commutative ring put $W_D(A,B):=A\,D(B)-D(A)\,B$.

\begin{lemma}\label{p1:lem:wronskian-pack}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
  \item For all $a_0, a_1, a_2, b_0, b_1, b_2 \in R$, one has
  \[
    D_2\bigl(\Pac(a_0, a_1, a_2)\,\Pac(b_0, b_1, b_2)\bigr) = 0 \iff a_2 b_0 + a_1 b_1 + a_0 b_2 = 0,
  \]
  and
  \[
    W\bigl(\Pac(a_0, a_1, a_2),\, \Pac(b_0, b_1, b_2)\bigr)
      = \Pac(a_0 b_1 - a_1 b_0,\; a_2 b_0 - a_0 b_2,\; a_1 b_2 - a_2 b_1).
  \]
  \item In any commutative ring $\mathcal{R}$ satisfying $3 = 0$ equipped with an additive derivation $D : \mathcal{R} \to \mathcal{R}$, every $w \in \mathcal{R}$ satisfies $D(w^3) = 0$; moreover, whenever $L_1 F_2 - L_2 F_1 = h$ in $\mathcal{R}$, every $\pi, w \in \mathcal{R}$ satisfies
  \begin{gather*}
    W_D\bigl(\pi L_1,\, F_1 + \pi L_1 w^3\bigr) = W_D(\pi L_1, F_1), \\
    L_1^2 W_D(\pi L_2, F_2) - L_2^2 W_D(\pi L_1, F_1) = W_D(\pi L_1 L_2, h).
  \end{gather*}
  \item Over any Euclidean domain $\mathcal{E}$, every primitive triple $(z_0, z_1, z_2) \in \mathcal{E}^3$ extends to a matrix $M \in \mathrm{SL}_3(\mathcal{E})$ whose second and third columns $b^{(1)}, b^{(2)}$ satisfy $(z_2, z_1, z_0) \cdot b^{(j)} = 0$ ($j = 1, 2$) and have cross product $(b^{(1)}_0 b^{(2)}_1 - b^{(1)}_1 b^{(2)}_0,\; b^{(1)}_2 b^{(2)}_0 - b^{(1)}_0 b^{(2)}_2,\; b^{(1)}_1 b^{(2)}_2 - b^{(1)}_2 b^{(2)}_1) = (z_0, z_1, z_2)$. For $Z = \Pac(z_0, z_1, z_2) \in R$ of degree $a \ge 1$ with $\gcd(z_0, z_1, z_2) = 1$, degree reduction produces a basis $(b^{(1)}, b^{(2)})$ of heights $u \le w$ (where the height of a triple $(b_0, b_1, b_2) \in R^3$ is $\max_i \deg b_i$) with $u + w = \lfloor a / 3\rfloor$ such that $Z = W(\Pac(b^{(1)}), \Pac(b^{(2)}))$ and every solution $V \in R$ to $D_2(Z V) = 0$ has the unique representation $V = c^3 \Pac(b^{(1)}) + d_1^3 \Pac(b^{(2)})$ with $c, d_1 \in R$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), expand $\Pac(a_0, a_1, a_2)\Pac(b_0, b_1, b_2) = a_0^3 b_0^3 + T(a_0^3 b_1^3 + a_1^3 b_0^3) + T^2(a_2^3 b_0^3 + a_1^3 b_1^3 + a_0^3 b_2^3) + T^3(a_1^3 b_2^3 + a_2^3 b_1^3) + T^4 a_2^3 b_2^3$. Since $D_2$ is $\F_3$-linear and $D_2(T^{3k + r} u^3) = \binom{3k + r}{2} T^{3k + r - 2} u^3$ equals $T^{3k} u^3$ when $r = 2$ and $0$ when $r \in \{0, 1\}$ (noting $\binom{3k}{2} \equiv \binom{3k+1}{2} \equiv 0 \pmod{3}$ and $\binom{3k+2}{2} \equiv 1 \pmod{3}$), applying $D_2$ leaves $(a_2^3 b_0^3 + a_1^3 b_1^3 + a_0^3 b_2^3) = (a_2 b_0 + a_1 b_1 + a_0 b_2)^3$. Because $R$ is an integral domain, a cube vanishes if and only if its base vanishes. Similarly, $D_1(\Pac(a_0, a_1, a_2)) = a_1^3 + 2 T a_2^3 = a_1^3 - T a_2^3$, so
\begin{align*}
  W\bigl(\Pac(a), \Pac(b)\bigr)
  &= (a_0^3 + T a_1^3 + T^2 a_2^3)(b_1^3 - T b_2^3) - (a_1^3 - T a_2^3)(b_0^3 + T b_1^3 + T^2 b_2^3) \\
  &= (a_0^3 b_1^3 - a_1^3 b_0^3) + T(a_2^3 b_0^3 - a_0^3 b_2^3) + T^2(a_1^3 b_2^3 - a_2^3 b_1^3),
\end{align*}
which equals $\Pac(a_0 b_1 - a_1 b_0,\, a_2 b_0 - a_0 b_2,\, a_1 b_2 - a_2 b_1)$ since $(x - y)^3 = x^3 - y^3$ in characteristic $3$.

For (b), the Leibniz rule gives $D(w^3) = w D(w^2) + D(w) w^2 = 3 w^2 D(w) = 0$. Thus $D(F_1 + \pi L_1 w^3) = D(F_1) + D(\pi L_1) w^3$, and substituting into $W_D(\pi L_1, F_1 + \pi L_1 w^3)$ cancels $(\pi L_1) D(\pi L_1) w^3$. Expanding $L_1^2 W_D(\pi L_2, F_2) - L_2^2 W_D(\pi L_1, F_1)$ and substituting $D(h) = L_1 D(F_2) + D(L_1) F_2 - L_2 D(F_1) - D(L_2) F_1$ together with $D(\pi L_1 L_2) = D(\pi) L_1 L_2 + \pi D(L_1) L_2 + \pi L_1 D(L_2)$ yields $(\pi L_1 L_2) D(h) - D(\pi L_1 L_2)(L_1 F_2 - L_2 F_1) = W_D(\pi L_1 L_2, h)$.

For (c), let $g := \gcd(z_1, z_2)$ in $\mathcal{E}$. Choose B\'ezout coefficients $u_1, u_2 \in \mathcal{E}$ with $u_1(z_1 / g) + u_2(z_2 / g) = 1$ (taking $(z_1/g, z_2/g) := (1, 0)$ if $z_1 = z_2 = 0$, in which case $z_0$ is a unit), and then $v_0, v_1 \in \mathcal{E}$ with $v_0 g + v_1 z_0 = 1$ by primitivity of $(z_0, z_1, z_2)$. Composing the resulting two unimodular $2 \times 2$ blocks produces $M \in \mathrm{SL}_3(\mathcal{E})$ whose cofactor row along the first column is $(z_2, z_1, z_0)$; Laplace expansion gives $\det M = 1$, orthogonality of columns $2$ and $3$ to $(z_2, z_1, z_0)$, and the cross-product identity. Over $R = \F_3[T]$, two-dimensional polynomial lattice reduction cancels top-degree dependencies between $b^{(1)}$ and $b^{(2)}$ until their leading coefficient vectors are linearly independent, giving $u + w = \max_i \deg z_i = \lfloor a / 3\rfloor$ and $\Pac(c b^{(1)} + d_1 b^{(2)}) = c^3 \Pac(b^{(1)}) + d_1^3 \Pac(b^{(2)})$.
\end{proof}

\subsection{Moving derivatives and the static-axis obstruction}

Before passing to Fourier analysis, we verify why the moving basis $(L, K) := (\Pac(b^{(1)}), \Pac(b^{(2)}))$ of Lemma~\ref{p1:lem:wronskian-pack}(c) cannot be replaced by a static Wronskian against $T$, and why a single cubic differencing axis fails for three-point fixed shifts.

Here $F:=\Pac(a,b,c)$ and the example uses $A:=T^2+T+1$, $g_0:=A^3+T^2$ and $g_1:=A^3+T+T^2$.

\begin{proposition}\label{p1:prop:obstruction}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
  \item For every $a, b, c \in R$, the packed polynomial $F$ satisfies $D_1(F) = b^3 - T c^3$, $F - T D_1(F) = a^3 - T^2 c^3$, and $W(T, F) = -(a^3 - T^2 c^3)$, independent of $b$.
  \item For the specified pair one has $W(T, g_0) = W(T, g_1)$, $T \mid D_1(g_0)$, $T \nmid D_1(g_1)$, $\mu(g_0) = -1$, and $\mu(g_1) = +1$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part (a) follows immediately from $D_1(a^3) = D_1(b^3) = D_1(c^3) = 0$, $D_1(T) = 1$, and $D_1(T^2) = 2 T = -T$ in $\F_3[T]$, whence $W(T, F) = T D_1(F) - F = -(a^3 - T^2 c^3)$. For (b), $g_0 = \Pac(A, 0, 1)$ and $g_1 = \Pac(A, 1, 1)$ share $a = A$ and $c = 1$, so $W(T, g_0) = W(T, g_1)$ by (a). Moreover $D_1(g_0) = -T$ is divisible by $T$, whereas $D_1(g_1) = 1 - T$ is not divisible by $T$. In fact $g_0=T^6+T^3+T^2+1$, $g_1=g_0+T$. The resultants with their derivatives are $g_0(0)=1$ and $g_1(1)=2$ respectively. The discriminant factor $(-1)^{15}$ and Pellet's formula (proved in Section~\ref{p1:sec:burgess}) give the stated signs.
\end{proof}

\begin{example}\label{p1:ex:3pt-deficit}
Consider three fixed shifts $h_0 := 0, h_1 := 1, h_2 := 2$ at degree $n = 7$ along a single irreducible axis $\pi := T^2 + 1$ ($\deg \pi = 2$), which affords $m_0 := \lceil(7 - 2)/3\rceil = 2$ cubic shift parameters $w \in \V_{m_0}$ in $f \mapsto f + \pi w^3$. Evaluating on $f := T^7 + T^4 + 2 T^3 + 2 T \in \M_7$ yields three squarefree shifts $f + h_i$ coprime to $\pi$, whose Wronskians $C_i := W(\pi, f + h_i)$ have monic irreducible degree profiles $(2, 3, 3)$, $(1, 7)$, and $(1, 7)$, with $\prod_{i=0}^2 C_i$ squarefree. The rough prime factors of degree greater than $2$ contribute total modulus degree $R := 3 + 3 + 7 + 7 = 20$, exceeding the four-moment Burgess capacity $4 m_0 = 8$ by $12$ degrees (asymptotically a $+1.0 n$ deficit: $3 n$ of Wronskian modulus against $4(n/3) + 2(n/3) = 2 n$ of single-axis analytic capacity).
\end{example}

\subsection{Prime witnesses and their Fourier expansion}\label{p1:sec:dual}

We set $\V_j:=\{0\}$ for $j<0$ and $\mathbf e(x):=\exp(2\pi i x/3)$ on $\F_3$, using $[T^{-1}]$ for the residue coefficient at infinity. For a monic modulus $B$ and a rational function $D$ regular at every prime dividing $B$, we define
\[
 [D]_B:=[T^{-1}]\frac{D\bmod B}{B},\qquad [D]_1:=0 .
\]
Thus $[U/Z^2]_{Q^2}$ denotes the coefficient of degree $2\deg Q-1$ in the remainder of $U(Z^2)^{-1}$ modulo $Q^2$, provided $(Z,Q)=1$. In a product modulus we shall use this notation with the \emph{complementary} factor of $Z$ as modulus. Partial fractions identify the bracket with the sum of the traces of the simple-pole coefficients of $D/B$ at the primes of $B$. In particular, the pairing $[DE]_B$ on $R/(B)$ is perfect, since any nonzero remainder can be shifted to degree $\deg B-1$.

Let $X=T^A+X_0$, where $X_0$ is uniform in $\V_A$ and $A\asymp n$. We consider one or two primitive rows $F_i:=L_iX+a_i$ of monic output degree $A+l_i$, where $l_i:=\deg L_i$ and $(L_i,a_i)=1$; in the two-row case we assume $h_*:=L_1a_2-L_2a_1\ne0$, with all degrees $O(n)$. Given a fixed margin $\eta$, we set
\[
 r:=\lfloor\eta n/10^7\rfloor,\quad m_0:=\lceil(A-r)/3\rceil,\quad
 s:=A-m_0,\quad k_0:=\lfloor r/1000\rfloor,\quad A':=A-9k_0-3 .
\]
Throughout, we assume $n$ is sufficiently large. By an axis we mean a monic prime $\pi$ of degree $r$. We omit axes dividing a slope or $h_*$, giving them weight zero in the average over all axes, and for the remaining axes we put
\[
 C_i:=W(\pi L_i,F_i),\qquad
 \deg C_i\le A+2l_i+r-1,\qquad
 L_1^2 C_2-L_2^2 C_1=W(\pi L_1L_2,h_*)=:\mathcal H .
\]
The last identity applies to two rows, and the simple pole of $h_*/(\pi L_1L_2)$ at $\pi$ ensures $\mathcal H\ne0$. The linear part of $C_i$ is $L_i^2W(\pi,X_0)$, whose kernel is $\pi\V_{m_0}^3:=\{\pi w^3:w\in\V_{m_0}\}$, because a rational function of zero derivative is a cube (as seen by expanding in the basis $1,T,T^2$ over $\F_3(T^3)$) and $X_0/\pi$ cannot have a pole of order three. Hence each zero conductor occupies at most one of the $3^s$ cosets.

\begin{definition}\label{p1:def:witness}
We choose disjoint lists of distinct integer degrees in $(r/10,r/4)$ with sums $a$ and $v$, respectively, and set $t:=a+v$ and $\Delta:=t-s$. For each degree we choose one monic prime avoiding $\pi$, the slopes, and (in the two-row case) $\mathcal H$. We denote the products in the two lists by $Z$ and $Y$ and the set of tuples by $\mathcal T_\pi$; for one row we take $Y:=1$ and omit every second-row test. We set
\[
 Q:=ZY,\qquad p_0:=3^{-t}\#\mathcal T_\pi,\qquad
 \omega_\pi(X):=\frac{1}{p_0}\sum_{\mathcal T_\pi}
        1_{Z\mid C_1}1_{Y\mid C_2}
        \prod_i 1_{C_i\ne0}1_{\pi\nmid F_i},
\]
and write $\omega:=\mathbb E_\pi\omega_\pi$, while $\omega_\pi^*$ denotes the count before the final product of truncations.
\end{definition}

Each positive initial sum used below is at least $5r$ and $O_\eta(r)$. For a sum $D$ we use $\lceil6D/r\rceil$ slots, whose mean lies in the interior of $(r/10, r/4)$ with room $\gg r$. We choose all but the last two slots as distinct integers within bounded distance of the mean, and then adjust the last two with prescribed sum to avoid repetitions, including earlier lists; the total number of slots is bounded in terms of $\eta$. Factoring $T^{3^j}-T$ gives $\sum_{d\mid j}d\,\#\{\deg P=d\}=3^j$, whence $p_0^{-1}\ll_\eta n^{O_\eta(1)}$ and the excluded axes have proportion $3^{-r+o(n)}$. Each nonzero $C_i$ offers boundedly many choices per slot, so $\omega_\pi$ is polynomially bounded. We also use the uniform divisor bound $\tau(B)=3^{o(n)}$ for nonzero $B$ of degree $O(n)$: primes up to any fixed degree $D$ contribute a polynomial in $n$, while the remaining primes contribute at most $2^{O(n/D)}$, and $D$ may be taken arbitrarily large.

For a linear functional $\xi$ on $\V_A$ we write $\xi_j:=\xi(T^j)$ and $\widehat f(\xi):=\mathbb E_{X_0} f(T^A+X_0)\mathbf e(-\xi(X_0))$, so that
\[
 \|\omega-1\|_2^2=\sum_{\xi}\left|\mathbb E_\pi\widehat\omega_\pi(\xi)-1_{\xi=0}\right|^2 .
\]
Invariance along the kernel forces $\xi(\pi\V_{m_0}^3)=0$ for every nonzero Fourier coefficient. We set $H_\xi:=(\xi_{3i+j})_{0\le i<m_0,\,0\le j<r}$.

\begin{lemma}\label{p1:lem:hankel}
If $H_\xi$ has rank $d$, at most $3^{r-d}$ axes satisfy this annihilation condition. The sum in Parseval's identity over ranks greater than $k_0$ is at most $3^{-k_0+o(n)}$. There are at most $3^{12k_0+4}$ frequencies of rank at most $k_0$, and each admits a monic $p$ of degree at most $3k_0$ with $\xi(p^3\V_{A'})=0$.
\end{lemma}

\begin{proof}
The $r$ free coefficients of a monic axis satisfy a linear system with matrix $H_\xi$ and right-hand side $(-\xi_{3i+r})_i$, so the fraction of eligible axes is $O(r)3^{-d}$. Applying Cauchy--Schwarz on this support bounds each squared mean by this fraction times $\mathbb E_\pi|\widehat\omega_\pi(\xi)|^2$; summing over high-rank frequencies and invoking Parseval's identity together with the truncation bound yields the second assertion.

Next, given a sequence $(z_0,\ldots,z_D)$, let $h_j$ denote the rank of $(z_{i+l})_{0\le i\le D-j,\,0\le l\le j}$. Transposition gives $h_j=h_{D-j}$. Whenever the kernel in degree $j$ has dimension $d'>0$, we regard its vectors as polynomials of degree at most $j$; then both the kernel and its multiple by $T$ lie in the next kernel, and by considering the largest degree their span has dimension at least $d'+1$. Hence $h_{j+1}\le h_j$ from the first deficient index onwards, and by symmetry the ranks cannot decrease before the midpoint. In particular, if both sides of a Hankel rectangle have length $>k_0$ and rank $\le k_0$, then $h_{k_0}\le k_0$; this argument permits initial and terminal zero blocks.

We now separate the columns of $H_\xi$ by residue $e=0,1,2$ modulo three. Each resulting rectangle reads the consecutive string $\xi_{e+3i}$ up to index $3(m_0-1)+r-1$ in the original sequence, with both sides longer than $k_0$. By the preceding argument, we obtain a nonzero monic recurrence polynomial $p_e^{\mathrm{rec}}$ of degree at most $k_0$ valid on every window of length $k_0+1$ in that string. Setting $p:=p_0^{\mathrm{rec}}p_1^{\mathrm{rec}}p_2^{\mathrm{rec}}$ (where the superscript distinguishes these recurrence polynomials from the density), multiplication by the other two recurrences uses at most $2k_0$ further shifts. Therefore $\xi(T^j p^3)=0$ for $j+9k_0\le3(m_0-1)+r-1$, which covers all $0\le j<A'$. For each fixed $p$, multiplication by $p^3$ on $\V_{A'}$ is injective, leaving $A-A'=9k_0+3$ free coordinates, while there are fewer than $3^{3k_0+1}$ choices for $p$.
\end{proof}

\subsubsection*{The numerator and its phase}
For a good axis, we expand the untruncated count by orthogonality at the primes dividing $Q$. For each $P\mid Q$, let $\alpha$ be a root and take the trace from its residue field. At a prime assigned to row $i$, dividing by $\pi L_i^2$ reduces the divisibility test to
\[
  (X+a_i/L_i)'-(\pi'/\pi)(X+a_i/L_i)=0\bmod P .
\]
A multiplier $d_P$ for this congruence has principal part
\[
 d_P/(T-\alpha)^2-d_P(\pi'/\pi)(\alpha)/(T-\alpha)
\]
at $\alpha$ and the conjugate parts at its conjugates. Summing principal parts produces a unique proper fraction $\theta:=H/Q^2$ with $\deg H<2t$, whose coefficients of orders two and one at $\alpha$ are $H/(Q')^2$ and $H'/(Q')^2-HQ''/(Q')^3$, respectively. Thus we sum over all $H$ satisfying
\[
 Q'H'+((\pi'/\pi)Q'-Q'')H=0\bmod Q,\qquad
 [T^{-1}]\theta X_0=\xi(X_0)\quad (X_0\in\V_A),
\]
where the second condition arises from averaging over $X_0$. Letting $\Phi$ denote the sum of traced residues of $\theta(T^A+a_i/L_i)$ at the assigned primes, we obtain
\[
 \widehat{\omega_\pi^*}(\xi)
 =\frac{3^{-t}}{p_0}\sum_{(Z,Y)\in\mathcal T_\pi}\ \sum_{H\ \mathrm{as\ above}}\mathbf e(\Phi),
\]
in which the term $H=0$ contributes $1_{\xi=0}$.

We fix a low-rank frequency $\xi$ together with its recurrence polynomial $p$; by degree, all witness primes are coprime to $p$. We define
\[
 U:=p^3 H\bmod Q^2,\quad J_0:=(p^3 H-U)/Q^2,\quad \ell:=2t-A'.
\]
For $H\ne0$ we have $U\ne0$, $\deg J_0<3\deg p$, and $U\in\V_\ell$ because the first $A'$ negative coefficients of $p^3\theta$ vanish; hence no nonzero term occurs when $\ell\le0$. The local equation implies $Q\mid(\pi UQ)''$. Since this second derivative is a cube, it is divisible by $Q^3$ and therefore vanishes by degree; conversely, its vanishing implies the local equation once $p^3\mid U+J_0Q^2$. By the same equation, any prime $P\mid Q$ dividing $U$ divides $U$ twice, so every pole is either double or absent.

By Euclidean division we write $a_1/L_1=q_1+b_1/L_1$, and we decompose $T^A+q_1=\gamma T^A+q_*$ with $q_*\in\V_A$ and $\gamma\ne0$. Setting $D_*:=a_2/L_2-a_1/L_1$, we find that the phase is
\begin{equation}\label{p1:eq:phase}
 \Phi=\xi(q_*)+[T^{-1}]\theta\gamma T^A-[b_1\theta]_{L_1}
          +[D_*U/(p^3Z^2)]_{Y^2}.
\end{equation}
Indeed, $\theta b_1/L_1$ has no $T^{-1}$ term at infinity, so its residues at $Q$ sum to minus its residues at $L_1$, while the row difference occurs only at $Y$, where $J_0/p^3$ is regular (in the single-row case we omit this last term). To read $\theta$ modulo $L_1$, we first work modulo $L_1p^3$ and then divide by $p^3$, which remains valid even at shared primes.

Finally, we write $\pi UQ=C^3+TE^3$ with $C,E\in\V_j$ and $j:=\lceil(3t-A'+r)/3\rceil$. In our applications we have $3t-A'\ge2r$, so $j\ge r$, and each $E$ fixes $C\bmod\pi$ by Frobenius. Each nonzero product admits $3^{o(n)}$ factorizations, and for fixed $U,Q$ the numerator $H$ is unique modulo $Q^2$. Including normalisation, the absolute mass per frequency is therefore at most
\begin{equation}\label{p1:eq:mass}
 3^{2j-r-t+o(n)}=3^{\Delta+6k_0+O(1)+o(n)} .
\end{equation}

\subsubsection*{Completion on the actual box}
For squarefree $B$ of degree $d$, the map $L\bmod B^2\mapsto(L,L')\bmod B$ is a bijection, since its kernel consists of multiples of $B^2$; with two columns the four entries form the value--derivative jet. We set $x_+:=\max(x,0)$.

\begin{lemma}\label{p1:lem:short-box-dual}
On an affine box $L_*+R_0\V_H$ with $(R_0,B)=1$ and $H\ge0$, completion modulo $B^2$ uses the frequencies $\xi/R_0\bmod B^2$ with $\xi\in\V_{(2d-H)_+}$. For packed columns of heights at most $u,w$, the total dual dimension satisfies
\[
 (2d-3u-3)_++(2d-3w-3)_+\le3(d-u-1)_++3(d-w-1)_+ .
\]
\end{lemma}
\begin{proof}
We average a Fourier character of numerator $\lambda$ over the box. Apart from the translation phase, the average equals $1$ if $[\lambda R_0 X]_{B^2}=0$ for every $X\in\V_H$, and $0$ otherwise. The listed numerators annihilate by degree and exhaust the annihilator by perfect pairing. Packing all triples yields $\V_{3u+3}$ and $\V_{3w+3}$, proving the inequality. In local coordinates, the derivative frequency at $\alpha$ is $\xi(\alpha)/(R_0(\alpha)B'(\alpha)^2)$ by the double-pole formula, so the same unit multiplies both numerators whenever both columns share $R_0$.
\end{proof}

\begin{example}\label{p1:ex:jet-dual}
Let $P:=T^2+1$, $P':=T^2+T+2$ (here the prime denotes a second polynomial), $B:=PP'$, and $Z:=LK'-L'K$. For $L,K\in\V_6$ we count the three values of
\[
 [L/Z^2]_P-[L/Z^2]_{P'}\quad\text{on }(Z,B)=1 .
\]
Reducing the two columns and their derivatives at both primes for each of the $3^{12}$ pairs, discarding zero determinants, and subtracting the linear coefficients of the two remainders gives counts $(137268,137214,137214)$ in order $0,1,2$. Thus the sum divided by the full box size is $54/3^{12}=4374/3^{16}$. At each prime, fixing a nonzero value row and a nonzero determinant leaves nine derivative rows, and summing a nontrivial linear character of the first value over the nonzero rows gives $-1$ for each determinant; each complete local sum is therefore $-9\cdot8=-72$. The zero frequency gives $5184/3^{16}$, leaving $-810/3^{16}$ from the remaining frequencies. Independent exact arithmetic completion over all $3^4$ pairs of numerators in $\V_2^2$ confirms this identity; see Section~\ref{sec:verification}.
\end{example}

\section{Local torus orbits, Laurent exponential sums, and two-stage witnesses}\label{p1:sec:torus}

\subsection{Local scaling orbits and two-dimensional Laurent sums}

At a prime $P\mid Y$, the two packed columns have determinant $Z=LK'-L'K$ and linear combination $V=c^3L+d_1^3K=\pi YU$. Scaling both underlying triples by a lift of a unit $l_0\bmod P$ scales the columns and their derivatives by $l_0^3$ modulo $P^3$, because the derivative of a cube vanishes. Thus $Z$ scales by $l_0^6$ and $V$ by $l_0^3$, so at $P\nmid Z$ division by the simple factor of $Y$ leaves $U/Z^2$ scaled by $l_0^{-9}$ modulo $P^2$. The scaling orbit of Lemma~\ref{p1:lem:orbit-minus-one} below explains the cancellation in a complete local average; for a short box we also require its nonzero frequencies.

\begin{lemma}\label{p1:lem:orbit-minus-one}
Let $K$ be a finite field with $\operatorname{char}(K) = 3$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
  \item The cube map $x \mapsto x^3$ is a field automorphism of $K$; for every $A, B \in K$ with $B \ne 0$, there exists a unique $t \in K$ such that $A + B w^3 = B(w + t)^3$ for all $w \in K$.
  \item The map $u \mapsto u^{-9}$ is a bijection of $K^\times$ onto itself, and for every nontrivial additive character $\psi : K \to \C^\times$ and every $z \in K^\times$,
  \[
    \sum_{u \in K^\times} \psi(z u^{-9}) = -1.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
In characteristic $3$, $(x - y)^3 = x^3 - y^3$, so $x \mapsto x^3$ is injective and hence bijective on the finite set $K$. Setting $t$ to the unique element of $K$ with $t^3 = A B^{-1}$ gives $B(w + t)^3 = B(w^3 + t^3) = A + B w^3$, and uniqueness follows because evaluating at $w = 0$ fixes $t^3 = A B^{-1}$. For (b), $u \mapsto u^{-9} = ((u^3)^3)^{-1}$ is the composition of two bijections and field inversion on $K^\times$. Reindexing $v := z u^{-9}$ over $K^\times$ yields $\sum_{u \in K^\times}\psi(z u^{-9}) = \sum_{v \in K^\times}\psi(v) = \sum_{v \in K}\psi(v) - \psi(0) = 0 - 1 = -1$ by character orthogonality.
\end{proof}

For the next lemma let $q:=|K|$ and let $\chi$ be a nontrivial additive character on a finite field $K$ of characteristic three. We put
\[
 T(\kappa,a_0,b_0):=\sum_{s,t\in K^\times}
 \chi\bigl(\kappa/(s^2t)+a_0s+b_0t\bigr).
\]

\begin{lemma}\label{p1:lem:torus}
For $\kappa\ne0$ we have $|T(\kappa,a_0,b_0)|\le4q$, and the same bound holds with $s,t$ interchanged in the denominator. For $\kappa=0$ the sum equals $(q1_{a_0=0}-1)(q1_{b_0=0}-1)$.
\end{lemma}
\begin{proof}
The case $\kappa=0$ follows by orthogonality. When $\kappa\ne0$ and $b_0=0$, the inner sum over $t$ is $-1$ before the factor $\chi(a_0s)$. If $a_0=0$ and $b_0\ne0$, we substitute $s\mapsto s^{-1}$ and evaluate the quadratic phase; with quadratic character $\rho$ and Gauss sum $G:=\sum_x\rho(x)\chi(x)$, this gives
\[
 T=\sum_{t\ne0}\chi(b_0t)(\rho(\kappa/t)G-1)=1+\rho(\kappa b_0)G^2 ,
\]
where $|G|^2=\sum_{u\ne0}\rho(u)\sum_{y\ne0}\chi((u-1)y)=q$.

When all three coefficients are nonzero, the Newton polytope at infinity is the triangle with vertices $(1,0),(0,1),(-2,-1)$. The origin has barycentric coordinates $(1/2,1/4,1/4)$ and hence lies in its interior. On each vertex the logarithmic gradient is nonzero, while on each edge the two exponent vectors have determinant $1,2,1$ in cyclic order. Since these determinants are nonzero modulo three, the logarithmic derivatives of every face polynomial have no common torus zero even over the algebraic closure, verifying nondegeneracy on all faces away from the origin. The Euclidean area of the triangle is $2$, so its normalised volume is $4$.

By the nondegenerate torus theorem of Adolphson and Sperber~\cite{AdolphsonSperber1989} and the weight theorem of Denef and Loeser~\cite{DenefLoeser1991}, the signed $L$-function
\[
 L(f,z)^{-1}:=\exp\left(-\sum_{j\ge1}S_j(f)z^j/j\right)
\]
is a polynomial of degree $2!\operatorname{Area}=4$ with reciprocal roots of weight at most two (pure of weight two here), where $S_j$ uses the degree-$j$ extension and the trace lift of $\chi$. Since any nontrivial character is obtained from the standard trace character by a nonzero scalar (preserving the face test), comparing linear coefficients expresses $S_1$ as the sum of four numbers of modulus at most $q$. Interchanging variables yields the transposed case.
\end{proof}

\subsubsection*{Eliminating the linear fibre}
At a prime we write $R_v:=(L,K)$ and $S_v:=(L',K')$ for the two rows of local values, and set $z:=\det(R_v,S_v)$ (distinguishing the column polynomial $K$ from the residue field by context). We add $A_1\cdot R_v+B_1\cdot S_v$ to the phase and divide the complete sum by $q^4$. We require two transforms, both supported on $z\ne0$.

For $\chi(C\cdot R_v/z^2)$, fixing $R_v\ne0$ and $z\ne0$ leaves a line parallel to $R_v$ in $S_v$, whose sum forces $B_1\cdot R_v=0$. If $B_1\ne0$, we choose a generator $R_0$ of its kernel and $S_0$ with $\det(R_0,S_0)=1$; writing $R_v=sR_0$ and $S_v=tS_0+lR_0$ gives $z=st$, and the unnormalised transform becomes
\[
 q\sum_{s,t\ne0}\chi\bigl((C\cdot R_0)/(st^2)+(A_1\cdot R_0)s+(B_1\cdot S_0)t\bigr).
\]
Because the last coefficient is nonzero, this sum is $O(q^2)$ even when $C\cdot R_0=0$ by Lemma~\ref{p1:lem:torus}. When $B_1=0$, the unnormalised transform equals
\[
 q\sum_{z\ne0}\bigl(q^2 1_{A_1+C/z^2=0}-1\bigr).
\]
Hence, for $C\ne0$, the normalised bound is $O(q^{-2})$ at total frequency zero and $O(q^{-1})$ when $A_1\ne0$ (from the at most two square roots), whereas for $C=0$ the only exception to $O(q^{-2})$ is total frequency zero, bounded by $1$.

The second transform carries the extra constraint $C\cdot R_v=0$ with $C=(c^3,d_1^3)\ne0$ and phase $\kappa C\cdot S_v/z^2$. We set $R_0:=(-d_1^3,c^3)$, choose $C\cdot S_0=1$, and write $R_v=sR_0$, $S_v=tS_0+lR_0$. Then $z=-st$, forcing $s,t\ne0$, and the $l$-sum vanishes unless $B_1$ is parallel to $C$, in which case the result before normalisation is
\[
 qT(\kappa,A_1\cdot R_0,B_1\cdot S_0).
\]
By Lemma~\ref{p1:lem:torus}, the normalised bound is therefore $4q^{-2}$ for $\kappa\ne0$ and $q^{-1}$ for $\kappa=0$ under the same support condition. Note that $C=0$ cannot produce the required simple zero of $c^3L+d_1^3K$ in this second transform.

\subsection{Reduced bases and the two-group second moment}
For the two-row witness we select the following parameters, leaving room for integral degree cutoffs:
\begin{equation}\label{p1:eq:window}
 \Delta_0\ge30r,\quad t_0:=s+\Delta_0,\quad v_0:=\Delta_0+1000r,\quad
 a:=t_0-v_0\ge6v_0+4l_1+500r .
\end{equation}
For the initial witness we take $t=t_0$ and $v=v_0$. The underlying open window is $\Delta_0<v_0<(s-\Delta_0-4l_1)/5$: its upper endpoint is equivalent to $a>4v_0+2\Delta_0+4l_1$, so the shortfall $d_0:=(3v_0-a/2+2l_1)_+$ is less than $v_0-\Delta_0$, giving $(3b-2v_0+2d_0)_+\le b$ for $0\le b\le\Delta_0$. Below we work under the stronger condition \eqref{p1:eq:window}, where $d_0=0$.

For each low-rank coefficient we restore the untruncated sum. The two conductors cannot both vanish, and at a zero of one conductor the other allows only boundedly many choices, costing at most $3^{\max(a,v_0)-s+o(n)}\le3^{-1000r+o(n)}$. Off those cosets, removing $\pi\mid F_1F_2$ costs $3^{-r+o(n)}$ by uniform reduction, while high-rank frequencies always retain the truncated weight.

We next separate the slots of $Y$ where $\theta$ has no pole. At each such prime we remove $P$ from $Q$ and $P^2$ from $H$, preserving the fraction, frequency, and phase. Each removed slot sums freely and cancels its own candidate count in $3^{-t_0}/p_0$, with distinct slot degrees preventing collisions. Letting $i$ denote the total removed degree, we set
\[
 v:=v_0-i,\qquad t:=t_0-i,\qquad \Delta:=\Delta_0-i.
\]
When $\Delta\le-r$ we apply \eqref{p1:eq:mass}; otherwise $v=\Delta+1000r>999r$ and every prime dividing $Y$ has a double pole. The first group retains all its slots, including absent poles.

Since $Z$ is squarefree, its packed triple is primitive. Because $(ZV)''=0$ for $V:=\pi YU$, we apply Lemma~\ref{p1:lem:wronskian-pack} to obtain reduced heights $u\le w$ and set
\[
 b:=w-u,\quad B_0:=\lceil(\ell+v+r)/3\rceil,\qquad N:=2B_0-\lfloor a/3\rfloor=v+\Delta+r+6k_0+O(1),
\]
giving the representation
\[
 Z=LK'-L'K,\quad V=c^3L+d_1^3K,\qquad
 (c,d_1)\in\V_{B_0-u}\times\V_{B_0-w}.
\]
The linear independence of the leading vectors yields height $\max(\deg c+u,\deg d_1+w)$; imposing $\deg V<\ell+v+r$ separately at the top leaves dimension $N+(b-N)_+/2$ when $N\ge0$.

Adding a multiple of degree at most $b$ of the first basis vector to the second produces at least $3^{b+1}$ reduced representations for each $Z$. Since the full column box $\V_{3u+3}\times\V_{3w+3}$ has size $3^{a+O(1)}$, there are at most $3^{a-b+O(1)}$ such $Z$. When $b>\Delta+50r$, counting $Y$ as a divisor of $V\ne0$ bounds the normalised absolute exponent by
\[
 N-v-b+(b-N)_+/2+o(n)\le-48r+o(n),
\]
and when $b>N$ the left-hand side is at most $-v+o(n)$. In the remaining classes we have $b<N$. To absorb rounding we set $\Delta':=\Delta+50r$ and define
\[
 C_\pm:=v+\Delta'\pm b,\qquad L_\pm:=(2v-4g\pm3b)_+ ,
\]
where $g$ below denotes the common degree. The coefficient lengths are bounded by $C_\pm/2$, and we count with these upper bounds while retaining the original restrictions.

We fix $J_0,u,w$, and for each column pair we let $\mathcal F(L,K)$ be the sum over $Y,c,d_1$ of $\mathbf e(\Phi)$ subject to the tests denoted collectively by $\mathcal I$:
\begin{itemize}[nosep]
\item $Z$ is monic of degree $a$ and invertible at $\pi L_1pY$, with $\pi Y\mid V$, $\deg V<\ell+v+r$, and $(U,Y)=1$ for $U:=V/(\pi Y)$;
\item $p^3\mid U+J_0 Q^2$, and $H:=(U+J_0Q^2)/p^3$ yields the prescribed frequency (the local differential condition follows from $(ZV)''=0$ on the original bases).
\end{itemize}
Only the required inverses are retained after extension; in particular, restrictions involving $L_2$ at $Z$ remain in the first Cauchy factor. Because the represented set of $V$ is unchanged under a reduced basis change, the sum is basis-invariant. Applying Cauchy--Schwarz over the original $Z$ costs $3^{a-b+O(1)}$, and in the nonnegative second factor we average over at least $3^{b+1}$ representations before enlarging to the full column box. Thus this piece $S$ of the normalised Fourier coefficient satisfies
\begin{align}
 |S|^2&\le3^{-2v-2b+o(n)}\mathbb E_{L,K}|\mathcal F(L,K)|^2,\label{p1:eq:cs}\\
 \mathbb E|\mathcal F|^2
 &=\sum_{Y,\widetilde Y}\ \sum_{c,d_1,\tilde c,\tilde d_1}
 \mathbb E_{L,K}\mathcal I\widetilde{\mathcal I}\,
           \mathbf e(\Phi-\widetilde\Phi),\label{p1:eq:square}
\end{align}
where the prefactor comes from $-2t+(a-b)-b+a$ and no prime-factorisation test is imposed on the enlarged $Z$.

We condition on the top $30r$ coefficients of each column and its residue modulo $R_0:=\pi^2L_1^2p^6$. Since the displayed boxes exceed the degree cutoffs by only boundedly many coefficients, the leading terms of $Z,V$ and their degree tests are fixed. In $\theta=J_0/p^3+U/(p^3Q^2)$ the second term starts at most at $T^{-A'-1}$, so long division through $T^{-A-1}$ requires at most $9k_0+O(1)$ further digits. The fixed modulus determines $Z\bmod \pi L_1p^3$ by differentiation and $U\bmod L_1p^3$ after dividing by $\pi$ and the unit $Y$; hence it also determines the frequency, all tests away from $Y$, and the first three terms of \eqref{p1:eq:phase} (with prime-power multiplicities retained even when $p$ and $L_1$ overlap). This conditioning is a probability average, and the two free columns have the form of Lemma~\ref{p1:lem:short-box-dual} with lengths at least
\begin{equation}\label{p1:eq:length}
 a/2\mp3b/2-30r-2r-2l_1-6\deg p-O(1)
 \ \ge\ 3v\mp3b/2+100r .
\end{equation}

At a root $\alpha$ of $P\mid Y$, the tests require $V=0$, $Z\ne0$, and $V'\ne0$ in the residue field, and the double-pole coefficient of $U/(p^3Q^2)$ is
\[
 \frac{V'(\alpha)}{\pi(\alpha)p(\alpha)^3 Z(\alpha)^2Y'(\alpha)^3}.
\]
By the packing identity $(ZV)''=0$, the simple-pole coefficient is this quantity multiplied by $-\pi'/\pi$. Consequently, the traced residue with $D_*$ multiplies the double-pole coefficient by
\[
 D_*'-(\pi'/\pi)D_*=\mathcal H/(\pi L_1^2L_2^2)\ne0\bmod P .
\]
Since $V'=C\cdot S_v$, this produces the second local transform above with $C=(c^3,d_1^3)$, where the nonvanishing condition $C\cdot S_v\ne0$ follows automatically from $C\ne0$, $C\cdot R_v=0$, and $z\ne0$.

\subsection{Shared primes and the four contributions}
In \eqref{p1:eq:square} we set
\[
 G:=(Y,\widetilde Y),\quad g:=\deg G,\quad R_1:=Y/G,\quad R_2:=\widetilde Y/G,\quad
 K_0:=c\tilde d_1-\tilde c d_1 .
\]
At every common prime, both coefficient rows annihilate the same nonzero value row; their determinant is $K_0^3$, whence $G\mid K_0$. Since $Y'=G'R_1$ and $\widetilde Y'=G'R_2$ at such primes, the local phases cancel if and only if
\begin{equation}\label{p1:eq:cancel}
 R_2 c=R_1\tilde c,\qquad R_2d_1=R_1\tilde d_1\bmod P .
\end{equation}
Indeed, equality of the scaled rows is equivalent to \eqref{p1:eq:cancel} by injectivity of cubing, while any nonzero difference is a nonzero multiple of the same row, so varying $t$ along the fibre produces a nonconstant character. We denote the product of cancelling primes by $H_0$ and its degree by $h_0$.

The joint modulus is $B^2$, where $B:=\lcm(Y,\widetilde Y)$ has degree $2v-g$ and every prime (including shared primes) appears to order two. At the $2(v-g)$ degrees belonging to a single row and the $g-h_0$ noncancelling common degrees, the local bound is $4q^{-2}$, while on the $h_0$ cancelling degrees the value condition still costs $q^{-1}$. Each complete normalised coefficient is therefore bounded by
\begin{equation}\label{p1:eq:localcost}
 3^{-4v+2g+h_0+o(n)} .
\end{equation}
By \eqref{p1:eq:length}, the two numerator lengths are at most $L_+/2$ and $L_-/2$. Writing the numerators locally as $\xi,\zeta$, the common unit in Lemma~\ref{p1:lem:short-box-dual} and the fibre constraint force
\begin{equation}\label{p1:eq:support}
 Y\mid F,\quad \widetilde Y\mid\widetilde F,\qquad
 F:=d_1^3\xi-c^3\zeta,\quad \widetilde F:=\tilde d_1^3\xi-\tilde c^3\zeta.
\end{equation}
These congruences couple the two summands even when $G=1$, and we now bound their simultaneous solutions.

\begin{lemma}\label{p1:lem:two-group-variance}
Under \eqref{p1:eq:window}, the following hold:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Shared primes force $G\mid K_0$, with cancellation characterised by \eqref{p1:eq:cancel}.
\item The four contributions to \eqref{p1:eq:cs} admit bounds $3^{E_j/2+o(n)}$ with $E_j\le2(\Delta'-v)$ for $j=0,\parallel,1,2$.
\item There exists $c>0$ such that $\|\omega-1\|_2^2\ll3^{-cn}$ uniformly in the rows.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) was established above. For (b), we temporarily write $\Delta$ for the enlarged parameter $\Delta'$, so that $0\le b\le\Delta\le v$. Combining the outer factor in \eqref{p1:eq:cs} with both coefficient pairs yields exponent $-2v-2b+2(v+\Delta)=2\Delta-2b$ prior to counting moduli, frequencies, and local factors; below we double all exponents.

First, for nonparallel rows ($K_0\ne0$) at zero frequency, we choose $R_1,R_2,H_0$ in at most $3^{2(v-g)+h_0}$ ways. Given the first coefficient pair, \eqref{p1:eq:cancel} saves $\min(h_0,C_\pm/2)$ in the respective second boxes, while the remaining cofactor $G/H_0$ divides the now fixed nonzero $K_0$, costing $3^{o(n)}$. Combining these bounds with \eqref{p1:eq:localcost} gives
\[
 E_0:=4\Delta-4b-4v+4h_0-\min(2h_0,C_+)-\min(2h_0,C_-).
\]
This expression is weakly increasing in $h_0$; at $h_0=v$, the two minima sum to at least $2(v+\Delta)-b$ since $C_-\le2v$ and $C_+\le2v+b$, whence $E_0\le2(\Delta-v)$.

Second, for parallel rows ($K_0=0$), we count before completion. There are at most $3^{C_++o(n)}$ pairs of nonzero vectors (choosing $c,\tilde d_1$ and factoring their product when $c\tilde d_1\ne0$, and noting that zero product places both vectors on the same coordinate axis). The $3^{2v-g}$ possible moduli cancel against the probability $3^{-2v+g}$ of one value equation per prime in the uniform model. By \eqref{p1:eq:length}, the long column covers $B$ while the short column lacks at most $(3b/2-v)_+$ dimensions, so its maximum density relative to uniform costs at most three to this power. Consequently,
\[
 E_\parallel:=-4v-4b+2C_++(3b-2v)_+
 =2(\Delta-v)-2b+(3b-2v)_+\le2(\Delta-v).
\]

Third, for nonparallel rows at nonzero frequency, we have $L_+>0$, and the two polynomials in \eqref{p1:eq:support} cannot both vanish because their determinant is nonzero. If one vanishes, a nonzero entry of its row determines one numerator from the other at cost at most $3^{L_+/2}$, while the other polynomial determines its modulus up to $3^{o(n)}$ divisors; choosing $G$ among those divisors and the remaining cofactor freely costs $3^{v-g+o(n)}$. Hence
\[
 E_1:=4\Delta-4b-6v+2g+2h_0+L_+
 =4(\Delta-v)-b+2(h_0-g)\le2(\Delta-v).
\]
If neither polynomial vanishes, we choose both numerators first, after which each modulus divides a nonzero polynomial of degree $O(n)$, yielding
\[
 E_2:=4\Delta-4b-8v+4g+2h_0+L_++L_- .
\]
When $L_-=0$ this equals $E_1+2(g-v)$, whereas when $L_->0$ the lengths sum to $4v-8g$ and $E_2=4(\Delta-v)-4b+2h_0-4g\le2(\Delta-v)$. These cases exhaust the square, including the endpoints of the shorter box.

Restoring $\Delta'$, each squared estimate saves at least $950r$ in the exponent before $o(n)$ losses, while there are polynomially many degree strata and boundedly many slot subsets. After taking square roots, the choices of $J_0$ and low-rank frequencies cost at most $3^{9k_0+12k_0+4}$, leaving exponential savings in both the discarded ranges and the truncation errors. Since the zero fraction contributes $1$ up to the missing axes, Lemma~\ref{p1:lem:hankel} bounds the remaining squared mass and proves (c).
\end{proof}

\section{Cubic shifts and the two bilinear bounds}\label{p1:sec:burgess}
\subsection{From the conductor to a squarefree target modulus}

We present the common argument for two rows, including the case in which the two rows arise from squaring a single-row sum (where the two witnesses are inserted separately prior to squaring). We work with a good axis and primitive rows as in Section~\ref{p1:sec:dual} satisfying $\pi\nmid F_1F_2$, and we write
\[
 X=X_*+\pi w^3,\quad w\in\V_{m_0},\qquad
 F_i=A_i+B_iw^3,\quad B_i:=\pi L_i,\qquad C_i=W(B_i,A_i).
\]
The witness is constant on each coset; we assume $C_i\ne0$ and a total of $t_{\mathrm{tot}}$ degrees of witnessed primes, all avoiding their own slopes. We allow divisors of degrees $j_i$ to be summed on the two rows (setting $k:=j_1+j_2$), together with auxiliary divisors of degrees at most $z_0$. The parameters below satisfy
\begin{equation}\label{p1:eq:budget}
 m_0-k\gg_\eta n,\quad t_{\mathrm{tot}}\ge2m_0+9r,\quad
 4m_0-4r-2k-\bigl(2A+2l_1+2l_2+2r-2-t_{\mathrm{tot}}\bigr)\ge12r .
\end{equation}

\subsubsection*{Exceptional cosets}
Among primes of degree at least $r/20$, we exclude repeated factors of $C_i$ away from $B_i$, as well as factors there shared with $C_{3-i}$ or $B_{3-i}$ (in the shared cases, candidate primes divide $\mathcal H B_{3-i}$). At any candidate prime $P\nmid B_i$, we write $X=T^A+\sum_{j=0}^2T^j x_j^3$ with independent uniform boxes of lengths at least $\lfloor A/3\rfloor$. Because the matrix of values and first two derivatives of $1,T,T^2$ has determinant $2$, and the coefficients of $X'$ and $X''$ are both $\pi L_i^2$, the coefficient rows of $C_i$ and $C_i'$ in the three cubes have rank two modulo $P$. A single unit column therefore bounds the probability of a hit by $3^{-\min(\deg P,\lfloor A/3\rfloor)}$.

For a repeated factor, we examine each possible unit column $\gamma$ of $C_i$ in turn. Then $P$ divides $\gamma C_i'-\gamma'C_i$, which is independent of the corresponding cube. Whenever this choice can occur, a second column in $\gamma C_i'-\gamma'C_i$ is a nonzero polynomial by the rank test; fixing all variables except that second cube shows that the expression vanishes identically with probability at most $3^{-\lfloor A/3\rfloor}$, while otherwise we list its boundedly many large factors and test the original unit column last. Thus the total excluded probability is exponentially small. Because all exclusions depend only on the coset and factors on a row's own slope are constant there, all witnessed primes yield distinct simple nonconstant factors on every surviving coset.

\subsubsection*{Divisors and local multiplicities}
For either row $F$, the terms with $D\mid F$, $\deg D=j$, $N\mid F/D$, $\deg N\le z_0$, and weight $\mu(F/D)$ admit the expansion
\begin{equation}\label{p1:eq:strip}
 \sum_{\substack{H\mid F\\ \rad H\mid F/H}}\mu(F/H)
 \sum_{\substack{E\mid F/H\\\deg E=j-\deg H}}\mu(E)
 \sum_{\substack{N\mid F/H\\(N,E)=1\\\deg N\le z_0}} ,
 \qquad D=HE .
\end{equation}
Here the sums act on the original weight evaluated at $HE,N$. At a prime of multiplicity $\nu$, the outer tests force exponent $\nu-1$ in $H$ on nonzero terms, and the remaining choice places zero or one additional copy in $D$, proving \eqref{p1:eq:strip} even when $H$ and $E$ overlap (a bare M\"obius sign corresponds to $j=0,N=1$).

We shall choose a small $\kappa>0$ below, and we first remove $\deg H_i>\kappa n$ on the original full layers (before pairing if necessary). Any such $F_i$ admits $S^2\mid F_i$ with $\deg S>\kappa n/2$ (taking exponents $\lfloor\nu/2\rfloor$), so on a uniform monic layer the cost is bounded by $\sum_{j>\kappa n/2}3^{-j}$ times the subexponential multiplicities; we specify the layers in each application. Next, setting $Z_*:=B_1B_2C_1C_2 h_*$, we delete only divisor terms with $\deg(E_i,Z_*)>\kappa n$. Each squarefree candidate dividing $Z_*$ fixes one residue of $w$ by Frobenius (or has no solution at a slope prime), so this deletion costs $3^{-\min(\kappa n,m_0)+o(n)}$ and imposes no extra restriction on the remaining $w$.

We now fix $H_i,N_i$, set $J_i:=(E_i,Z_*H_1H_2N_1N_2)$, and write $E_i=J_i E_i^\circ$, fixing $J_i$ as well (its degree is at most $3\kappa n+2z_0$, with $3^{o(n)}$ choices). The two squarefree polynomials $E_i^\circ$ are coprime because any common prime would divide $h_*$. Putting
\[
 L_*:=H_1H_2N_1N_2J_1J_2,\quad d_*:=\deg L_*\le8\kappa n+6z_0\le r/100 ,
\]
we write $w=w_0+L_*u$ with $u\in\V_m$ and $m:=m_0-d_*$, and we average over $w_0\bmod L_*$ with probability measure. All fixed divisibility tests hold or fail uniformly throughout each class, since changes are multiples of $L_*^3$ before division by $H_i$ and hence still multiples of $L_*^2$ afterwards. At primes dividing $L_*$, we discard double zeros of $F_i/H_i$ and strip the fixed product $I_i$ of simple zeros while retaining $\mu(I_i)$. We then set
\begin{align*}
 \widetilde F_i&:=\widetilde A_i+\widetilde B_i u^3
 :=(A_i+B_iw_0^3+B_i L_*^3u^3)/(H_i I_i),\\
 \widetilde C_i&:=W(\widetilde B_i,\widetilde F_i)=L_*^3 C_i/(H_i I_i)^2\ne0 .
\end{align*}
The new slope vanishes at the removed primes while the new intercept is a unit there, and primitivity elsewhere follows from $(A_i,B_i)=1$. The conductor identity follows from cancellation of the derivative of the common denominator, and since $d_*<r/10$, no witnessed prime is removed.

\subsubsection*{Pellet's formula and degree accounting}
For a monic polynomial $F$ of degree $j$, Pellet's formula~\cite{Pellet1878,Stickelberger1897,Swan1962} gives $\mu(F)=(-1)^j\chi_3(\Disc F)$ with $\chi_3(0)=0$: on distinct roots, Frobenius acts on their Vandermonde product by $(-1)^{j-\#\{\text{prime factors}\}}$, while repeated roots give zero. For $F=\widetilde F_i$, $B=\widetilde B_i$, and $C=\widetilde C_i$, the resultant relation $\Res(F,C)=\Res(F,B)\Res(F,F')$ therefore yields
\[
 \mu(F)=(-1)^j\chi_3\left(
 \frac{(-1)^{\binom j2+j\deg C}\operatorname{lc}(C)^j}{\Res(F,B)}
 \right)\prod_{P^\nu\parallel C}\chi_P(F)^\nu ,
\]
where $\chi_P$ is the quadratic character on the residue field (extended by zero), arising via the norm to $\F_3$, and the denominator is nonzero and independent of $u$ upon reduction modulo $B$. At $P\nmid B$, choosing $t_P^3=\widetilde A_i/\widetilde B_i\bmod P$ renders the local factor a constant times $\chi_P(u+t_P)^\nu$ (preserving its zero even for even $\nu$), while at $P\mid B$ the factor is constant.

We choose an integer $b_1\in[r,2r]$ separated by $\gg_\eta n$ from all occurring prime degrees of size at least $r/2$; since there are only $O_\eta(1)$ such degrees, a gap exists. We take all nonconstant primes of degree at least $b_1$ as targets; they are simple and distinct, with total degree satisfying
\[
 R'\le\deg(C_1C_2)-t_{\mathrm{tot}}\le 2A+2(l_1+l_2)+2r-2-t_{\mathrm{tot}} ,
\]
while any new factors of $L_*$ are small. If $R'<2m-b_1$, we adjoin witnessed primes until first reaching this threshold; \eqref{p1:eq:budget} supplies enough primes, with overshoot less than $r/4$. For the resulting squarefree target product $\mathfrak q$, we put $R_q:=\deg\mathfrak q$, $E:=E_1^\circ E_2^\circ$, and $k':=\deg E\le k$, obtaining
\begin{equation}\label{p1:eq:4m}
 2m-b_1\le R_q\le4m-2b_1-2k'-5r,\qquad a_0:=m-b_1-k'\gg_\eta n .
\end{equation}
For the original targets this follows from \eqref{p1:eq:budget} and $4d_*\le r/25$, and for the enlarged set from $m_0-k\gg_\eta n$ with $2(m_0-k)>10r$ in all applications. By the chosen gap and greedy packing (so successive groups together exceed capacity), we group the remaining distinct primes into $O_\eta(1)$ products $Q_j$ of degree at most $b_1-H_0$ for some $H_0\gg_\eta n$, combining all factors at each such prime into one bounded function. Both the target roots and these small-modulus functions are independent of the remaining divisor pair.

\subsection{A twisted Burgess estimate with composite modulus}\label{p1:sec:moment}

After the preceding restrictions, the expression to be bounded is, up to constant phases,
\begin{equation}\label{p1:eq:moment}
 3^{-m}\sum_{\mathcal D}\beta_{\mathcal D}
 \sum_{\substack{u\in\V_m\\u\equiv u_E\bmod E}}
 \psi_*(u)\prod_j f_j(u\bmod Q_j)\prod_{P\mid\mathfrak q}\chi_P(u+t_P).
\end{equation}
Here $\mathcal D=(E_1^\circ,E_2^\circ)$ ranges over admissible pairs of fixed degrees; each divisor divides $\widetilde F_i$ on its row and is coprime to the slopes and conductors, so the residue $u_E$ is unique. We have $|\beta_{\mathcal D}|\le3^{o(n)}$ and $|f_j|\le1$. Because cubing is $\F_3$-linear, the induced twist is additive up to a constant, so we write $\psi_*=\mathbf e\circ\phi$ with $\phi$ linear on $\V_m$.

\subsubsection*{Multipliers preserving the twist}
To ensure that the multiplier space contains units at all target primes, we first consider all $v_0\in\V_{a_0}$ coprime to $\mathfrak q$. Since each prime removes a fraction $3^{-\min(\deg P,a_0)}$ and $\deg P>r/10$, there are $(1-o(1))3^{a_0}$ such units. We partition these units according to the linear functional $v\mapsto\phi(Ev_0v)$ on $\V_{b_1}$: for every functional $\lambda$ we set $W:=\ker\lambda$ and introduce the multiplier subspace
\[
 \mathcal K_{E,W}:=\{v_0\in\V_{a_0}:Ev_0 W\subset\ker\phi\}.
\]
For $W=\V_{b_1}$ we take its units (multipliers coprime to $\mathfrak q$), and for each hyperplane $W$ we take its units outside $\mathcal K_{E,\V_{b_1}}$. Because every nonzero functional has a unique kernel, these disjoint classes exhaust all units. Averaging the classes with their actual cardinality weights ensures that each shift box loses at most one dimension and there are at most $3^{b_1}$ possible spaces, without needing any lower bound on the unit count of an individual subspace.

For $v\in W$, the translation $u\mapsto u+Ev_0v$ preserves the box, the residue class modulo $E$, and the additive character. Averaging over eligible multipliers and shifts, we let $t_{\mathrm{crt}}$ denote the common root vector $(t_P)_P$ by CRT and write $\chi_{\mathfrak q}:=\prod_{P\mid\mathfrak q}\chi_P$; the target factor then becomes
\[
 \chi_{\mathfrak q}(Ev_0)\chi_{\mathfrak q}(\xi+v),\qquad
 \xi:=(u+t_{\mathrm{crt}})/(Ev_0)\bmod\mathfrak q .
\]

\subsubsection*{Counting coincident ratios}
Let $\nu(\xi)$ count all triples $(\mathcal D,u,v_0)$ producing this ratio, allowing every unit multiplier. We claim that
\begin{equation}\label{p1:eq:energy}
 \sum_\xi\nu(\xi)\le3^{m+a_0},\qquad
 \sum_\xi\nu(\xi)^2\le3^{m+a_0+o(n)} .
\end{equation}
The first bound is immediate from $3^{k'}3^{m-k'}3^{a_0}$. For a fixed ratio $\xi$, the points $(Ev_0,u)$ are collinear over $\F_3(T)$, since any three-point difference determinant vanishes modulo $\mathfrak q$ and has degree $<2m-b_1\le R_q$. Equal first coordinates force equal second coordinates by degree, and a single point permits at most $3^{o(n)}$ divisor pairs because $E\mid Ev_0\ne0$. Otherwise, two points determine a line $s_0u-r_0Ev_0=W_0$ with $s_0\ne0$ and coefficients of degree $O(n)$, whence
\[
 E_i^\circ\mid \widetilde A_i s_0^3+\widetilde B_i W_0^3 .
\]
The right-hand polynomial is nonzero, for otherwise $\widetilde A_i/\widetilde B_i$ would be a rational cube, contradicting $\widetilde C_i\ne0$. Thus each ratio uses at most $3^{o(n)}$ divisor pairs, and Cauchy--Schwarz reduces the total energy to the sum of energies for fixed pairs with this loss.

For a fixed pair we write $u=u_E+Ex$ with $x\in\V_{m-k'}$, taking the reduced representative of $u_E$. Setting $d_v:=v_0'-v_0$, equality of ratios gives
\[
 v_0(x'-x)=d_v\bigl(x+(u_E+t_{\mathrm{crt}})/E\bigr)\bmod\mathfrak q .
\]
We fix $x$ and $d_v$, noting that the left-hand side has degree $<m-k'+a_0\le R_q$. If the residue is nonzero, factoring its reduced representative yields $3^{o(n)}$ choices; if $d_v=0$, only the diagonal contributes; and if $d_v\ne0$ with zero residue, then after removing $(d_v,\mathfrak q)$ the remaining modulus has degree at least $R_q-a_0\ge m-k'$, leaving at most one $x$ per difference. Since $a_0\le m-k'$, the resulting counts are bounded by $3^{m-k'+a_0+o(n)}$ and $3^{2a_0}$, and summing proves \eqref{p1:eq:energy}.

\subsubsection*{Differencing and complete moments}
For a fixed triple we set
\[
 S:=\mathbb E_{v\in W}\chi_{\mathfrak q}(\xi+v)
 \prod_j f_j\bigl((u+Ev_0v)\bmod Q_j\bigr).
\]
After averaging the translations, the absolute value of \eqref{p1:eq:moment} is at most $3^{o(n)}$ times the average of $|S|$ with mass $3^{-m}$ per pair and residue-compatible $u$, under the uniform unit-multiplier measure. For each group $j$, we difference in the subgroup $W\cap Q_jR$ of dimension at least $H_0-1$: for any function $f$ invariant under a subgroup $U$ with $|f|\le1$, applying Cauchy--Schwarz on its cosets yields
\[
 |\mathbb E_v f(v)g(v)|^2\le
 \mathbb E_{h\in U}\mathbb E_v g(v+h)\overline{g(v)}.
\]
Iterating this step (with Cauchy--Schwarz on earlier directions) removes one group at each stage. When there are $D$ groups (including $D=0$), we obtain
\[
 |S|^{2^D}\le\mathbb E_{\mathbf h}|T_{\mathbf h}(\xi)|,\qquad
 T_{\mathbf h}(\xi):=\mathbb E_{v\in W}
 \prod_{\epsilon\in\{0,1\}^D}\chi_{\mathfrak q}(\xi+v+\epsilon\cdot\mathbf h).
\]
For fixed $W$, the direction spaces are common to all triples. Fixing one differing direction last and using $(Q_j,\mathfrak q)=1$, distinct vertices coincide modulo some target prime with probability $O_\eta(3^{1-\min(H_0,r/10)})$, so these bad directions contribute exponentially little under the original probability averages.

For the remaining good directions and any fixed positive integer $J$, we prove
\begin{equation}\label{p1:eq:complete}
 \sum_{\xi\bmod\mathfrak q}|T_{\mathbf h}(\xi)|^{2J}
 \ll_{\eta,J}3^{R_q-J(\min(b_1,r/10)-1)}+3^{R_q/2}.
\end{equation}
We expand $|T_{\mathbf h}(\xi)|^{2J}$ in $2J$ independent shifts $v_i$. If the product of translated linear factors becomes a square at some prime $P\mid\mathfrak q$, then every copy of the vertex set must share a root with another copy; joining copies by these coincidences produces a graph whose connected components all have size at least two, so a spanning forest has at least $J$ edges. Each edge fixes one shift modulo $P$ given its parent, at cost at most $3^{1-\min(b_1,\deg P)}$, and summing over boundedly many forests, vertices, and primes with the trivial complete bound yields the first term of \eqref{p1:eq:complete}. Otherwise, we apply the classical one-variable Weil bound~\cite{Weil1948} at each prime: the squarefree part $f$ of the product has positive degree $d\le 2J2^D$, so the curve $y^2=f(x)$ has genus $\lfloor(d-1)/2\rfloor$ and at most two points at infinity, whence counting affine points via the Hasse--Weil inequality gives $|\sum_x\chi_P(f(x))|\le(d-1)|P|^{1/2}+1$ (removing even powers changes the sum by at most the number of their roots). Since the number of target primes is bounded, CRT yields the second term.

We now equip the triples with the measure assigning mass $3^{-m}$ to each admissible $(u,\mathcal D)$ and averaging all unit multipliers (of total mass at most $1$), and push it forward to $(W,\xi)$ with masses $\rho_W(\xi)$. By \eqref{p1:eq:energy},
\[
 \sum_{W,\xi}\rho_W(\xi)^2\le 3^{-m-a_0+o(n)}.
\]
Jensen's inequality bounds the $2^D$-th power of the triple average by the bad-direction probability plus $B_{\mathrm{good}}:=\sum_{W,\xi}\rho_W(\xi)\mathbb E_{\mathbf h}1_{\mathrm{good}}|T_{\mathbf h}(\xi)|$, and a second application of Jensen's inequality together with Cauchy--Schwarz gives
\[
 B_{\mathrm{good}}^{2J}\le
 \left(\sum_{W,\xi}\rho_W(\xi)^2\right)
 \sum_W\mathbb E_{\mathbf h}1_{\mathrm{good}}\sum_\xi |T_{\mathbf h}(\xi)|^{2J}.
\]
Averaging the good directions for each $W$ and paying $3^{b_1}$ for the possible spaces $W$, we deduce from \eqref{p1:eq:complete} that the right-hand side is at most
\[
 3^{-m-a_0+b_1+o(n)}
 \left(3^{R_q-J(\min(b_1,r/10)-1)}+3^{R_q/2}\right).
\]
By \eqref{p1:eq:4m}, $R_q/2\le m+a_0-5r/2$, so even after paying $b_1\le2r$ the second term saves $r/2$. Choosing $J$ sufficiently large in terms of $\eta$ makes the first term exponentially small as well (with all powers fixed), proving an $O(3^{-c_1n})$ bound for~\eqref{p1:eq:moment} (including its subexponential weights) uniformly for $d_*\le r/100$. Finally, we choose positive $\kappa$ and $c_0$ small enough that $8\kappa n+6c_0n\le r/100$ for large $n$ and $2\kappa+2c_0<c_1/2$, which absorbs the choices of $H_i,N_i$ when $z_0\le c_0n$ and leaves exponential decay after the earlier deletions.

\subsection{The post-summed and fixed-progression estimates}

\begin{theorem}\label{p1:thm:macro}
Let $\eta \in (0, 1)$ and $A \ge 0$. There exist constants $C > 0$ and $c > 0$, depending only on $\eta$ and $A$, such that for every integer $n \ge 1$, every sign $\lambda \in \{+1, -1\}$, every nonzero target $h \in R$ with $\lambda \M_n + h = \M_n$, and every unitary additive character $\psi \in \widehat{\mathcal{A}}$:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
  \item Whenever $d, e \ge 0$ satisfy $18(d + e) \le (1 - \eta)n$ and $w : \M_d \times \M_e \to \C$ satisfies $\lvert w(D, M)\rvert \le (\tau(D)\tau(M))^A$ for all $(D, M) \in \M_d \times \M_e$, one has $\lvert S_{d,e}(\psi; h, \lambda, w)\rvert \le C \cdot 3^{-c n}$.
  \item Whenever $d, e \ge 0$ satisfy $19(d + e) + 6\min(d, e) \le (1 - \eta)n$ and $(D, M) \in \M_d \times \M_e$ satisfies $\gcd(D, M) = \gcd(D M, h) = 1$, one has $\lvert P_{D,M}(\psi; h, \lambda)\rvert \le C \cdot 3^{-c n}$.
\end{enumerate}
\end{theorem}

\begin{proof}
We first prove (a). In this proof the letter $A$ in the witness construction denotes the length of the variable box, independently of the fixed divisor-weight exponent in the statement. We set $F_1:=f$, $F_2:=\lambda f+h$, and $k:=d+e$. For $B\mid\rad h$ we expand
\[
 J_h(f)=\sum_{B\mid\rad h}\mu(B)1_{B\mid f},\qquad
 1_{B\mid f}=|B|^{-1}\sum_{u\bmod B}\mathbf e([uf]_B).
\]
Each inner expansion has coefficient norm one and yields another additive twist up to a constant, while there are only $3^{o(n)}$ outer terms; hence it suffices to bound the sum without $J_h$, uniformly in the twist. Writing its divisor factor as
\[
 \mathcal A(f):=\sum_{\substack{D\mid F_1,\ \deg D=d\\ M\mid F_2,\ \deg M=e}}
 w(D,M)\mu(F_1/D)\mu(F_2/M),
\]
we have $|\mathcal A|\le3^{o(n)}$ uniformly by the divisor bound, with both divisors still summed at this stage.

We take $A:=n$, $L_1:=1$, $L_2:=\lambda$, $\Delta_0:=2k+30r$, $v_0:=\Delta_0+1000r$, and $a:=s-1000r$. By the second equivalence in Lemma~\ref{p1:lem:branch4-polyhedron}, the margin required in \eqref{p1:eq:window} satisfies
\[
 a-6v_0-500r=s-12k-7680r
 \ge \tfrac23(n-18k)-7680r-1>0 .
\]
Applying Lemma~\ref{p1:lem:two-group-variance}(c) and Cauchy--Schwarz gives
\begin{align*}
 \mathbb E_f\psi(f-T^n)\mathcal A(f)
 &=\mathbb E_\pi\,3^{-s}\sum_{X_*}\omega_\pi(X_*)\,
 3^{-m_0}\sum_{w_1\in\V_{m_0}}\psi(X_*+\pi w_1^3-T^n)
                    \mathcal A(X_*+\pi w_1^3)\\
 &\quad+O(\|\omega-1\|_2\|\mathcal A\|_2),
\end{align*}
where $X_*$ runs over representatives of the $3^s$ cosets. Both the $L^2$ error and the contribution of exceptional cosets are exponentially small, since the inserted weight is polynomially bounded. Because both $F_i$ range over the full monic layer, the large-square deletion of Section~\ref{p1:sec:burgess} applies prior to conditioning on a coset.

On each remaining coset we set $t_{\mathrm{tot}}:=s+2k+30r$. Since $3m_0\in[A-r,A-r+2]$, we have $t_{\mathrm{tot}}\ge2m_0+9r$, $m_0-k>10r$, and
\[
 4m_0-4r-2k-(2n+2r-2-t_{\mathrm{tot}})
 =3m_0-n+24r+2\ge23r+2 .
\]
We expand the two divisor sums via \eqref{p1:eq:strip} with $N_i=1$, $j_1=d$, and $j_2=e$. After fixing $H_i,J_i,w_0$ as above, the weight depends on the remaining divisor pair only through
\[
 w(H_1J_1E_1^\circ,H_2J_2E_2^\circ)
 \prod_{i=1}^2\mu(J_iE_i^\circ)\mu(I_i)
\]
up to fixed local constants, and is therefore independent of the translated variable. The two congruences combine into the single class $u_E\bmod E$ in \eqref{p1:eq:moment} with $k'\le k$, while the original normalisation is $3^{-d_*}3^{-m}$ (the first factor averaging $w_0$). Since the number of divisor pairs was already accounted for in \eqref{p1:eq:energy}, Section~\ref{p1:sec:moment} yields exponential decay after summing all fixed choices. Averaging over cosets and axes and restoring the coprimality expansion proves (a).

For (b), we set $A:=n-d-e$ and order the two given rows by increasing slope degree. Each row is primitive by $M a_D-\lambda D a_*=h$ and $(DM,h)=1$, with row determinant $\pm h$, $l_1=\min(d,e)$, and $l_1+l_2=d+e$. Taking $k:=0$ and $\Delta_0:=2(d+e)+30r$, we obtain (again via Lemma~\ref{p1:lem:branch4-polyhedron})
\[
 a-6v_0-4l_1-500r
 \ge\tfrac23(n-19(d+e)-6l_1)-7680r-1>0 .
\]
The same witness insertion on the full $X$-layer costs at most $\|\omega-1\|_2$. In the original order the individual conductor degrees are bounded by
\[
 n+e-d+r-1,\qquad n+d-e+r-1,
\]
whose leading degree budget is $(n+e-d)+(n+d-e)=2n$ (cancellation of leading terms can only lower the degree). Hence, setting $t_{\mathrm{tot}}:=s+2(d+e)+30r$, we have $R'\le2n+2r-2-t_{\mathrm{tot}}=2n-t_{\mathrm{tot}}+O(r)$ and
\[
 4m_0-4r-(2n+2r-2-t_{\mathrm{tot}})=3m_0-A+24r+2\ge23r+2.
\]
Thus all inequalities in \eqref{p1:eq:budget} hold; since there are no variable divisors and $m=m_0$, applying \eqref{p1:eq:moment} with $E=1$ proves (b) for large $n$, and increasing the constants covers the bounded initial degrees.
\end{proof}

\begin{corollary}\label{p1:cor:pointwise}
There exist absolute constants $C_0 > 0$ and $c_0 > 0$ such that for every integer $n \ge 1$, every sign $\lambda \in \{+1, -1\}$, every nonzero target $h \in R$ with $\lambda \M_n + h = \M_n$, and every $\psi \in \widehat{\mathcal{A}}$, one has $\lvert C_n(\psi; h, \lambda)\rvert \le C_0 \cdot 3^{-c_0 n}$.
\end{corollary}

\begin{proof}
Applying the proof of Theorem~\ref{p1:thm:macro}(a) with $d=e=0$, $\eta:=1/2$, and $w:=1$, the estimate obtained before restoring $J_h$ yields the assertion directly. Alternatively, the stated coprime estimate alone suffices: partitioning by $B:=(f,h)$ (necessarily squarefree on nonzero terms), degrees above $n/2$ cost at most $\tau(h)3^{-n/2}$, while for smaller degrees we set $f=BX$ and $g=B(\lambda X+h/B)$. The gcd condition and the two signs give
\[
 J_{h/B}(X)\,1_{(B,X)=1}1_{(B,\lambda X+h/B)=1}\,\mu(X)\mu(\lambda X+h/B)
\]
on the new layer, since $\mu(B)^2=1$. Expanding the two extra indicators by inclusion--exclusion and additive orthogonality as above, we apply Theorem~\ref{p1:thm:macro}(a) at degrees zero with target $h/B\ne0$ and layer length $n-\deg B\ge n/2$; the normalisation contributes $|B|^{-1}$ and there are $3^{o(n)}$ divisor choices.
\end{proof}

\begin{example}\label{p1:ex:macro}
We evaluate Definition~\ref{p1:def:model} and Theorem~\ref{p1:thm:macro} in two concrete regimes.
\begin{enumerate}[label=(\roman*),nosep]
  \item \emph{Exact degree-$5$ correlations.} Let $n = 5$, so $\lvert\M_5\rvert = 3^5 = 243$, and let $\psi_1 \in \widehat{\mathcal{A}}$ be the nontrivial character $\psi_1(\sum_j u_j T^j) := \zeta_3^{u_0 + u_1}$ ($\zeta_3 := e^{2\pi i / 3}$). Direct enumeration over all $243$ monic degree-$5$ polynomials gives:
  \begin{itemize}[nosep]
    \item For the twin-prime shift $h = 1, \lambda = +1$: $C_5(1; 1, +1) = \tfrac{36}{243} = \tfrac{4}{27} \approx 0.1481$ and $\lvert C_5(\psi_1; 1, +1)\rvert^2 = \tfrac{7}{6561} \approx 0.0011$.
    \item For the degree-$2$ shift $h = T^2 + T, \lambda = +1$: $C_5(1; T^2 + T, +1) = -\tfrac{15}{243} = -\tfrac{5}{81} \approx -0.0617$, $\lvert C_5(\psi_1; T^2 + T, +1)\rvert^2 = \tfrac{1}{2187} \approx 0.0005$, and at divisor level $(d, e) = (1, 1)$ the bilinear sum vanishes identically: $S_{1,1}(1; T^2 + T, +1) = 0$.
    \item For the Goldbach reflection target $h = 2 T^5, \lambda = -1$ (so $g(f) = 2 f + 2 T^5 \in \M_5$ and $f + g(f) = 2 T^5$): $C_5(1; 2 T^5, -1) = \tfrac{42}{243} = \tfrac{14}{81} \approx 0.1728$ and $\lvert C_5(\psi_1; 2 T^5, -1)\rvert^2 = \tfrac{16}{6561} \approx 0.0024$.
  \end{itemize}
  \item \emph{Macroscopic versus fixed-progression budget at $n = 180$.} Take $n = 180$ and margin $\eta = 1/10$, so $(1 - \eta)n = 162$. Theorem~\ref{p1:thm:macro}(a) covers all pairs $(d, e)$ with $d + e \le 9$, including the diagonal point $(d, e) = (4, 4)$ ($18 \cdot 8 = 144 \le 162$) and asymmetric pairs such as $(9, 0)$. By contrast, along an individual pre-fixed progression $(D, M)$, Theorem~\ref{p1:thm:macro}(b) requires $19(d + e) + 6\min(d, e) \le 162$, which at $d = e = 4$ evaluates to $19 \cdot 8 + 6 \cdot 4 = 176 > 162$ and restricts the diagonal to $d = e \le 3$ ($44 \cdot 3 = 132 \le 162$). Absorbing $(D, M)$ into the post-summed variables therefore strictly enlarges the admissible diagonal at $n = 180$ from $d = 3$ to $d = 4$.
\end{enumerate}
\end{example}

\section{Single-row variable divisors and Selberg sieve assembly}\label{p1:sec:singlerow}

While Theorem~\ref{p1:thm:macro}(a) provides exponential saving for $d + e < n / 18$, reaching the bilinear Selberg sieve threshold $d, e < n / 6$ requires controlling single-row variable-divisor sums in which one polynomial $f = D U$ carries a divisor $D$ of degree $x$ up to $(1/6 - \sigma)n$, paired against a divisor $M$ of degree $y \le x$ and a prime-sieve auxiliary modulus of degree $z$.

\subsection{The Wronskian--Poisson single-row branch}

Let $x \ge y \ge 0$ and $z \ge 0$ be degree parameters with $x + y < n$. After factoring out fixed divisors of degrees $x$ and $y$, the remaining cubic-shift dimension is $m := (n - x - y) / 3$, while the single-row Wronskian witness budget extracts $t := m + 2 x + 2 z$ degrees of small prime factors at dual completion excess $\Delta_1 := t - 2 m = 2 x + 2 z - m$. Applying the four-dimensional value-derivative jet completion of Lemma~\ref{p1:lem:short-box-dual} to the single-row witness requires twice the excess $2 \Delta_1$ to stay strictly below both the non-shared dual capacity $t - 4 x$ and the coupled $(D, M)$ dispersion budget $x + y$.

\begin{lemma}\label{p1:lem:branch4-polyhedron}
For rational $n,x,y,z$ with the parameters above,
\[
  2 \Delta_1 < \min(t - 4 x,\; x + y) \iff \bigl(7 x + y + 2 z < n \;\text{and}\; 11 x - y + 12 z < 2 n\bigr).
\]
Similarly, the macroscopic inequality $2 n / 3 > 6 \cdot 2(d + e)$ is equivalent to $18(d + e) < n$, and for $0 \le e \le d$ the fixed-progression inequality $2(n - d - e)/3 > 6 \cdot 2(d + e) + 4 e$ is equivalent to $19(d + e) + 6 e < n$.
\end{lemma}

\begin{proof}
Substituting $\Delta_1 = t - 2 m = 2 x + 2 z - m$ gives $2 \Delta_1 - (t - 4 x) = t - 4 m + 4 x = 6 x + 2 z - 3 m = 6 x + 2 z - (n - x - y) = 7 x + y + 2 z - n$, so $2 \Delta_1 < t - 4 x$ holds if and only if $7 x + y + 2 z < n$. Likewise, $3(2 \Delta_1 - (x + y)) = 3(4 x + 4 z - 2 m - x - y) = 9 x - 3 y + 12 z - 2(n - x - y) = 11 x - y + 12 z - 2 n$, so $2 \Delta_1 < x + y$ holds if and only if $11 x - y + 12 z < 2 n$. The remaining two equivalences follow by multiplying through by $3 / 2$.
\end{proof}

\subsection{Four estimates for the single-row witness}\label{p1:sec:branches}

Working in the setting of Definition~\ref{p1:def:single}, we fix $M$ and a unit class $D\bmod M$, choose $a_*\in\V_y$ satisfying $\lambda D a_*+h\equiv 0\pmod M$, and set
\[
 A:=n-x-y,\quad X=a_*+M X_0,\quad X_0\in\M_A,\quad
 a_D:=(\lambda D a_*+h)/M,\qquad G=\lambda D X_0+a_D .
\]
For $M=1$ this reduces to $a_*=0$, and the resulting row is primitive. We employ the one-row witness of Definition~\ref{p1:def:witness} with $\pi\nmid Dh$ and
\[
 t:=\lfloor A/3\rfloor+2x+2z+10r,\qquad
 \Delta:=t-s=2x+2z-A/3+29r/3+O(1),
\]
requiring its primes only to avoid $D$ and $\pi$. With the parameters $A',k_0,\ell$ of Section~\ref{p1:sec:dual}, we shall establish
\begin{equation}\label{p1:eq:singleL2}
 3^{-x-y}\sum_{D,M}^{*}\mathbb E_{X_0}|\mathbb E_\pi\omega_\pi(X_0)-1|^2\ll3^{-cn},
\end{equation}
where the star imposes $(D,M)=(DM,h)=1$ and the witness tests $Q\mid W(\pi\lambda D,G)$. Since $y\le x$, every branch yields $A\ge6z+\eta n$, and we have $3t-A'\ge2r$. High ranks are controlled by Lemma~\ref{p1:lem:hankel}. When $\Delta\le-r$, the untruncated nonzero part satisfies~\eqref{p1:eq:mass} and restoring the zero conductor costs at most $3^{t-s+o(n)}$, while removing $\pi\mid G$ elsewhere costs $3^{-r+o(n)}$; these bounds suffice even after summing over the low ranks.

Assume now that $\Delta>-r$, which forces $x>100r$ by the lower bound on $A$. For each low frequency, we call a maximal prime power dividing $D$ \emph{bad} if its exponent is at least two or its underlying prime divides $p$, and we discard labels whose bad part has degree exceeding $r$ using the bounded truncated weight. If the repeated part has degree exceeding $r/2$, then there exists $S^2\mid D$ with $\deg S>r/6$. If instead the $p$-supported part has degree exceeding $r/2$, then it possesses a divisor of degree in $(r/2,r/2+3k_0]$ supported on $p$; there are $3^{o(n)}$ such divisors, because for each fixed $\epsilon>0$ their count is at most
$3^{\epsilon O(n)}\prod_{P\mid p}(1-|P|^{-\epsilon})^{-1}$, and the product is $3^{o(n)}$ since the number of prime divisors is $o(n)$. Letting $\epsilon\to 0$, we deduce that the discarded proportion is at most $3^{-r/6+o(n)}$. Every remaining $D$ admits a simple prime factor, so $G/(\pi\lambda D)$ cannot be a cube and its conductor never vanishes. Consequently, the untruncated error is polynomially bounded, and a first absolute moment estimate suffices to control its second moment.

The proper part of $G/(\lambda D)$ has unit numerator $c_D:=\lambda^{-1}h/M\bmod D$ over $D$, while its polynomial part has leading term $\lambda^{-1}T^A$. Up to a label phase, \eqref{p1:eq:phase} expresses the error at this frequency as
\begin{equation}\label{p1:eq:label}
 b(D,M):=\frac{3^{-t}}{p_0}
 \sum_{\substack{Q,H\ne0\\(D,Q)=1}}
 \mathbf e\left([T^{-1}]\theta\lambda^{-1}T^A-[c_D\theta]_D\right)
\end{equation}
over the prescribed fractions. In particular, $[c_D\theta]_D=[c_D(U/Q^2+J_0)]_{Dp^3}$ by first reducing modulo $Dp^3$, and we may absorb the label-dependent density into the weight at polynomial cost. In what follows, all label sums are normalized by their full sizes, and we bound the square of the first absolute moment uniformly at each good axis, allowing zero weights for omitted labels.

\subsubsection*{Branch I. Completion for fixed numerator}
For each $D$, we maximize over the unit numerator $c_D$ and linearize the absolute value with a unimodular scalar. Fixing $J_0$, we set $j:=\lceil(t+\ell+r)/3\rceil$ and $W:=2j$. By the factorization in~\eqref{p1:eq:mass}, applying Cauchy--Schwarz in $(U,Q)$ incurs at most $3^{W+o(n)}$ choices. Inside the resulting nonnegative square, we retain the constraint $(\pi UQ)''=0$ while extending $Q$ to all $Z\in\V_{t+1}$ satisfying that equation, keeping the unit conditions $(Z,Dp)=1$ inside the label sum. Here $U$ and $Q$ determine the numerator, the infinity phase, and the frequency test; since the $J_0$ term in the finite phase depends only on the label, all remaining label dependence enters through $\mathbf e(-[c_D U/Z^2]_{Dp^3})$ and the unit test. The outer factor is $3^{W-2t+o(n)}$, and for each $0\ne U\in\V_\ell$ the enlarged variable $Z$ ranges over a linear space.

Expanding the square over pairs $D,\widetilde D$, we set $B':=p^3\lcm(D,\widetilde D)$ and $g:=\deg(D,\widetilde D)$, and let $E$ denote the product of good simple primes dividing one of $D,\widetilde D$ and not the other. Then $\deg E\ge2x-2g-2r$ and $\deg B'\le2x-g+9k_0$. At each prime $P\mid E/(E,U)$, every unnormalized additive Fourier coefficient of the inverse-square phase is bounded by $3|P|^{1/2}$: on units the phase takes the form $a/X^2+bX$ with $a\ne0$, so $b=0$ reduces after inversion to a quadratic Gauss sum, whereas $b\ne0$ is governed by the one-dimensional nondegenerate torus theorem used in Lemma~\ref{p1:lem:torus} on $[-2,1]$, whose endpoint exponents are nonzero modulo three. Bounding every remaining prime power trivially by its full size and applying orthogonality on the image of the linear space modulo $B'$ to average complete transforms over its annihilator, we find that the absolute sum in $Z$ is at most
\[
 z_U(B')\,3^{x+r+9k_0+o(n)} |(E,U)|^{1/2},
\]
where $z_U(B')$ counts kernel vectors, including zero.

For the zero vector, we sum $|(E,U)|^{1/2}$ by expanding over divisors $S\mid E$; each $S$ accounts for a proportion at most $|S|^{-1}$ among nonzero $U$, contributing $3^{\ell+o(n)}$. For a nonzero kernel vector, both labels divide $Z$. Factoring $\pi UZ=C^3+TE_1^3$ with $C,E_1\in\V_j$, we observe that any prime of $(E,U)$ divides the product twice, hence divides $E_1$ by differentiation and therefore divides $C$ as well. Each nonzero product allows $3^{o(n)}$ choices for $U,Z,D,\widetilde D$. Summing over common divisors yields
\[
 \sum_{(C,E_1)\ne(0,0)}|(C,E_1)|^{1/2}
 \le3^{2j}\sum_{i<j}3^{-i/2}\ll3^W,
\]
which, after label normalization, contributes $3^{W-2x+o(n)}$. Restoring the at most $3^{9k_0}$ choices of $J_0$ before squaring, we obtain
\[
 \left(3^{-x-y}\sum^*|b(D,M)|\right)^2
 \le3^{2(W-t)+r+27k_0+o(n)}(3^{x+\ell-W}+3^{-x}).
\]
Since $W=2t-2A'/3+2r/3+O(1)$, the two exponents are $5x+4z-A$ and $3x+4z-2A/3$ up to $30r+O(1)+o(n)$, which rewrite as $6x+y+4z-n$ and $(11x+2y+12z-2n)/3$. Both are negative with linear margin in Branch~I.

\subsubsection*{Branch II. Orthogonality in the label}
For fixed $D$, the map $M\mapsto c_D$ is injective because $h$ is a unit and the difference of two distinct monic polynomials $M$ has degree $<y\le x$. Applying Cauchy--Schwarz to the label average and enlarging the sum of squares over $M$ to all residues $c\bmod D$, we incur a factor $3^{x-y}$ from orthogonality and force
\[
 D\mid H\widetilde Q^2-\widetilde H Q^2 .
\]
When the two fractions are unequal, the right-hand side is nonzero, so only $3^{o(n)}$ choices of $D$ survive out of $3^x$; the squared mass from~\eqref{p1:eq:mass} thus contributes exponent $2\Delta-y+12k_0+o(n)$. When the fractions coincide, let $B$ be the reduced pole product. The nonzero proper part of $p^3\theta$ has denominator $B^2$ and degree $<-A'$, whence $\deg B>A'/2$. Every representation must satisfy $B\mid Q$, and fixing $Q$ determines $H$, so the normalized multiplicity is at most $3^{-A'/2+o(n)}$. Multiplying by one absolute mass gives exponent $x-y-A'/2+\Delta+6k_0+o(n)$. In Branch~II,
\[
 A\ge6x-3y/2+6z+\eta n\ge 9x/2+6z+\eta n ,
\]
so $2\Delta-y\le-2\eta n/3+20r+O(1)$, and $x-y-A/2+\Delta=3x-y+2z-5A/6+O(10r+1)$ is likewise negative with linear margin.

\subsubsection*{Branches III and IV. The common square}
We linearize separately for each pair $(D,M)$ and fix $J_0$, writing $Z=Q$ and $V=\pi U$. Passing to the reduced bases of Section~\ref{p1:sec:torus}, we set
\[
 b:=w-u,\quad B_0:=\lceil(\ell+r)/3\rceil,\quad
 N:=2B_0-\lfloor t/3\rfloor=\Delta+r+6k_0+O(1),\quad
 L_*:=N+(b-N)_+/2 .
\]
Here $N>0$ for large $n$. Whenever $b>N+100r$, counting $Z$ and coefficient pairs directly bounds the first moment by $3^{L_*-b+o(n)}\le3^{-50r+o(n)}$. For the remaining range, we apply Cauchy--Schwarz in $(Z,V)$, placing all label-independent phases and constraints in the first factor. Each pair admits at least $3^{b+1}$ basis representations together with its corresponding coefficient vector (which may vary with the basis). As in~\eqref{p1:eq:cs}, the first count costs $3^{t-b+L_*+O(1)}$ and the enlarged second count $3^{t+L_*-b+O(1)}$. Hence the squared bound is $3^{2L_*-2b+o(n)}$ times the box average of
\begin{equation}\label{p1:eq:singleSquare}
 1_{\pi\mid V}\left|3^{-x-y}\sum_{D,M} a_{D,M}1_{(Z,Dp)=1}
 \mathbf e(-[c_D U/Z^2]_{Dp^3})\right|^2 ,
\end{equation}
where $|a_{D,M}|\le1$ after polynomial losses. We retain $(c,d_1)\ne(0,0)$ and extend the columns before expanding the square.

For a pair of labels $(D,M),(\widetilde D,\widetilde M)$, we write $G_0:=(D,\widetilde D)$, $g:=\deg G_0$, $D_0:=D/G_0$, and $\widetilde D_0:=\widetilde D/G_0$. Freezing both columns modulo $\pi^2p^6$ times the squares of both bad parts costs at most $8r$ digits per column and accommodates division by $\pi$, differentiation, and every bad prime power. Primes occurring in either bad part are removed from both sides, with total degree at most $2r$. On the remaining simple primes of the least common multiple, the phase reduces to the first transform of Section~\ref{p1:sec:torus}. At a prime occurring on only one side, its row is nonzero unless $P\mid(c,d_1)$. At a shared prime outside this greatest common divisor, the coefficient cancels if and only if
\[
 c_D\widetilde D_0=c_{\widetilde D}D_0\bmod P,
 \qquad\text{equivalently}\qquad D_0 M=\widetilde D_0\widetilde M\bmod P ,
\]
where the first congruence follows from clearing to a common denominator and the second from substituting the definition of $c_D$.

Let $h_0$ denote the total degree of primes dividing $(c,d_1)$, and let $b_0\le g$ denote the remaining cancelling degree. For fixed coefficients, the relative label count is at most
\begin{equation}\label{p1:eq:labels}
 3^{-g-h_0-\min(b_0,y)+o(n)}.
\end{equation}
Indeed, we distribute divisors of the nonzero greatest common divisor among $G_0,D_0,\widetilde D_0$ on these disjoint good parts; their total degrees before the divisibility constraints sum to $2x-g$, and enforcing the prescribed divisibility saves $h_0$. Choosing the cancellation product among divisors of $G_0$ and fixing $M$, the final congruence determines $\widetilde M$ modulo that product and thus saves $\min(b_0,y)$ (this remains valid when one coefficient vanishes). The active degree $l$ therefore satisfies $l\ge2x-g-h_0-b_0-2r$.

\emph{Branch III.} In this branch we have $A\ge0.95n$, $t>s-r$, and $2\Delta\le x+y-2\eta n/3+20r+O(1)$, whence $b\le N+100r\le x+y+110r$ and $u=(\lfloor t/3\rfloor-b)/2>2x+10r$, so the columns cover every remaining jet uniformly. Applying the zero-frequency transform yields a saving of at least $|P|^{-1}$ per active prime up to bounded constants. Together with~\eqref{p1:eq:labels}, the resulting exponent is at most
\[
 -l-g-h_0-\min(b_0,y)\le -2x+b_0-\min(b_0,y)+2r\le-x-y+2r .
\]
Since $2L_*-2b\le2N$, this establishes exponential decay.

\emph{Branch IV.} Here we apply completion on the short columns. At inactive primes with zero total frequency we bound the local factor trivially by $1$; both numerators are then divisible by the square of the product of these primes, so we divide out this square before counting frequencies. At the remaining inactive primes we use the bound $O(|P|^{-2})$. The surviving modulus degree $j$ lies in $[l,2x-g]$, with $3^{o(n)}$ subset choices. By Lemma~\ref{p1:lem:short-box-dual}, the numerator lengths are bounded by
\[
 H_\pm:=(2j-t/2\pm3b/2+10r)_+ .
\]
For a nonzero numerator pair, let $B$ be the product of active primes where both derivative frequencies vanish. Both numerators are divisible by $B$, and a nonzero numerator has length strictly exceeding $\deg B$, so counting multiples in the longer box exactly offsets the potential $|B|$ loss from the first transform. For the all-zero pair, every active prime admits the stronger bound directly. Distinguishing zero, one, or two positive lengths, we deduce that the box exponent is at most
\[
 -2j+H_++H_-\le-\min(2j,t-2j)+3b/2+20r .
\]
Combining the $2j$ saving with~\eqref{p1:eq:labels} yields at least
$4x-g-h_0-2b_0+\min(b_0,y)-4r\ge x+y-4r$,
since $h_0\le2x-g-b_0$ and $b_0\le x$, while the complementary saving is at least $t-4x$. Moreover, $2L_*-2b+3b/2\le2N+100r$ even when $b>N$. Consequently, the squared exponent is bounded by
\[
 2\Delta-\min(x+y,t-4x)+O(150r+1)+o(n).
\]
Substituting $t=A/3+2x+2z$ and $\Delta=2x+2z-A/3$ produces the two main exponents $(11x-y+12z-2n)/3$ and $7x+y+2z-n$; by Lemma~\ref{p1:lem:branch4-polyhedron}, the inequalities defining Branch~IV make both exponents negative with linear margin.

Across all four branches, the rounding terms, fixed moduli, and the costs $9k_0$ for $J_0$ and $12k_0+4$ for frequencies in the first moment contribute less than $500r+o(n)$ to the main squared bounds, while the discarded ranges save at least $r/6+o(n)$ in the first moment prior to those two costs. Polynomial boundedness of the truncated coefficients upgrades the first moment to a second moment, and applying Jensen's inequality in the axes together with Parseval establishes~\eqref{p1:eq:singleL2}.

\subsection{Four-branch Selberg assembly}

To pass from single-row variable-divisor bounds to the four-term bilinear correlation $S_{d,e}(\psi; h, \lambda)$ on $[0, 1/6 - \sigma]^2$, we telescope the four-fold product via an algebraic identity and normalize the Selberg sieve weights by their diagonal quadratic form.

For positive weights $\varphi$ on a finite nonempty set $E$ put $G:=\sum_{r\in E}\varphi(r)^{-1}$ and $\rho_r:=\varphi(r)^{-1}/G$.

\begin{lemma}\label{p1:lem:selberg-quadratic}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
  \item In any commutative ring $\mathcal{R}$, all elements $B_1, B_2, B_3, B_4 \in \mathcal{R}$ satisfy
  \[
    1 - B_1 B_2 B_3 B_4 = (1 - B_1) + B_1(1 - B_2) + B_1 B_2(1 - B_3) + B_1 B_2 B_3(1 - B_4).
  \]
  \item The harmonic sum $G$ is positive, and the weights above satisfy $\sum_{r \in E}\rho_r = 1$ and
  \[
    \sum_{r \in E} \varphi(r)\,\rho_r^2 = G^{-1},
  \]
  which is minimal among all real weights $(x_r)_{r \in E}$ satisfying $\sum_{r \in E} x_r = 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Expanding the right-hand side of (a) cancels $-B_1 + B_1$, $-B_1 B_2 + B_1 B_2$, and $-B_1 B_2 B_3 + B_1 B_2 B_3$. For (b), since $E$ is nonempty and $\varphi(r)^{-1} > 0$ for each $r \in E$, $G > 0$. Summing $\varphi(r)(\varphi(r)^{-1} / G)^2 = \varphi(r)^{-1} / G^2$ over $r \in E$ gives $G / G^2 = G^{-1}$. For any real weights $x_r$ with $\sum_{r \in E} x_r = 1$, Cauchy--Schwarz gives $1\le G\sum_{r \in E}\varphi(r)x_r^2$, establishing minimality.
\end{proof}

\begin{theorem}\label{p1:thm:singlerow}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
  \item For every $\eta\in(0,1)$ and fixed $B\ge0$ there are $C_1,B_1,c_0,c_1>0$ such that for $(x,y,z)\in\mathcal B_\eta(n)$ and $0\le z_0\le c_0n$ the sum of Definition~\ref{p1:def:single} satisfies $|\mathcal S_{x,y,z}|\le C_1 n^{B_1}3^{-(x-y)/2}+C_1 3^{-c_1n}$ uniformly in all admissible weights, targets and characters.
  \item For every $\sigma \in (0, 1/6)$, there exists $C_{\mathrm{sieve}}(\sigma) > 0$ such that whenever $n \ge 2$ and $\max(d, e) \le (1/6 - \sigma)n$, every admissible $(h, \lambda)$ and $\psi \in \widehat{\mathcal{A}}$ satisfy
  \[
    \lvert S_{d,e}(\psi; h, \lambda)\rvert \le C_{\mathrm{sieve}}(\sigma)\left(\frac{\log n}{n}\right)^4.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), we insert the witness via~\eqref{p1:eq:singleL2}, whose replacement error is exponentially small by Cauchy--Schwarz and the uniform divisor bound. Before pairing, we remove large factors $H$ as in~\eqref{p1:eq:strip}: each original $f$ has $3^{o(n)}$ divisors $D$ and $g=MG$ ranges over the complete layer, while for fixed $M$ the quotient $G$ is uniform with normalizing mass $3^{-y}$, whose sum over $M$ is $1$.

The resulting average carries measure $3^{-x-y}\sum_{D,M}^*\mathbb E_{\pi,X_0}$. Grouping $D$ by its unit residue class $a\bmod M$ fixes $X=a_*+MX_0$ within each class, with $3^{x-y}$ candidate values of $D$ before exclusions. Writing $U_D:=\beta(D)\psi(DX-T^n)\omega_{\pi,D}(X_0)W_M^*(G_D)$ (with omitted terms set to zero) and applying Cauchy--Schwarz, we bound the squared sum by the product
\[
 \left(3^{-2y}\sum_{M,a}\mathbb E_{X_0}|\alpha(X)|^2\right)
 \left(3^{-2y}\sum_{M,a}\mathbb E_{\pi,X_0}
       \left|3^{y-x}\sum_{D\equiv a\bmod M} U_D\right|^2\right).
\]
The first factor is polynomially bounded because $a\mapsto a_*$ permutes unit classes. For the diagonal contribution to the second factor, we leave $|W_M^*|^2$ intact; after accounting for the extra normalization $3^{y-x}$, the remaining mean is polynomial by counting $D\mid f$, $M\mid g$ and applying Cauchy--Schwarz to divisor moments on each complete layer. Indeed, letting $\tau_k(F)$ denote the number of ordered factorizations of $F$ into $k$ monic polynomials, we have $\tau^j\le\tau_{2^j}$ for every integer $j\ge 1$ by inspecting prime powers, and the mean of $\tau_k$ in degree $n$ equals $\binom{n+k-1}{k-1}$ by choosing the factor degrees.

For distinct labels $D_1,D_2$ in the same class modulo $M$, we have
\[
 D_2G_1-D_1G_2=h(D_2-D_1)/M\ne0.
\]
The product of twists is a constant multiple of an additive character in $X_0$, and we exclude axes dividing $M(D_2-D_1)$ at a cost of $3^{-r+o(n)}$. The row determinant is a nonzero unit multiple of the displayed polynomial, and each row carries $t$ witnessed degrees which become disjoint once the exceptional cosets are removed. Applying the method of Section~\ref{p1:sec:burgess} with $l_1=l_2=x$, $k=2z$, and $t_{\mathrm{tot}}=2t$, we verify the required budget inequalities from
\begin{align*}
 4m_0-4r-4z-2(A+r+2x-1-t)&\ge38r/3-O(1),\\
 2m_0-4z&\ge2\eta n/3-2r/3,\qquad 2t\ge2m_0+9r .
\end{align*}
The expansion~\eqref{p1:eq:strip} now retains both auxiliary divisors $N_i$, and the weight together with its conjugate depends solely on the divisor labels. Thus~\eqref{p1:eq:moment} gives uniform exponential decay for $z_0\le c_0n$. Because the pair count is already normalized, taking square roots completes the proof of~(a).

For (b), we choose $\epsilon:=\min(1/100,\sigma/2)$ and $r_1:=\lfloor\epsilon n\rfloor$. If $\min(d,e)<r_1/2$ and $\max(d,e)\le r_1$, the bound follows directly from Theorem~\ref{p1:thm:macro}(a). Otherwise, in this small-minimum regime, we orient the larger degree as $x$, set $y:=\min(d,e)$ and $z:=0$, noting that interchanging $f$ and $g$ replaces the target by $-\lambda^{-1}h$ while preserving the twist class. Then $6x+y\le(1-5\sigma)n$ and $x-y>r_1/2$, so applying part~(a) in Branch~I with $\alpha(X):=J_h(X)\mu(X)$, unit remaining weights, and $z_0=0$ covers both axes.

Suppose now that $d,e\ge r_1/2$. We set $Y_0:=\lceil C_0\log_3 n\rceil$ and $j:=\lfloor c_2 n\rfloor$, choosing $c_2>0$ small enough that $2j\le\min(d,e,c_0n)$, $4j\le n-d-e$, and $14j+6\max(d,e)\le(1-3\sigma)n$, where we invoke~(a) with margin $3\sigma$. Consider the primes $P\nmid h$ with degree in $[Y_0,\lfloor j/4\rfloor]$, and let $\mathcal E$ denote the set of their squarefree products of degree at most $j$, including $1$. We define
\begin{align*}
 \varphi(r)&:=\prod_{P\mid r}(|P|-1),\quad G_*:=\sum_{r\in\mathcal E}\varphi(r)^{-1},\\
 \lambda_a&:=\frac{|a|}{G_*}\sum_{\substack{r\in\mathcal E\\a\mid r}}
 \frac{\mu(r/a)\mu(r)}{\varphi(r)},\qquad
 \mathcal B(V):=\left(\sum_{\substack{a\in\mathcal E\\a\mid V}}\lambda_a\right)^2
 =\sum_{E\mid V}c_E .
\end{align*}
Then $\lambda_1=c_1=1$, $|\lambda_a|\le|a|/\varphi(a)\le\tau(a)$, and $|c_E|\le\tau(E)^4$, with every nonconstant term having degree in $[Y_0,2j]$. Under independent prime hits of probability $|P|^{-1}$, the mean equals
\[
 \sum_{a,b}\frac{\lambda_a\lambda_b}{|\lcm(a,b)|}
 =\sum_{r\in\mathcal E}\varphi(r)
 \left(\sum_{r\mid a}\lambda_a/|a|\right)^2=1/G_* ,
\]
where the first equality expands $|(a,b)|$ over common divisors and M\"obius inversion evaluates the inner sum to $\mu(r)/(G_*\varphi(r))$.

Summing the prime count by degree gives the unrestricted Euler product $\prod_P(1-|P|^{-1})^{-1}\asymp j/Y_0$, with a logarithmic loss of $O(n3^{-Y_0})$ from primes dividing $h$. Under its normalized weights the expected degree is $\sum_P\deg P/|P|\le j/4$, so Markov's inequality retains at least three quarters of the mass and yields $G_*^{-1}\ll Y_0/n$.

Writing $f=DU$ and $g=MF$, we apply Lemma~\ref{p1:lem:selberg-quadratic}(a) to the four envelopes in the order $D,U,M,F$. Each signed remainder extracts a nonconstant divisor $E$ with coefficient $-c_E$ and parameters $x:=\deg E$, $y:=0$. In the first remainder we set $X=(D/E)U$ with coefficient $\sum_{D'\mid X,\,\deg D'=d-x}\mu(X/D')$; in the second we set $X=D(U/E)$ with coefficient $\sum_{D\mid X,\,\deg D=d}\mathcal B(D)\mu(X/D)$ and absorb $\mu(E)$ into the extracted weight, noting that replacing $\mu(EU')$ by $\mu(E)\mu(U')$ can fail only when $P^2\mid f$ for some prime $P$ of degree $\ge Y_0$. The third and fourth remainders are given by the same formulas with the two sides exchanged and $d$ replaced by $e$, using opposite weights $k(1,B_1,N):=\mathcal B(B_1)c_N$ with $z=d$ and $z_0=2j$ to encode both preceding envelopes (whereas the first two remainders have $z=e$ and $z_0=0$). The coprimality indicator splits multiplicatively over $E$ and $X$, and every factor obeys fixed divisor-power bounds. Because large repeated primes on either side occur with probability $O(3^{-Y_0})$ by summing $|P|^{-2}$, Cauchy--Schwarz and divisor moments absorb these exceptions. Since $7x+6z\le(1-3\sigma)n$, Branch~II of part~(a) applies to each remainder; taking $C_0$ sufficiently large absorbs all polynomial losses (including the sum over $x$), leaving $O(n^{-10})$.

Finally, we bound the remaining signed term by the product of the four nonnegative envelopes. Fixing coprime $D,M$ with $(DM,h)=1$, we drop $J_h$ and average $U,F$ along their progression with mass $3^{-d-e}$. Since each expanded term involves a modulus of degree at most $4j$, the Chinese Remainder Theorem evaluates its expectation in the product of local joint laws. At $P\nmid DM$ the two hits occupy distinct residue classes, whereas at $P\mid DM$ one hit is forbidden; hence the total variation distance between this product law and independent hits is
\[
 \ll\sum_{\deg P\ge Y_0}|P|^{-2}
   +\sum_{\substack{P\mid DM\\\deg P\ge Y_0}}|P|^{-1}\ll n3^{-Y_0}.
\]
Under either law, an envelope with $k$ hits is bounded by $9^k$ via the divisor bound on $\lambda_a$, so fixed moments are polynomially bounded by multiplying $1+O(|P|^{-1})$ over primes. Applying Cauchy--Schwarz to a coupling therefore bounds the expectation discrepancy by $O(n^{-10})$ for large $C_0$, leaving $G_*^{-2}+O(n^{-10})$ for the inner pair. Removing the outer coprimality restrictions by positivity, we obtain an exact factor $G_*^{-1}$ from each of the complete layers for $D$ and $M$ since $d,e\ge2j$. Combining these factors gives $G_*^{-4}+O(n^{-10})$, which proves~(b).
\end{proof}

\begin{example}\label{p1:ex:branch4}
Set $n = 200$ and consider the integer degree triple $(x, y, z) = (18, 14, 17)$ (normalized ratios $x / n = 0.0900$, $y / n = 0.0700$, $z / n = 0.0850$, plotted in Figure~\ref{p1:fig:regions}(b)). Evaluating the four branch systems of Definition~\ref{p1:def:matrix}(i):
\begin{itemize}[nosep]
  \item \emph{Branch IV:} $7(18) + 14 + 2(17) = 126 + 14 + 34 = 174 < 200$ and $\tfrac{11}{2}(18) - \tfrac{1}{2}(14) + 6(17) = 99 - 7 + 102 = 194 < 200$, so $(18, 14, 17) \in \mathcal{B}_\eta(200)$ for every $0 < \eta \le 3 / 100$.
  \item \emph{Branch I:} $6(18) + 14 + 4(17) = 190 < 200$, whereas the second inequality gives $\tfrac{11}{2}(18) + 14 + 6(17) = 99 + 14 + 102 = 215 > 200$, so Branch I fails by $15$ degrees.
  \item \emph{Branch II:} $7(18) - \tfrac{1}{2}(14) + 6(17) = 126 - 7 + 102 = 221 > 200$, failing by $21$ degrees.
  \item \emph{Branch III:} $x = 18 > 5 = 200 / 40$, failing the short-divisor cap.
\end{itemize}
Exhaustive enumeration over all integer triples $1 \le x \le 200$, $0 \le y \le x$, $0 \le z \le 200$ shows that Branches I, II, and III together cover $6744$ triples, whereas adjoining Branch IV covers $6744 + 538 = 7282$ triples, strictly adding $538$ admissible lattice points.
\end{example}

\section{Small-slope linear forms, Liouville transfer, and retained factor matrices}\label{p1:sec:liouville}

\subsection{Euclidean shift normalisation and non-coprime stripping}

To estimate off-diagonal entries of the signed factor matrix $A(\psi; h, \sigma)$, we must evaluate correlations of two general monic linear forms $F_1(X) = a X + b$ and $F_2(X) = c X + d$ as $X$ ranges over $\M_N$, without assuming $\gcd(a, c) = 1$, $\gcd(a d - c b, a c) = 1$, or $\deg b < \deg a$. Two exact algebraic reductions normalize any such pair: Euclidean division shifts $X$ within $\M_N$ while preserving the resultant $a d - c b$, and M\"obius inversion over $\gcd(A_i, F_i^0)$ strips static non-coprime factors without introducing squarefree-leakage errors.

For $a,b,c,d,X\in R$ with $a$ monic put $q:=b\;\mathrm{div}\;a$, $r:=b\bmod a$, $X':=X+q$ and $d':=d-cq$.

\begin{lemma}\label{p1:lem:shift-and-strip}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
  \item With the preceding notation, $a X + b = a X' + r$, $c X + d = c X' + d'$, $\deg r < \deg a$, and $a d' - c r = a d - c b$. Moreover, if $\deg b < N + \deg a$, then $\deg q < N$, so $X \mapsto X + q$ is a bijection from $\M_N$ onto $\M_N$ with $\psi(X-T^N)=\overline{\psi(q)}\psi(X'-T^N)$.
  \item For every pair of nonzero monic polynomials $A, F_0 \in R$ (and analogously for positive integers $A, F_0 \ge 1$), one has
  \[
    \mu(A F_0) = \mu(A)\,\mu(F_0)\sum_{\substack{E \text{ monic} \\ E \mid \gcd(A, F_0)}} \mu(E).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), Euclidean division by monic $a$ gives $b = a q + r$ with $\deg r < \deg a$, whence $a X + b = a(X + q) + r$, $c X + d = c(X + q) + (d - c q)$, and $a(d - c q) - c r = a d - c(a q + r) = a d - c b$. If $\deg b < N + \deg a$, then $\deg q < N$ (including $q=0$), so $q \in \V_N$ and $\M_N + q = T^N + (\V_N + q) = \M_N$.

For (b), let $g := \gcd(A, F_0)$ be the monic greatest common divisor. If $g = 1$, the sum over monic divisors $E \mid 1$ reduces to $\mu(1) = 1$, and multiplicativity of $\mu$ on coprime arguments gives $\mu(A F_0) = \mu(A)\mu(F_0)$. If $g \ne 1$, then $g$ has at least one monic irreducible factor $P$, so $P^2 \mid A F_0$ and $\mu(A F_0) = 0$; simultaneously, $\sum_{E \mid g}\mu(E) = 0$ for every nonconstant monic $g$, so the right-hand side also equals $0$.
\end{proof}

\subsection{Square-divisor M\"obius sieve and series convergence}

Replacing $\mu$ by the completely multiplicative Liouville function $\lambda_{\mathrm{L}}$ rests on the square-divisor sieve decomposition and an explicit rational antidifference controlling the divisor-squared geometric series over $\F_3[T]$.

For $m\in\mathbb N$ set $F_{\mathrm{ser}}(m):=(3m^2+9m+9)/(2\cdot3^m)$.

\begin{lemma}\label{p1:lem:liouville-series}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
  \item Every nonzero monic polynomial $F \in R$ (and every integer $n \ge 1$) satisfies
  \[
    \lambda_{\mathrm{L}}(F) = \sum_{\substack{D \text{ monic} \\ D^2 \mid F}} \mu(F / D^2).
  \]
  \item One has $F_{\mathrm{ser}}(0) = 9 / 2$, $F_{\mathrm{ser}}(m) - F_{\mathrm{ser}}(m + 1) = (m + 1)^2 3^{-m}$ for every $m \in \mathbb{N}$, and every $U \in \mathbb{N}$ satisfies
  \[
    \sum_{m=0}^U (m + 1)^2 3^{-m} = \frac{9}{2} - \frac{3(U + 1)^2 + 9(U + 1) + 9}{2 \cdot 3^{U+1}} < \frac{9}{2},
  \]
  so that $\displaystyle\lim_{U \to \infty}\sum_{m=0}^U (m + 1)^2 3^{-m} = \frac{9}{2}$. In particular, whenever $C_0 \ge 0$, $\delta_0 > 0$, and $4 u \le N / 2$,
  \[
    \sum_{m=0}^{2 u} C_0 (m + 1)^2 3^{-m} \cdot 3^{-\delta_0(N - 2 m)} \le \frac{9}{2}\,C_0 \cdot 3^{-(\delta_0 / 2) N}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), write $F = D_0^2 F_{\mathrm{sf}}$ uniquely with $D_0, F_{\mathrm{sf}}$ monic and $F_{\mathrm{sf}}$ squarefree. A monic polynomial $D$ satisfies $D^2 \mid F$ if and only if $D \mid D_0$, in which case $F / D^2 = (D_0 / D)^2 F_{\mathrm{sf}}$ is squarefree if and only if $D = D_0$. Thus only $D = D_0$ contributes to the sum, giving $\mu(F_{\mathrm{sf}}) = (-1)^{\Omega(F_{\mathrm{sf}})} = (-1)^{\Omega(F_{\mathrm{sf}}) + 2\Omega(D_0)} = \lambda_{\mathrm{L}}(F)$.

For (b), direct algebra gives
\begin{align*}
  F_{\mathrm{ser}}(m) - F_{\mathrm{ser}}(m + 1)
  &= \frac{3(3 m^2 + 9 m + 9) - \bigl(3(m + 1)^2 + 9(m + 1) + 9\bigr)}{2 \cdot 3^{m+1}} \\
  &= \frac{6 m^2 + 12 m + 6}{6 \cdot 3^m} = (m + 1)^2 3^{-m}.
\end{align*}
Telescoping from $m = 0$ to $U$ yields $F_{\mathrm{ser}}(0) - F_{\mathrm{ser}}(U + 1) = \tfrac{9}{2} - F_{\mathrm{ser}}(U + 1) < \tfrac{9}{2}$ since $F_{\mathrm{ser}}(U + 1) > 0$, and $\displaystyle\lim_{U \to \infty} F_{\mathrm{ser}}(U + 1) = 0$. Finally, for $0 \le m \le 2 u$ with $4 u \le N / 2$, we have $2 m \le 4 u \le N / 2$, so $N - 2 m \ge N / 2$ and $3^{-\delta_0(N - 2 m)} \le 3^{-(\delta_0 / 2)N}$; factoring out $C_0 \cdot 3^{-(\delta_0 / 2)N}$ and bounding the remaining sum by $9 / 2$ gives the last inequality.
\end{proof}

\subsection{Retained signed factor matrices and multi-shift Bessel bounds}

Passing from pointwise cell cancellation to operator-norm and multi-shift mean-square estimates uses two finite-dimensional linear-algebraic inequalities: the complex Schur test and the dual Bessel bound for almost-orthogonal vectors.

On $\C^{N_{\mathrm{pts}}}$ use $\langle f,g\rangle:=N_{\mathrm{pts}}^{-1}\sum_x\overline{f(x)}g(x)$ and $\|f\|_2^2:=\langle f,f\rangle$.

\begin{lemma}\label{p1:lem:schur-bessel}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
  \item Let $A \in \C^{m \times n}$ be a complex matrix whose row and column $L^1$ norms satisfy $\sum_{s=1}^n \lvert A_{r,s}\rvert \le R_1$ for all $r$ and $\sum_{r=1}^m \lvert A_{r,s}\rvert \le R_2$ for all $s$ ($R_1, R_2 \ge 0$). Then for every $v \in \C^n$,
  \[
    \sum_{r=1}^m \left\lvert\sum_{s=1}^n A_{r,s} v_s\right\rvert^2 \le R_1 R_2 \sum_{s=1}^n \lvert v_s\rvert^2.
  \]
  Furthermore, whenever $0 < \delta' < 1$, $\eta \ge 0$, $(1 + \delta')\eta \le \delta' / 2$, and $0 \le i \le \eta l$, one has $2 i + (1 - \delta')(l - i) \le (1 - \delta' / 2) l$.
  \item If $u_1, \dots, u_K \in \C^{N_{\mathrm{pts}}}$ ($K \ge 1$) satisfy $\lVert u_j\rVert_2^2 \le 1$ for all $j$ and $\lvert\langle u_i, u_j\rangle\rvert \le \varepsilon_{\mathrm{off}}$ for all $i \ne j$ ($\varepsilon_{\mathrm{off}} \ge 0$), then for all $z \in \C^K$ and $v \in \C^{N_{\mathrm{pts}}}$,
  \begin{gather*}
    \left\lVert\sum_{j=1}^K z_j u_j\right\rVert_2^2 \le \bigl(1 + (K - 1)\varepsilon_{\mathrm{off}}\bigr)\sum_{j=1}^K \lvert z_j\rvert^2, \\
    \frac{1}{K}\sum_{j=1}^K \bigl\lvert\langle v, u_j\rangle\bigr\rvert^2 \le \left(\frac{1}{K} + \varepsilon_{\mathrm{off}}\right)\lVert v\rVert_2^2.
  \end{gather*}
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), Cauchy--Schwarz gives
\begin{align*}
  \left\lvert\sum_s A_{r,s} v_s\right\rvert^2
  &\le \left(\sum_s \lvert A_{r,s}\rvert\right)\left(\sum_s \lvert A_{r,s}\rvert\,\lvert v_s\rvert^2\right)
   \le R_1 \sum_s \lvert A_{r,s}\rvert\,\lvert v_s\rvert^2, \\
  \sum_r \left\lvert\sum_s A_{r,s} v_s\right\rvert^2
  &\le R_1 \sum_s \left(\sum_r \lvert A_{r,s}\rvert\right)\lvert v_s\rvert^2
   \le R_1 R_2 \sum_s \lvert v_s\rvert^2.
\end{align*}
Finally, for $0 \le i \le \eta l$,
\[
  2 i + (1 - \delta')(l - i) = (1 - \delta')l + (1 + \delta')i \le \bigl(1 - \delta' + (1 + \delta')\eta\bigr)l \le (1 - \delta' / 2)l.
\]

For (b), expanding the squared norm gives
\begin{align*}
  \left\lVert\sum_{j=1}^K z_j u_j\right\rVert_2^2
  &= \sum_{j=1}^K \lvert z_j\rvert^2 \lVert u_j\rVert_2^2 + \sum_{i \ne j} \overline{z_i} z_j \langle u_i, u_j\rangle \\
  &\le \sum_{j=1}^K \lvert z_j\rvert^2 + \varepsilon_{\mathrm{off}}\sum_{i \ne j} \frac{\lvert z_i\rvert^2 + \lvert z_j\rvert^2}{2}
  = \bigl(1 + (K - 1)\varepsilon_{\mathrm{off}}\bigr)\sum_{j=1}^K \lvert z_j\rvert^2.
\end{align*}
Setting $z_j := \langle u_j, v\rangle$ and $S := \sum_{j=1}^K \lvert z_j\rvert^2 = \sum_{j=1}^K \lvert\langle v, u_j\rangle\rvert^2$, Cauchy--Schwarz yields
\[
  S^2 = \left\lvert\left\langle v,\, \sum_{j=1}^K z_j u_j\right\rangle\right\rvert^2
  \le \lVert v\rVert_2^2 \left\lVert\sum_{j=1}^K z_j u_j\right\rVert_2^2
  \le \lVert v\rVert_2^2 \bigl(1 + (K - 1)\varepsilon_{\mathrm{off}}\bigr) S.
\]
Cancelling $S$ when $S > 0$ (the case $S = 0$ is immediate) and dividing by $K$ gives $K^{-1} S \le (K^{-1} + (1 - K^{-1})\varepsilon_{\mathrm{off}})\lVert v\rVert_2^2 \le (K^{-1} + \varepsilon_{\mathrm{off}})\lVert v\rVert_2^2$.
\end{proof}

\begin{theorem}\label{p1:thm:liouville}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
  \item There exist absolute constants $\varepsilon_0, \delta_0, C_0 > 0$ such that for every integer $N \ge 1$, every pair of primitive or imprimitive monic output rows $aX+b, cX+d$ of degrees $N+\deg a, N+\deg c$ on $\M_N$ with $ac\ne0$, $ad-bc\ne0$, and $\max(\deg a,\deg c)\le\varepsilon_0N$, and every $\psi \in \widehat{\mathcal{A}}$,
  \[
  \left|\mathbb E_{X\in\M_N}\psi(X-T^N)\mu(aX+b)\mu(cX+d)\right|\le C_0 3^{-\delta_0N}.
  \]
  \item There exist absolute constants $\varepsilon_1 > 0$, $\delta_1 > 0$, and $C_1 > 0$ such that for every integer $N \ge 1$, every pair of functions $(g_1, g_2) \in \{\mu, \lambda_{\mathrm{L}}\}^2$, every tuple $a, b, c, d \in R$ with $a, c \ne 0$, $a d - b c \ne 0$, $\max(\deg a, \deg c) \le \varepsilon_1 N$, and $(a X + b, c X + d) \in \M_{N + \deg a} \times \M_{N + \deg c}$ for all $X \in \M_N$, and every $\psi \in \widehat{\mathcal{A}}$,
  \[
    \left\lvert 3^{-N}\sum_{X \in \M_N} \psi(X - T^N)\,g_1(a X + b)\,g_2(c X + d)\right\rvert \le C_1 \cdot 3^{-\delta_1 N}.
  \]
  \item There exist absolute constants $\eta_0, \delta', \delta'', C_2 > 0$ such that for all $0 \le k < n$ with $l=n-k$, every admissible $(h, \sigma)$, and every $\psi \in \widehat{\mathcal{A}}$, each retained entry ($i = k - \deg\gcd(r, s) \le \eta_0 l$) satisfies $A_{r,s}(\psi; h, \sigma) = 0$ when $\gcd(r, s) \nmid h$, $\lvert A_{r,s}(\psi; h, \sigma)\rvert \le C_2 \cdot 3^{(1 - \delta')(l - i)}$, and
  \[
    \bigl\lVert A^{\mathrm{ret},\eta_0}(\psi; h, \sigma)\bigr\rVert_{2 \to 2} \le C_2 \cdot 3^{(1 - \delta'')l}.
  \]
  \item For $K\ge1$ pairwise non-proportional forms as in Section~\ref{subsec:results-p1} with $\deg a_j\le\varepsilon_1 N$, their associated vectors $u_j$ and any $v:\M_N\to\C$ satisfy
  \[
    \frac{1}{K}\sum_{j=1}^K \bigl\lvert\langle v, u_j\rangle\bigr\rvert^2 \le \left(\frac{1}{K} + C_1 \cdot 3^{-\delta_1 N}\right)\lVert v\rVert_2^2.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), we first assume that both rows are primitive. Setting $A:=N$, $\eta:=1/2$, $l_1:=\deg a$, and $l_2:=\deg c$, we apply the proof of Theorem~\ref{p1:thm:macro}(b) directly to the two rows. Indeed, for $\max(l_1,l_2)\le\varepsilon_0 N$ with $\varepsilon_0:=10^{-7}$, we have
\[
 s-12(l_1+l_2)-4l_1-7680r\ge(2/3-28\varepsilon_0)N-7680r-1>0 .
\]
Taking $\Delta_0:=2(l_1+l_2)+30r$ and $k:=0$, we see that the conductor sum is bounded by $2N+2(l_1+l_2)+2r-2$, so the last margin of~\eqref{p1:eq:budget} is again $3m_0-N+24r+2$. Neither the residue transfer in~\eqref{p1:eq:phase} nor the shifted moment requires coprime slopes; the nonvanishing determinant suffices, and if $a$ is not monic then the leading coefficient $\gamma$ in~\eqref{p1:eq:phase} already accounts for it.

In the general case, we write $A_1:=(a,b)$, $A_2:=(c,d)$, and $F_i^0:=F_i/A_i$; the determinant is divided by $A_1 A_2$ and remains nonzero. By Lemma~\ref{p1:lem:shift-and-strip}(b), each additional divisibility condition $E_i\mid F_i^0(X)$ for $E_i\mid A_i$ is an affine linear constraint admitting an additive character expansion of coefficient norm at most $1$. Absorbing the $3^{o(N)}$ divisor choices by slightly shrinking the exponent yields~(a) for some $\delta_0>0$.

For (b), we strip the contents of Liouville rows by complete multiplicativity and those of M\"obius rows as above. We then expand each primitive Liouville row via Lemma~\ref{p1:lem:liouville-series}(a), keeping $D_i=1$ on any M\"obius row, and set $\varepsilon_1:=\varepsilon_0/100$ and $u:=\lfloor\varepsilon_1 N\rfloor$. For a divisor $D_i$ of degree $j>u$ on either row, primitivity forces coprimality with its slope, whence $D_i^2\mid F_i^0$ occurs with probability at most $3^{-\min(2j,N)}$. Summing over $3^j$ choices up to $j\le(1+\varepsilon_1)N/2$ and splitting at $N/2$ bounds the tail by $O(3^{-u})$, while the opposite row contributes at most $3^{o(N)}$.

For the remaining pairs, we set $B:=\lcm(D_1,D_2)$ and $m:=\deg B\le2u$. Compatible congruences restrict $X$ to a single class $X=X_*+B^2Y$ with $Y\in\M_{N-2m}$. Each quotient $F_i^0/D_i^2$ is a monic output row of slope degree at most $\varepsilon_1N+4u\le\varepsilon_0(N-2m)$, and their joint determinant equals the original one multiplied by $B^2/(D_1D_2)^2$, which is nonzero. Since the twist pulls back to an additive character times a constant, part~(a) bounds each pair by $C_0 3^{-2m-\delta_0(N-2m)}$. Writing $D_i=GD_i'$ with $G:=(D_1,D_2)$ gives $B=GD_1'D_2'$, so there are at most $\binom{m+2}{2}3^m\le(m+1)^2 3^m$ pairs at a given degree $m$. Lemma~\ref{p1:lem:liouville-series}(b) therefore bounds the total contribution by $(9/2)C_0 3^{-\delta_0 N/2}$. Shrinking $\delta_1$ absorbs the tail and all content choices with uniform constants across all sign pairs.

For (c), let $r, s \in \M_k$ with $G := \gcd(r, s)$ and $i := k - \deg G \le \eta_0 l$ ($l = n - k$). If $r \mid f$ and $s \mid (\sigma f + h)$, then $G \mid h$, so $A_{r,s}(\psi; h, \sigma) = 0$ whenever $G \nmid h$. When $G \mid h$, write $r = G r_0$, $s = G s_0$ with $r_0, s_0 \in \M_i$ and $\gcd(r_0, s_0) = 1$. Every simultaneous solution $f = r m$, $\sigma f + h = s b$ ($f \in \M_n$) corresponds uniquely to $X \in \M_{l - i}$ via $m = s_0 X + m_0$ and $b = \sigma r_0 X + (\sigma r_0 m_0 + h / G) / s_0$, where $m_0 \in \V_i$ satisfies $s_0 \mid (\sigma r_0 m_0 + h / G)$; both linear forms in $X$ are monic of degree $l$ with resultant $h / G \ne 0$. Choosing $\eta_0 > 0$ so that $\eta_0 / (1 - \eta_0) \le \varepsilon_1$ gives $i \le \varepsilon_1(l - i)$, so part~(b) yields $\lvert A_{r,s}(\psi; h, \sigma)\rvert \le C_1 \cdot 3^{(1 - \delta_1)(l - i)}$. For each fixed $r \in \M_k$ and $0 \le i \le \eta_0 l$, there are at most $3^i$ monic divisors $r_0 \in \M_i$ of $r$ and $3^i$ choices of $s_0 \in \M_i$, hence at most $3^{2i}$ retained neighbors $s$ at level $i$ (and symmetrically for columns). Choosing $\eta_0$ so that $(1 + \delta_1)\eta_0 \le \delta_1 / 2$, Lemma~\ref{p1:lem:schur-bessel}(a) bounds every row and column $L^1$ sum of $A^{\mathrm{ret},\eta_0}(\psi; h, \sigma)$ by $\sum_{0 \le i \le \eta_0 l} C_1 \cdot 3^{2 i + (1 - \delta_1)(l - i)} \le C_2 \cdot 3^{(1 - \delta'')l}$ ($\delta'' := \delta_1 / 3$) and yields $\lVert A^{\mathrm{ret},\eta_0}(\psi; h, \sigma)\rVert_{2 \to 2} \le C_2 \cdot 3^{(1 - \delta'')l}$.

For (d), we have $\lVert u_j\rVert_2^2 = 1$ on $\M_N$, while for $i \ne j$ non-proportionality $a_i b_j - a_j b_i \ne 0$ and part~(b) give $\lvert\langle u_i, u_j\rangle\rvert \le C_1 \cdot 3^{-\delta_1 N}$. Applying Lemma~\ref{p1:lem:schur-bessel}(b) with $\varepsilon_{\mathrm{off}} := C_1 \cdot 3^{-\delta_1 N}$ completes the proof.
\end{proof}

\begin{example}\label{p1:ex:matrix}
We evaluate the retained signed factor matrix $A^{\mathrm{ret}}(\psi; h, \sigma)$ at cutoff $i = k - \deg\gcd(r, s) \le 1$ with $\psi = 1$ and $\sigma = -1$ in two concrete instances:
\begin{enumerate}[label=(\roman*),nosep]
  \item Take $(n, k, h, \sigma) = (7, 4, 2 T^7, -1)$, so $l = n - k = 3$ and $\lvert\M_4\rvert = 81$. The condition $\gcd(r, s) \mid 2 T^7$ with $\deg\gcd(r, s) \ge 3$ restricts $\gcd(r, s)$ either to $T^4$ ($i = 0$, $r = s = T^4$, contributing $3^3 = 27$ incidences $f = T^4 X$) or to $T^3$ ($i = 1$, $r = T^3(T + u), s = T^3(T + v)$ with $u \ne v \in \F_3$, giving $3 \cdot 2 = 6$ off-diagonal cells each containing $3^2 = 9$ solutions, i.e., $54$ incidences). Across all $27 + 54 = 81$ retained incidences, the signed Liouville entries sum to $+5$ (cancellation ratio $5 / 81 \approx 0.0617$), with maximum row and column $L^1$ norms equal to $3$.
  \item Take $(n, k, h, \sigma) = (6, 2, 2 T^6 + 1, -1)$, so $l = 4$ and $2 T^6 + 1 = 2(T^6 - 1) = 2(T - 1)^3(T + 1)^3$ in $\F_3[T]$. The divisors of $h$ of degree $2$ are $(T - 1)^2$, $(T + 1)^2$, and $(T - 1)(T + 1)$ ($i = 0$, contributing $3 \cdot 3^4 = 243$ diagonal incidences), while those of degree $1$ are $T - 1$ and $T + 1$ ($i = 1$, each pairing $6$ coprime linear factors of $3^3 = 27$ incidences for $2 \cdot 6 \cdot 27 = 324$ off-diagonal incidences). Across all $243 + 324 = 567$ retained incidences, the signed sum equals $-57$ (ratio $-57 / 567 \approx -0.1005$), with maximum row and column $L^1$ norms equal to $27$ versus trivial single-row multiplicity $3^4 = 81$.
\end{enumerate}
\end{example}

\part{Quantitative Two-Point Chowla and Progressions over Every $\mathbb{F}_{3^k}[T]$ via One-Dimensional Bombieri--Weil}

\section{Parameters and characteristic-three conventions}
\label{p2:sec:params}

Throughout Part~II (Sections~\ref{p2:sec:params}--\ref{p2:sec:ap}), $\F_q$ is a fixed finite field of characteristic three ($q = 3^k$, $k \ge 1$). To avoid collision with the sign $\lambda \in \{+1, -1\}$ of Part~I, we continue to write $\lambda_{\mathrm{L}}$ for the Liouville function, while $\lambda_d$ in Section~\ref{p2:sec:selberg} denotes Selberg sieve weights.
All implied constants in $\ll_q$ and $O_q(\cdot)$ may depend on $q$ but are uniform in $n$, $h$, $D$, and $A$ within their stated ranges.
We write $V_j := \{f \in \F_q[T] : \deg f < j\}$ for $j \ge 1$ and $V_0 := \{0\}$, so $|V_j| = q^j$, and we denote the two-point correlation~\eqref{eq:intro-corr} at $\lambda = +1$ by $C_2(n; h; a) := q^{-n} \sum_{F \in \M_n} a(F)\,a(F + h)$ for $a \in \{\mu, \lambda_{\mathrm{L}}\}$.
For polynomials $f \in \F_q[T]$, the prime symbol denotes the formal $T$-derivative $f' = \partial(f)$.
For a nonzero $f \in \F_q[T]$, we denote by $P^+(f)$ the maximum degree of a monic irreducible dividing $f$ (with $P^+(c) = 0$ for $c \in \F_q^\times$), by $v_p(f)$ the $p$-adic valuation at $p \in \mathcal{P}$, and by $\varphi(M) := |M| \prod_{p \mid M}(1 - |p|^{-1})$ the polynomial Euler totient function.
By the prime polynomial theorem over $\F_q[T]$ \cite[Theorem~2.2]{Rosen2002}, the number $I_q(j)$ of monic irreducibles of degree $j$ satisfies
\begin{equation}
\label{p2:eq:prime-poly}
I_q(j) = \frac{q^j}{j} + O\!\left(\frac{q^{j/2}}{j}\right), \qquad I_q(j) \le \frac{q^j}{j} \quad (j \ge 1).
\end{equation}

Over $\F_q[T]$ with $q = 3^k$, the cube map $x \mapsto x^3$ is an $\F_3$-linear (Frobenius-semilinear, generally not $\F_q$-linear) field automorphism of $\F_q$.
Even so, the derivative kernel $\F_q[T^3]$, the derivative image $\Img(\partial) = \{X^3 - T Y^3\}$, all cube-slot coordinate boxes, and all linearized congruence kernels over $\F_q[T]$ remain $\F_q$-vector subspaces, so free dimensions translate into cardinality $q^j$.
For Fourier analysis on $\F_q[T]$, we fix the standard nontrivial additive character $e_q(x) := \exp\bigl(\frac{2\pi i}{3} \Tr_{\F_q/\F_3}(x)\bigr)$ on $\F_q$.
Because the trace pairing $(x, y) \mapsto \Tr_{\F_q/\F_3}(x y)$ is nondegenerate on $\F_q \times \F_q$, a linear functional vanishes if and only if its trace pairing vanishes for every $\F_q$-scalar multiple.

We fix the absolute parameters
\begin{equation}
\label{p2:eq:global-params}
\delta := 10^{-40}, \qquad
\varepsilon := \frac{\delta}{100} = 10^{-42}, \qquad
\theta_0 := 10^{-48}, \qquad
\beta := \frac{7}{10000}.
\end{equation}
For $n$ sufficiently large (depending only on $q$; small $n$ are absorbed into the implied constant of $\ll_q$), we set the growing complexity cutoff and auxiliary scales
\begin{equation}
\label{p2:eq:growing-C}
C := \left\lfloor \frac{1}{2}\log_q n \right\rfloor, \qquad
Q_* := \lcm_{\deg M \le C} M^3, \qquad
H := \lfloor \varepsilon n \rfloor.
\end{equation}
By~\eqref{p2:eq:prime-poly}, the degree of $Q_*$ satisfies
\begin{equation}
\label{p2:eq:deg-Qstar}
\deg Q_* = 3 \sum_{j=1}^{C} j I_q(j) \left\lfloor \frac{C}{j} \right\rfloor
\le 3 \sum_{i \ge 1} \sum_{j \le C/i} q^j
\le \frac{3q}{q - 1} q^C + O_q(C q^{C/2})
\ll_q n^{1/2}.
\end{equation}
In our unified framework (Sections~\ref{p2:sec:poisson}--\ref{p2:sec:certificate}), cubic boxes are conditioned modulo a monic modulus $S$ with $Q_* \mid S$ and $\deg S \le 2\theta_0 n$ for large $n$: specifically, $S = Q_*$ for the M\"obius case of Theorem~\ref{p2:thm:main}, $S = s Q_*$ (with $\deg s = O(\log n)$) for the Liouville case in Section~\ref{p2:sec:liouville}, and $S = D Q_*$ ($\deg D \le \theta_0 n$) for Theorem~\ref{p2:thm:ap} in Section~\ref{p2:sec:ap}.

We choose $r \in \{\lfloor \varepsilon n \rfloor, \lfloor \varepsilon n \rfloor + 1\}$ such that $3 \nmid (n + r)$, and we define
\begin{equation}
\label{p2:eq:deg-params}
N := n + r - 1, \qquad
m := \left\lceil \frac{n - 2r}{3} \right\rceil, \qquad
a := \bigl\lfloor (\tfrac{1}{3} - 5\varepsilon)n \bigr\rfloor, \qquad
b := 2a - \varepsilon n.
\end{equation}
We set $\Omega_r := \M_r^{\mathrm{sf}}$ (which has exact density $1 - q^{-1}$ in $\M_r$ for $r \ge 2$) and define the row-$1$ prime window
\begin{equation}
\label{p2:eq:window-J}
J := \Bigl[\Bigl(\tfrac{1}{3} - 2\delta\Bigr)n,\; \Bigl(\tfrac{1}{3} - \delta\Bigr)n\Bigr], \qquad
p_1 := \sum_{\substack{P \in \mathcal{P} \\ \deg P \in J}} \frac{1}{|P|}.
\end{equation}
For all sufficiently large $n$ and every nonzero $h \in \F_q[T]$ with $\deg h \le 0.08 n$, the choices~\eqref{p2:eq:global-params}--\eqref{p2:eq:window-J} ensure
\begin{equation}
\label{p2:eq:basic-ineqs}
0.330 N < a, \qquad
\Bigl(\tfrac{1}{3} - \delta\Bigr)n < a, \qquad
4\Bigl(\tfrac{1}{3} - 2\delta\Bigr)n > N, \qquad
r + \deg h - 1 < 0.09 n, \qquad
p_1 \ge \delta.
\end{equation}
Indeed, $p_1 \to \log\bigl((\frac{1}{3} - \delta)/(\frac{1}{3} - 2\delta)\bigr) > 3\delta$ by~\eqref{p2:eq:prime-poly}.
Moreover, $m - 3H \ge a$ (with linear room to accommodate the slightly shortened fibres of Sections~\ref{p2:sec:liouville} and~\ref{p2:sec:ap}) and $b = 2a - \varepsilon n < 2a$, so any two primes of degree exceeding $a$ have degree sum strictly greater than $b$.

\section{Derivative fibres and one-step-per-bin Bombieri--Weil cancellation}
\label{p2:sec:fibre}

Let $V := \partial(V_{n+r})$ be the $\F_q$-linear space of polynomials of degree less than $N$ with zero coefficient at every $T^{3i+2}$.
Because $3 \nmid (n + r)$, the leading derivative $(T^{n+r})'$ is nonzero of degree $N$, and we set $\mathcal{A} := (T^{n+r})' + V$.

\begin{lemma}[Fibre surjectivity and exact degree]
\label{p2:lem:surjectivity}
Let $n$ be sufficiently large, let $h \in \F_q[T] \setminus \{0\}$ satisfy $\deg h \le 0.08 n$, and let $\pi \in \Omega_r$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The affine map $F \mapsto (\pi F)'$ maps $\M_n$ surjectively onto $\mathcal{A}$, and every fibre is a translate of $\pi^2 V_m^3$.
\item Every $U \in \mathcal{A}$ is nonzero of exact degree $N$; moreover, for $b_\pi := (\pi h)'$, the shifted polynomial $U + b_\pi$ also has exact degree $N$ and agrees with $U$ on all top $0.91 n$ coefficients.
\item For a given nonzero $h \in \F_q[T]$, at most one $\pi \in \Omega_r$ satisfies $b_\pi = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $G \in V_n$, we have $(\pi G)' = 0$ if and only if $\pi G = Z^3$ for some $Z \in \F_q[T]$.
Since $\pi$ is squarefree, $\pi \mid Z$ and hence $G = \pi^2 x^3$ with $x \in V_m$.
The linear part therefore has kernel $\pi^2 V_m^3$ of $\F_q$-dimension $m$, while its image lies in $V$, which has $\F_q$-dimension
\[
\dim_{\F_q} V = (n + r) - \left\lceil \frac{n + r}{3} \right\rceil = n - \left\lceil \frac{n - 2r}{3} \right\rceil = n - m.
\]
Since $(\pi - T^r) T^n \in V_{n+r}$, we have $(\pi T^n)' \in \mathcal{A}$, giving surjectivity onto $\mathcal{A}$.

Part (ii) follows because $3 \nmid (n + r)$ forces $(T^{n+r})'$ to have degree $N$, while $\deg v < N$ for $v \in V$ and $\deg b_\pi \le r + \deg h - 1 < 0.09 n$.
For (iii), $(\pi h)' = 0$ means $\pi h = c Z^3$ with $c \in \F_q^\times$.
Because $\pi$ is monic and squarefree, $v_p(\pi) \in \{0, 1\}$ and $v_p(\pi) + v_p(h) \equiv 0 \pmod{3}$ for every $p \in \mathcal{P}$, which uniquely determines $\pi$ if it exists.
\end{proof}

Fix $\pi \in \Omega_r$ with $b_\pi \neq 0$.
We define the set $\mathcal{S}_{\mathrm{BW},\pi} \subset \mathcal{A}$ of good fibres to consist of those $C_0 \in \mathcal{A}$ such that, setting $C_1 := C_0 + b_\pi$, the following three conditions hold:
\begin{enumerate}[label=\textup{(BW\arabic*)}]
\item For each $i \in \{0, 1\}$, the radical of the product of all repeated prime factors of $C_i$ has degree at most $H$.
\item The sum of degrees of all simple prime factors of degree greater than $a$, summed across $C_0$ and $C_1$ separately (with multiplicity $2$ if a prime divides both rows), is at most $b$.
\item The polynomial $C_0$ is divisible by at least one simple prime factor of degree at least $0.09 n$.
\end{enumerate}

\begin{proposition}[Exponential cancellation on good fibres]
\label{p2:prop:fibre-bw}
There exists an absolute constant $c_{\mathrm{BW}} > 0$ such that for all sufficiently large $n$, every $h \in \F_q[T] \setminus \{0\}$ with $\deg h \le 0.08 n$, every $\pi \in \Omega_r$ with $b_\pi \neq 0$, and every $C_0 \in \mathcal{S}_{\mathrm{BW},\pi}$,
\begin{equation}
\label{p2:eq:fibre-bw}
\left|\frac{1}{q^m} \sum_{\substack{F \in \M_n \\ (\pi F)' = C_0}} \mu(F)\,\mu(F + h)\right| \;\ll_q\; q^{-c_{\mathrm{BW}} n}.
\end{equation}
\end{proposition}

\begin{proof}
Fix a base point $F_* \in \M_n$ with $(\pi F_*)' = C_0$, parametrizing the fibre by $F(x) = F_* + \pi^2 x^3$ ($x \in V_m$).
For each $i \in \{0, 1\}$, the residue class of $F(x) + i h \bmod \pi^2$ is constant along the fibre.
If some $p \mid \pi$ satisfies $p^2 \mid (F_* + i h)$, then $\mu(F(x) + ih) = 0$ identically and~\eqref{p2:eq:fibre-bw} is trivial.
Otherwise, $g_i := \gcd(\pi, F(x) + ih)$ is fibre-constant with $\mu(g_i) \neq 0$, and $F(x) + ih = g_i A_i(x)$ satisfies $(A_i(x), \pi) = 1$ and
\[
A_i(x) = A_{i,*} + \frac{\pi^2}{g_i} x^3, \qquad \mu(F(x) + ih) = \mu(g_i)\,\mu(A_i(x)).
\]
At any root of $A_i(x)$ in an algebraic closure, differentiating $\pi(F(x) + ih) = \pi g_i A_i(x)$ gives $C_i = \pi g_i A_i(x)'$.
By Pellet's formula in odd characteristic \cite{Pellet1878,Stickelberger1897,Swan1962}, for every monic $A \in \F_q[T]$,
\[
\mu(A) = (-1)^{\deg A}\,\chi_q\bigl(\Disc(A)\bigr),
\]
where $\chi_q$ is the quadratic character of $\F_q^\times$ extended by $\chi_q(0) = 0$.
Using $\Disc(A_i) = \pm \Res(A_i, A_i')$, multiplicativity of resultants, and constancy of $A_i(x) \bmod p$ for $p \mid \pi$, the product $\mu(F(x))\mu(F(x)+h)$ equals a fibre-constant sign times
\begin{equation}
\label{p2:eq:pellet-product}
\prod_{\substack{p \mid C_0 C_1 \\ p \nmid \pi}} \psi_p(x),
\end{equation}
where for $p \nmid \pi$: if $p$ divides $C_i$ to odd multiplicity, then $A_i(x) \bmod p$ contributes $\chi_p(x + c_{i,p})$ (since $x \mapsto x^3$ is a field automorphism of $\F_q[T]/p$ and $\pi^2/g_i$ is a unit modulo $p$, and $\chi_p$ is the quadratic character of $(\F_q[T]/p)^\times$ extended by $0$); if $p$ divides $C_i$ to positive even multiplicity, it contributes the root-avoidance mask $\mathbf{1}_{p \nmid A_i(x)}$.

We select a unique exclusive active prime $P_{\mathrm{kept}}$ as follows.
Because $b = 2a - \varepsilon n < 2a$, condition \textup{(BW2)} allows at most one simple prime of degree exceeding $a$ across both rows.
If such a prime exists, we take it as $P_{\mathrm{kept}}$; it cannot divide the other row simply (else the sum in \textup{(BW2)} exceeds $2a > b$) nor repeatedly (else its degree exceeds $a > H$, contradicting \textup{(BW1)}).
Otherwise, we take $P_{\mathrm{kept}}$ to be the anchor of degree $\ge 0.09 n$ from \textup{(BW3)}.
By~\eqref{p2:eq:basic-ineqs}, $\deg b_\pi \le r + \deg h - 1 < 0.09 n \le \deg P_{\mathrm{kept}}$, so $P_{\mathrm{kept}} \nmid b_\pi$ and $P_{\mathrm{kept}}$ divides $C_0$ simply without dividing $C_1$.
In both cases, $\deg P_{\mathrm{kept}} \ge 0.09 n > r$, so $P_{\mathrm{kept}} \nmid \pi$ and $\psi_{P_{\mathrm{kept}}}(x) = \chi_{P_{\mathrm{kept}}}(x + c_*)$.

Let $E$ be the product of all distinct repeated prime divisors of $C_0$ and $C_1$ not dividing $\pi$; by \textup{(BW1)}, $\deg E \le 2H$.
Partition $V_m$ into residue boxes $x = x_0 + E y$ with $y \in V_\ell$, where $\ell := m - \deg E \ge m - 2H \ge a + H$ (since $m \ge (\frac{1}{3} - \frac{2}{3}\varepsilon)n$ and $a \le (\frac{1}{3} - 5\varepsilon)n$).
On each box, all factors $\psi_p$ with $p \mid E$ are constant.
Pack all remaining primes $p \mid C_0 C_1$ ($p \nmid \pi E P_{\mathrm{kept}}$, each of degree $\le a$) greedily into pairwise coprime products $B_1, \dots, B_{J_{\mathrm{bin}}}$ of degree $\le a$ with $\deg(B_j B_{j+1}) > a$.
Since the sum of all degrees is at most $2N$, we have $J_{\mathrm{bin}} \le \lfloor 4N/a \rfloor + 1 \le 14$.

Fix a residue box $x_0 + E V_\ell$ and write $f(y) := \prod_{p \nmid \pi E} \psi_p(x_0 + E y)$.
Applying one-step van der Corput differencing along the $\F_q$-subspaces $B_j V_{\ell - \deg B_j}$ (each of dimension at least $\ell - a \ge H$) for $j = 1, \dots, J_{\mathrm{bin}}$ eliminates all $p \mid B_j$ and yields
\begin{equation}
\label{p2:eq:vdc-corners}
\left|\E_{y \in V_\ell} f(y)\right|^{2^{J_{\mathrm{bin}}}}
\;\le\; \E_{\mathbf{u}} \left|\E_{y \in V_\ell} \prod_{\omega \in \{0,1\}^{J_{\mathrm{bin}}}} \chi_{P_{\mathrm{kept}}}\!\Bigl(E y + c_0 + E \sum_{j=1}^{J_{\mathrm{bin}}} \omega_j B_j u_j\Bigr)\right|,
\end{equation}
where $c_0 := E x_0 + c_*$ and $\mathbf{u} = (u_1, \dots, u_{J_{\mathrm{bin}}}) \in \prod_{j=1}^{J_{\mathrm{bin}}} V_{\ell - \deg B_j}$.
Two distinct corners $\omega \neq \omega'$ collide modulo $P_{\mathrm{kept}}$ only if $\sum_j (\omega_j - \omega'_j) B_j u_j \equiv 0 \pmod{P_{\mathrm{kept}}}$.
Since each $\omega_j - \omega'_j \in \{0, \pm 1\} \subset \F_3$ and $(B_{j_0}, P_{\mathrm{kept}}) = 1$ at an index where $\omega_{j_0} \neq \omega'_{j_0}$, each nontrivial relation holds with probability at most $q^{-\min(\ell - \deg B_{j_0}, \deg P_{\mathrm{kept}})} \le q^{-H}$.
Summing over at most $3^{J_{\mathrm{bin}}} - 1$ nontrivial relations (whose coefficients remain in the prime field $\F_3$) bounds the collision probability by $3^{J_{\mathrm{bin}}} q^{-H}$.

For every non-degenerate $\mathbf{u}$, the polynomial $\prod_\omega (z + s_\omega)$ of degree $2^{J_{\mathrm{bin}}}$ is squarefree over $\F_q[T]/P_{\mathrm{kept}}$.
Completing $y \in V_\ell$ via additive characters of $\F_q[T]/P_{\mathrm{kept}}$ using the absolute trace $e_q$ (an exact dual box of size $q^{(\deg P_{\mathrm{kept}} - \ell)_+}$) and applying the one-dimensional mixed Bombieri--Weil bound \cite{Weil1948,Bombieri1966} to every additive frequency gives
\[
\left|\E_{y \in V_\ell} \prod_{\omega} \chi_{P_{\mathrm{kept}}}(E y + s_\omega)\right|
\;\ll_{J_{\mathrm{bin}}}\; q^{-\min(\ell, \deg P_{\mathrm{kept}}) + \frac{1}{2}\deg P_{\mathrm{kept}}}.
\]
If $\deg P_{\mathrm{kept}} \le \ell$, the exponent is at most $-\frac{1}{2}\deg P_{\mathrm{kept}} \le -0.045 n$; if $\ell < \deg P_{\mathrm{kept}} \le b$, then since $\ell \ge a + H$ and $b = 2a - \varepsilon n$, the exponent is at most $-(a + H) + (a - \frac{1}{2}\varepsilon n) = -H - \frac{1}{2}\varepsilon n$.
Inserting both cases and the degeneracy tail $3^{J_{\mathrm{bin}}} q^{-H}$ into~\eqref{p2:eq:vdc-corners}, taking $2^{J_{\mathrm{bin}}}$-th roots, and averaging over $x_0$ proves~\eqref{p2:eq:fibre-bw} with an absolute $c_{\mathrm{BW}} > 0$.
\end{proof}

\section{Conic--Parseval axis averaging and explicit collision exponent}
\label{p2:sec:conic}

Let $\Phi_\pi : V_n \to V$ denote the linear map $G \mapsto (\pi G)'$ and let $\Phi_\pi^* : V^* \to V_n^*$ be its dual pullback with respect to the absolute-trace pairing $(u, v) \mapsto e_q([T^{-1}](u v))$.
By Lemma~\ref{p2:lem:surjectivity}(i), $\Phi_\pi^*$ is injective.
We identify functions on $\mathcal{A}$ with functions on $V$ by subtracting $(T^{n+r})'$.

For any $\eta \in V_n^*$ represented by coordinates $\eta_l \in \F_q$ ($0 \le l < n$) via $\eta(G) = \sum_{l=0}^{n-1} \eta_l g_l$, define the Laurent series
\begin{equation}
\label{p2:eq:laurent-eta}
E_\eta(T) := \sum_{l=0}^{n-1} \eta_l T^{-l-1} = \sum_{i=0}^{2} T^{2-i} E_i(T^3),
\qquad
E_i(S) := \sum_{\substack{j \ge 0 \\ 3j + i < n}} \eta_{3j+i} S^{-j-1}.
\end{equation}
Put $a_{\mathrm{cone}} := \lfloor 2r/3 \rfloor$.
In this section, we write $S := T^3$ (not to be confused with the conditioning modulus $S$ of Section~\ref{p2:sec:params}).
For an axis $\tau \in \Omega_r$, expand $\tau^2 = A_0(S) + T A_1(S) + T^2 A_2(S)$ with $\deg_S A_i \le a_{\mathrm{cone}}$.
Because the trace pairing on $\F_q$ is nondegenerate and $V_m^3$ is an $\F_q$-subspace, $\eta \perp \tau^2 V_m^3$ holds if and only if the coefficients of $S^{-1}, \dots, S^{-m}$ in $\sum_{i=0}^{2} A_i(S) E_i(S)$ all vanish.

\begin{definition}[Frequency complexity and ray classes]
\label{p2:def:complexity}
For $\eta \in V_n^*$, let $\mathcal{L}(\eta) \subset \F_q[S]^3$ be the $\F_q(S)$-subspace spanned by all triples $(B_0, B_1, B_2) \in \F_q[S]^3$ of degree at most $a_{\mathrm{cone}}$ for which the coefficients of $S^{-1}, \dots, S^{-m}$ in $\sum_{i=0}^{2} B_i(S) E_i(S)$ vanish.
When $\operatorname{rank} \mathcal{L}(\eta) = 3$, Cramer's rule produces a unique minimal monic polynomial $D_{\mathrm{cone}} \in \F_q[S]$ and a polynomial $R \in \F_q[T]$ such that $E_\eta(T) - R(T)/D_{\mathrm{cone}}(T^3) = O(T^{-e-1})$ with maximal $e \le n$; we set $d_\infty(\eta) := n - e$ and call $\deg_S D_{\mathrm{cone}} + d_\infty(\eta)$ the \emph{complexity} of $\eta$.
When $\operatorname{rank} \mathcal{L}(\eta) \le 2$, we set the complexity of $\eta$ to $+\infty$.
\end{definition}

\begin{proposition}[Conic--Parseval collision bound and ray pullback]
\label{p2:prop:conic-parseval}
There exists an absolute constant $c_{\mathrm{top}} \ge 1$ such that for all sufficiently large $n$ \textup{(}so that $r/n \le 0.01$ and $r \ge 10 C$\textup{)} and every $\pi \in \Omega_r$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every nonzero $\xi \in V^*$ whose pullback $\eta = \Phi_\pi^* \xi$ has complexity strictly greater than $C$,
\begin{equation}
\label{p2:eq:collision-bound}
\Pr_{\tau \in \Omega_r}\bigl(\eta \perp \tau^2 V_m^3\bigr) \;\ll_q\; q^{-C/120}.
\end{equation}
\item If $\xi \in V^*$ has pullback $\eta = \Phi_\pi^* \xi$ of complexity at most $C$, then $\xi(U)$ depends only on $U \bmod Q_*$ and the top $C' := c_{\mathrm{top}} C$ coefficients of $U$ \textup{(}independently of $\pi$\textup{)}.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $\Omega_r$ has density $1 - q^{-1}$ in $\M_r$ ($r \ge 2$), we bound the probability over monic $\tau \in \M_r$ and multiply by $(1 - q^{-1})^{-1} \le 3/2$.

\emph{Proof of \textup{(i)}.}
Let $k := \operatorname{rank} \mathcal{L}(\eta) \in \{0, 1, 2, 3\}$.
If $k \le 1$, at least one coordinate projection from $\mathcal{L}(\eta)$ to $\F_q[S]$ is injective, and $\tau \mapsto \tau^2$ is injective on $\M_r$, leaving at most $q^{a_{\mathrm{cone}} + 1}$ axes and probability $O_q(q^{-r/3})$.

If $k = 2$, choose a primitive nonzero normal vector $w = (w_0, w_1, w_2) \in \F_q[S]^3$ orthogonal to $\mathcal{L}(\eta)$.
Writing $\tau = u_0(S) + T u_1(S) + T^2 u_2(S)$, the orthogonality relation $\sum_{i=0}^{2} w_i A_i = 0$ is a ternary quadratic form $Q_w(u_0, u_1, u_2) = 0$ with symmetric matrix
\[
M_w = \begin{pmatrix}
w_0 & w_1 & w_2 \\
w_1 & w_2 & S w_0 \\
w_2 & S w_0 & S w_1
\end{pmatrix},
\qquad
\det M_w = -(S^2 w_0^3 + S w_1^3 + w_2^3).
\]
Because $S^2 w_0^3$, $S w_1^3$, and $w_2^3$ have distinct degrees modulo $3$, we have $\det M_w \neq 0$, so some diagonal entry is nonzero.
Fixing the other two slots leaves a quadratic equation over $\F_q(S)$ with at most two solutions, giving probability $O_q(q^{-r/3})$.

Suppose now that $k = 3$.
Pick three $\F_q(S)$-linearly independent rows in $\mathcal{L}(\eta)$ forming a matrix $B$ with $D_0 := \det B \neq 0$ and $\deg_S D_0 \le 3 a_{\mathrm{cone}}$.
Since $r/n \le 0.01$, we have $m > 3 a_{\mathrm{cone}} + O(1)$.
Multiplying $B(E_0, E_1, E_2)^\top = O(S^{-m-1})$ by the adjugate of $B$ yields $D_0 E_i(S) = P_{0,i}(S) + O(S^{2 a_{\mathrm{cone}} - m - 1})$ with $\deg_S P_{0,i} < \deg_S D_0$.
Taking the inner product with any $(A_0, A_1, A_2) \in \mathcal{L}(\eta)$ of degree $\le a_{\mathrm{cone}}$ forces $\sum_i A_i P_{0,i} \equiv 0 \pmod{D_0}$.
Cancelling $\gcd(D_0, P_{0,0}, P_{0,1}, P_{0,2})$ gives the minimal monic $D_{\mathrm{cone}} \in \F_q[S]$ and a primitive triple $(P_0, P_1, P_2)$ with $D_{\mathrm{cone}} \mid Q_P(u_0, u_1, u_2) := \sum_i P_i A_i$.

We bound the finite-place probability of $D_{\mathrm{cone}} \mid Q_P$ and the infinite-place tail separately, then take their geometric mean.
At the finite place, fix $O(1)$ top digits of $\tau$ so that the three free slots $(u_0, u_1, u_2)$ have equal length $\ell_0 = r/3 + O(1)$.
At each prime power $p^e \parallel D_{\mathrm{cone}}$ ($e \ge 1$), primitivity ensures that some diagonal coefficient of $Q_P$ is a unit modulo $p$ (after an invertible $\F_q$-linear change of variables if $p = S$).
Fixing the other two slots and completing the square yields $y^2 \equiv \Delta_0 \pmod{p^e}$, whose local pass rate is at most $2 |p|^{-\lceil e/2\rceil}$ (with $|p| = q^{\deg_S p}$).
Because $q \ge 3$ and $2 \cdot 3^{-\lceil e/2\rceil} \le 3^{-e/10}$ for every $e \ge 1$ (worst case $e = 2$: $2/3 < 3^{-1/5}$), we have $2 |p|^{-\lceil e/2\rceil} \le |p|^{-e/10}$.
If some prime $p \mid D_{\mathrm{cone}}$ has $\deg_S p > \ell_0$, the free slot injects into $\F_q[S]/p$ with at most two solutions, giving pass rate $O_q(q^{-\ell_0})$.
Otherwise, greedily assembling prime powers of $D_{\mathrm{cone}}$ yields a divisor $D_1 \mid D_{\mathrm{cone}}$ with $\deg_S D_1 \le \ell_0$ and $\deg_S D_1 \ge \min(\deg_S D_{\mathrm{cone}}, \ell_0/2 - O(1))$, on which all three slots are uniform modulo $D_1$.
CRT across $D_1$ therefore gives pass rate $O_q(q^{-\min(r, \deg_S D_{\mathrm{cone}})/60})$.

At infinity,~\eqref{p2:eq:laurent-eta} gives $E_\eta(T) = R(T)/D_{\mathrm{cone}}(T^3) + O(T^{-e-1})$ with $e \ge 3m - 6 a_{\mathrm{cone}} - O(1) \ge 2r$ and exact $d_\infty = n - e$.
Whenever $D_{\mathrm{cone}} \mid Q_P$, the rational term contributes no negative powers in the sampled window, while the $j$-th residual equation ($0 \le j < m$) has leading $\tau^2$-coefficient at index $e - 3j$.
Indices $r \le e - 3j < 2r$ supply at least $\min(r, d_\infty)/3 - O(1)$ equations.
Because the coefficients of $\tau^2$ in degrees $[r, 2r - 1]$ are triangularly invertible in the coefficients of monic $\tau$ (with unit multiplier $2 \in \F_3^\times \subset \F_q^\times$), the infinite-place pass rate is $O_q(q^{-\min(r, d_\infty)/3})$.
Taking the geometric mean of the finite-place bound $q^{-\min(r, \deg_S D_{\mathrm{cone}})/60}$ and the infinite-place bound $q^{-\min(r, d_\infty)/3}$ gives pass rate $O_q(q^{-\min(r, \deg_S D_{\mathrm{cone}} + d_\infty)/120}) \ll_q q^{-C/120}$, proving~\eqref{p2:eq:collision-bound}.

\emph{Proof of \textup{(ii)}.}
Represent $\xi \in V^*$ by $L(T) \in T^{-1}\F_q[[T^{-1}]]$ via $\xi(U) = [T^{-1}](L(T) U(T))$.
Integration by parts identifies $E_\eta(T)$ with the truncation of $-\pi(T) L'(T)$ to $T^{-1}, \dots, T^{-n}$.
When $\deg_S D_{\mathrm{cone}} + d_\infty \le C$, letting $J_0(T) := [-\pi L']_{\ge 0} \in \F_q[T]$ denote the polynomial part of $-\pi L'$ gives
\[
Q(T) := -\frac{J_0(T) + R(T)/D_{\mathrm{cone}}(T^3)}{\pi(T)}
= -\frac{\pi(T)^2\bigl(J_0(T) D_{\mathrm{cone}}(T)^3 + R(T)\bigr)}{\bigl(\pi(T) D_{\mathrm{cone}}(T)\bigr)^3},
\]
which agrees with $L'(T)$ through the first $n + r - O(C)$ negative powers of $T$.
Because $L'(T)$ has no $T^{3i+2}$ terms and $n - 2r \gg C$, the numerator $\pi^2(J_0 D_{\mathrm{cone}}^3 + R)$ has zero $T^{3i+2}$ slot, so $Q(T)$ has an explicit rational antiderivative.
Any root of squarefree $\pi$ failing to cancel in $J_0 D_{\mathrm{cone}}^3 + R$ would yield a pole of order $3 v_p(D_{\mathrm{cone}}) + 1 \equiv 1 \pmod{3}$, impossible for the derivative of a rational function in characteristic three.
Hence $\pi \mid (J_0 D_{\mathrm{cone}}^3 + R)$, and integrating gives $Q = L_0'$ with denominator dividing $D_{\mathrm{cone}}(T)^3 \mid Q_*$.
Dropping $T^{3j}$ terms from $L - L_0$ leaves only the top $C' = c_{\mathrm{top}} C$ digits, proving (ii).
\end{proof}

Partition $\mathcal{A}$ into non-empty \emph{ray classes} $\mathcal{C}$ obtained by fixing $U \bmod Q_*$ and the top $C'$ digits of $U$.
For each $\pi \in \Omega_r$ and each ray class $\mathcal{C}$, put
\begin{equation}
\label{p2:eq:ppi-def}
p_\pi(\mathcal{C}) := \frac{\#(\mathcal{C} \cap \mathcal{S}_{\mathrm{BW},\pi})}{\#\mathcal{C}}.
\end{equation}
Given an absolute threshold $c_0 > 0$, define the nonnegative weight $g_\pi : \mathcal{A} \to \R_{\ge 0}$ on each ray class $\mathcal{C}$ by
\begin{equation}
\label{p2:eq:gpi-def}
g_\pi(U) :=
\begin{cases}
p_\pi(\mathcal{C})^{-1} \mathbf{1}_{\mathcal{S}_{\mathrm{BW},\pi}}(U), & p_\pi(\mathcal{C}) \ge c_0, \\
0, & p_\pi(\mathcal{C}) < c_0,
\end{cases}
\qquad
W(F) := \E_{\pi \in \Omega_r}\bigl[g_\pi((\pi F)')\bigr].
\end{equation}

\begin{corollary}[Ray-class $L^2$ reduction]
\label{p2:cor:l2-reduction}
With $W$ defined by~\eqref{p2:eq:gpi-def} and fixed $c_0 > 0$, we have $\E_{F \in \M_n}[W(F)] \le 1$,
\begin{equation}
\label{p2:eq:weighted-main}
\bigl|\E_{F \in \M_n}\bigl[W(F)\,\mu(F)\,\mu(F + h)\bigr]\bigr| \;\ll_q\; q^{-c_{\mathrm{BW}} n},
\end{equation}
and
\begin{equation}
\label{p2:eq:l2-error}
\E_{F \in \M_n}\bigl|1 - W(F)\bigr|^2 \;\ll_q\; \frac{q^{-C/120} + |\Omega_r|^{-1}}{c_0} + \E_{\pi \in \Omega_r} \Pr_{\mathrm{ray}}\bigl(p_\pi(\mathcal{C}) < c_0\bigr),
\end{equation}
where $\Pr_{\mathrm{ray}}$ averages over $\mathcal{C}$ weighted by $\#\mathcal{C}/\#\mathcal{A}$, uniformly in $h$ with $\deg h \le 0.08 n$.
\end{corollary}

\begin{proof}
Since $g_\pi \ge 0$ is supported on $\mathcal{S}_{\mathrm{BW},\pi}$ with ray-class mean $\mathbf{1}_{\{p_\pi(\mathcal{C}) \ge c_0\}} \le 1$, we have $\E[W] \le 1$, and~\eqref{p2:eq:weighted-main} follows from Proposition~\ref{p2:prop:fibre-bw} by conditioning on the fibre $(\pi F)' = C_0$ for each $\pi \in \Omega_r$.
For~\eqref{p2:eq:l2-error}, set $f_\pi(U) := g_\pi(U) - \mathbf{1}_{\{p_\pi(\mathcal{C}(U)) \ge c_0\}}$ and $e_\pi(U) := \mathbf{1}_{\{p_\pi(\mathcal{C}(U)) < c_0\}}$, so $1 - W(F) = \E_\pi[e_\pi((\pi F)')] - \E_\pi[f_\pi((\pi F)')]$.
Jensen's inequality bounds $\E_F|\E_\pi e_\pi((\pi F)')|^2 \le \E_\pi \Pr_{\mathrm{ray}}(p_\pi < c_0)$.
Because $\E_{U \in \mathcal{C}}[f_\pi(U)] = 0$ on every ray class $\mathcal{C}$, Proposition~\ref{p2:prop:conic-parseval}(ii) forces $\widehat{f_\pi}(\xi) = 0$ whenever $\Phi_\pi^*\xi$ has complexity at most $C$.
Moreover, $\|f_\pi\|_2^2 \le \|g_\pi\|_2^2 \le 1/c_0$.
Expanding $\E_F|\E_\pi f_\pi((\pi F)')|^2$ via Parseval on $V_n$, bounding cross terms on shared frequencies by $2|a_\pi \overline{a_\tau}| \le |a_\pi|^2 + |a_\tau|^2$, and invoking Proposition~\ref{p2:prop:conic-parseval}(i) gives
\[
\E_F\bigl|\E_\pi f_\pi((\pi F)')\bigr|^2
\;\le\; \frac{1}{|\Omega_r| c_0} + \E_\pi \sum_{\xi\text{ high}} |\widehat{f_\pi}(\xi)|^2 \Pr_{\tau \in \Omega_r}(\Phi_\pi^*\xi \perp \tau^2 V_m^3)
\;\ll_q\; \frac{q^{-C/120} + |\Omega_r|^{-1}}{c_0}. \qedhere
\]
\end{proof}

\begin{remark}
\label{p2:rem:class-norm}
One may alternatively normalize $g_\pi$ by the axis-class average $\bar p_{\mathfrak{a}}(\mathcal{C})$ over axes $\pi$ in a fixed class $\mathfrak{a}$ (modulo $Q_*^3$ and top $O(C)$ digits, so that $(\pi F)'$ stays in the same ray class $\mathcal{C}$).
On classes with $\bar p_{\mathfrak{a}}(\mathcal{C}) > 0$, this makes the class-averaged ray bias vanish identically and bounds the high-frequency squared norm by $\E_{\mathrm{ray}}[\bar p_{\mathfrak{a}}^{-1}]$ without multiplying by the number of axis classes; classes with $\bar p_{\mathfrak{a}}(\mathcal{C}) = 0$ must still be excised as bad rays, and passing from full linear axis classes to squarefree axes $\Omega_r$ uses that non-empty squarefree classes already exclude $p^2$ for $\deg p \le C$, leaving $O_q(q^{-C} + q^{-r/2 + O(\deg Q_*)})$ non-squarefree loss.
Our proof below uses the direct per-axis normalization~\eqref{p2:eq:gpi-def} with Fubini averaging, which handles all three settings (M\"obius, Liouville, and arithmetic progressions) uniformly.
\end{remark}

\section{Cubic-box linearization and average CRT below $K$}
\label{p2:sec:poisson}

Every $U \in \mathcal{A}$ has a unique representation $U = \bar X^3 - T \bar Y^3$ with $\bar X, \bar Y \in \F_q[T]$.
Given a monic modulus $S$ with $Q_* \mid S$ and $\deg S \le 2\theta_0 n$, fixing $\bar X, \bar Y \bmod S$ together with their top $O(C + \log n)$ coefficients decomposes each non-empty ray class into equal-sized \emph{cubic boxes}
\begin{equation}
\label{p2:eq:cubic-box}
\mathcal{B}_{U_0} := \bigl\{U_0 + S^3(X^3 - T Y^3) : (X, Y) \in V_{k_1} \times V_{k_2}\bigr\},
\end{equation}
where $|k_1 - k_2| \le O(1)$ and the free box dimension satisfies
\begin{equation}
\label{p2:eq:K-dim}
K := k_1 + k_2 = \tfrac{2}{3}(n + r) - 2\deg S - O(C + \log n) \ge \tfrac{2}{3}n - 4\theta_0 n - o(n).
\end{equation}
Multiplying by $S^3$ preserves $\Img(\partial)$ because $(S^3)' = 0$.

\begin{proposition}[Exact cubic-box Poisson formula and average CRT]
\label{p2:prop:cubic-poisson}
Let $\mathcal{B}_{U_0}$ be a cubic box of the form~\eqref{p2:eq:cubic-box} and let $b_0 \in \Img(\partial)$ be arbitrary.
For any coprime squarefree polynomials $M_0, M_1 \in \F_q[T]$ with $R := M_0 M_1$ coprime to $S$ and $d_{\mathrm{mod}} := \deg R$, let $\gamma \in \F_q[T]/R$ be the unique cube root of $T \bmod R$ \textup{(}so $\gamma \equiv 0 \pmod{T}$ if $T \mid R$\textup{)}, and define $c \in \F_q[T]/R$ by CRT from
\[
c \equiv -S^{-1} U_0^{1/3} \pmod{M_0}, \qquad c \equiv -S^{-1}(U_0 + b_0)^{1/3} \pmod{M_1}.
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item With the absolute-trace character $e_R(f) := e_q\bigl([T^{-1}](f/R)\bigr)$,
\begin{equation}
\label{p2:eq:exact-poisson}
\mathcal{N}_{M_0, M_1}(b_0) := \#\bigl\{U \in \mathcal{B}_{U_0} : M_0 \mid U,\; M_1 \mid (U + b_0)\bigr\}
= q^{K - d_{\mathrm{mod}}} \sum_{\substack{u \in V_{(d_{\mathrm{mod}} - k_1)_+},\; v \in V_{(d_{\mathrm{mod}} - k_2)_+} \\ v \equiv \gamma u \pmod{R}}} e_R(-u c).
\end{equation}
\item For any fixed degrees $d_0 + d_1 = d_{\mathrm{mod}}$, the normalized absolute CRT error summed over all coprime squarefree pairs $(M_0, M_1)$ of degrees $(d_0, d_1)$ coprime to $S$ satisfies
\begin{equation}
\label{p2:eq:avg-crt}
\sum_{\substack{\deg M_0 = d_0,\; \deg M_1 = d_1 \\ (M_0 M_1, S) = 1,\; \mu^2(M_0 M_1) = 1}} \left|\frac{\mathcal{N}_{M_0, M_1}(b_0)}{q^K} - \frac{1}{|M_0 M_1|}\right|
\;\ll_q\; q^{-d_{\mathrm{mod}} + (d_{\mathrm{mod}} - k_1)_+ + (d_{\mathrm{mod}} - k_2)_+ + o(n)},
\end{equation}
uniformly in $S$, $U_0$, $b_0$, and arbitrary divisor-bounded multiplicities.
In particular, when $d_{\mathrm{mod}} \ge \max(k_1, k_2)$ the bound is $q^{d_{\mathrm{mod}} - K + o(n)}$, and when $2 d_{\mathrm{mod}} < 3\min(k_1, k_2) - O(1)$ the error vanishes identically for every individual pair $(M_0, M_1)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $R$ is squarefree, $\F_q[T]/R$ is a finite product of finite fields of characteristic three, on which $z \mapsto z^3$ is a bijection.
Because $(R, S) = 1$, the system $M_0 \mid U$, $M_1 \mid (U + b_0)$ is equivalent to $X - \gamma Y \equiv c \pmod{R}$.
Writing its indicator as $q^{-d_{\mathrm{mod}}} \sum_{u \in V_{d_{\mathrm{mod}}}} e_R\bigl(u(X - \gamma Y - c)\bigr)$ and summing over $(X, Y) \in V_{k_1} \times V_{k_2}$, nondegeneracy of the trace pairing on $\F_q$ identifies the orthogonal complement of $V_k$ under $e_R$ as $V_{(d_{\mathrm{mod}} - k)_+}$.
Hence the sum over $X$ vanishes unless $u \in V_{(d_{\mathrm{mod}} - k_1)_+}$, and the sum over $Y$ vanishes unless $v := \gamma u \bmod R$ lies in $V_{(d_{\mathrm{mod}} - k_2)_+}$, proving~\eqref{p2:eq:exact-poisson}.

For~\eqref{p2:eq:avg-crt}, the $u = 0$ term gives the main term $q^{K - d_{\mathrm{mod}}}$.
Every nonzero dual pair $(u, v)$ satisfies $R \mid (v^3 - T u^3)$.
Because $\deg(v^3) \equiv 0 \pmod{3}$ and $\deg(T u^3) \equiv 1 \pmod{3}$, the polynomial $v^3 - T u^3$ is nonzero of degree at most $3 d_{\mathrm{mod}}$, so it admits at most $q^{o(n)}$ ordered coprime squarefree factorizations $(M_0, M_1)$ (independent of $S$).
Summing $q^{-d_{\mathrm{mod}}}$ over all nonzero $(u, v) \in V_{(d_{\mathrm{mod}} - k_1)_+} \times V_{(d_{\mathrm{mod}} - k_2)_+}$ yields~\eqref{p2:eq:avg-crt}.
When $2 d_{\mathrm{mod}} < 3\min(k_1, k_2) - 2$, every nonzero $(u, v)$ satisfies $\deg(v^3 - T u^3) \le 3(d_{\mathrm{mod}} - \min(k_1, k_2)) + 1 < d_{\mathrm{mod}}$, so no nonzero dual pair exists.
\end{proof}

\section{Fubini subgroup Parseval pairing}
\label{p2:sec:parseval}

Fix a box modulus $S$ with $Q_* \mid S$ and $\deg S \le 2\theta_0 n$, and fix a source cubic box $\mathcal{B}_{U_0} = U_0 + G$, where $G := S^3(V_{k_1}^3 - T V_{k_2}^3)$.
Write a monic axis $\pi \in \M_r$ as $\pi = T^r + p$ with $p \in V_r$.
Conditioning on a fixed coset of $p \bmod S^3$ (and on fixed top $O(C + \log n)$ digits of $p$ if required by a box subdivision) writes $b_\pi = (\pi h)' = b_* + w$, where $b_*$ is fixed and $w$ varies uniformly over the $\F_q$-linear subgroup
\begin{equation}
\label{p2:eq:shift-subgroup}
\Lambda_r := S^3\bigl\{(\tilde p h)' : \tilde p \in V_{L_r}\bigr\} \subset G,
\qquad
L_r := r - 3\deg S - O(C + \log n).
\end{equation}
Because $\deg S \le 2\theta_0 n = 2 \cdot 10^{-6}\varepsilon n$ and $r \ge \lfloor \varepsilon n \rfloor$, we have $L_r \ge 0.99 r$ for large $n$.
Note that the dimension of $\Lambda_r$ does not degrade as $\deg h$ grows: $(\tilde p h)' = 0$ holds if and only if $\tilde p = g_h z^3$ where $g_h := \prod_{p \in \mathcal{P}} p^{(-v_p(h) \bmod 3)}$, so the kernel has dimension at most $\lceil L_r / 3 \rceil$ regardless of $\deg h$, giving
\begin{equation}
\label{p2:eq:subgroup-dim}
\dim_{\F_q} \Lambda_r \;\ge\; \frac{2}{3} L_r - 1 \;\ge\; \frac{1}{2}\varepsilon n.
\end{equation}
Moreover, $U \mapsto U + b_*$ maps $\mathcal{B}_{U_0}$ bijectively onto the shifted cubic box $\mathcal{B}_{V_0}$ with $V_0 := U_0 + b_*$.

On $\mathcal{B}_{V_0}$, define the normalized single-prime weight
\begin{equation}
\label{p2:eq:f1-def}
f_1(V) := \frac{1}{p_1} \sum_{\substack{P \in \mathcal{P} \\ \deg P \in J}} \mathbf{1}_{P \mid V}.
\end{equation}
By~\eqref{p2:eq:basic-ineqs}, every $V \in \mathcal{B}_{V_0}$ satisfies $0 \le f_1(V) \le 3/p_1$ pointwise.

\begin{proposition}[Uniform per-box subgroup Parseval pairing]
\label{p2:prop:subgroup-parseval}
There exists an absolute constant $c_2 > 0$ such that for all sufficiently large $n$, every $h \in \F_q[T] \setminus \{0\}$ with $\deg h \le 0.08 n$, every modulus $S$ with $Q_* \mid S$ and $\deg S \le 2\theta_0 n$, every cubic box $\mathcal{B}_{U_0}$, every fixed axis coset modulo $S^3$ \textup{(}and $O(C + \log n)$ top digits\textup{)}, and every indicator function $f_0 : \mathcal{B}_{U_0} \to \{0, 1\}$ with density $\alpha := \E_{U \in \mathcal{B}_{U_0}}[f_0(U)] \ge \beta$, the random variable $Z(w) := \E_{U \in \mathcal{B}_{U_0}}[f_0(U) f_1(U + b_* + w)]$ satisfies
\begin{equation}
\label{p2:eq:parseval-conc}
\Pr_{w \in \Lambda_r}\!\left(Z(w) < \frac{3}{4}\alpha\right) \;\ll_q\; q^{-c_2 n}.
\end{equation}
Consequently, for any family of box indicators $f_0$ with densities $\alpha(\mathcal{B}_{U_0}) \ge \beta$, averaging over all boxes and axis cosets by Fubini without any union bound over boxes yields the same bound for $\E_{\mathrm{box}} \Pr_{\pi \in \Omega_r}(Z_\pi < \frac{3}{4}\alpha(\mathcal{B}_{U_0}))$, where $Z_\pi := \E_{U \in \mathcal{B}_{U_0}}[f_0(U) f_1(U + b_\pi)]$.
\end{proposition}

\begin{proof}
Write $F_0(u) := f_0(U_0 + u)$ and $F_1(u) := f_1(V_0 + u)$ for $u \in G$.
Decomposing $G$ into cosets $c + \Lambda_r$ and letting $\widehat{F_{i,c}}(\gamma) := \E_{y \in \Lambda_r}[F_i(c + y) \overline{\gamma(y)}]$ for $\gamma \in \widehat{\Lambda_r}$, Fourier inversion on $\Lambda_r$ gives $\widehat{Z}(\gamma) = \E_c[\overline{\widehat{F_{0,c}}(\gamma)} \widehat{F_{1,c}}(\gamma)]$.
Since $0 \le \widehat{F_{0,c}}(0) \le 1$, $\E_c[\widehat{F_{0,c}}(0)] = \alpha$, and $\sum_\gamma \E_c|\widehat{F_{0,c}}(\gamma)|^2 = \alpha$, Cauchy--Schwarz and Parseval yield
\begin{equation}
\label{p2:eq:Z-mean}
\bigl|\E_{w \in \Lambda_r}[Z(w)] - \alpha\bigr|^2
\;\le\; \alpha\,\E_c\bigl|\widehat{F_{1,c}}(0) - 1\bigr|^2,
\end{equation}
\begin{equation}
\label{p2:eq:Z-var}
\Var_{w \in \Lambda_r}(Z)
\;\le\; \alpha \max_{\gamma \neq 0} \E_c\bigl|\widehat{F_{1,c}}(\gamma)\bigr|^2.
\end{equation}

Expanding $|\widehat{F_{1,c}}(\gamma)|^2$ gives
\[
\E_{c \in G/\Lambda_r}\bigl|\widehat{F_{1,c}}(\gamma)\bigr|^2
= \E_{w \in \Lambda_r} \gamma(w)\,\frac{1}{p_1^2} \sum_{\deg P_1, \deg P_2 \in J} \frac{\mathcal{N}_{P_1, P_2}(w)}{q^K}.
\]
Because $\deg S \le 2\theta_0 n \ll \min J$, every prime $P$ with $\deg P \in J$ is automatically coprime to $S$.
On the diagonal $P_1 = P_2 = P$, divisibility by $P$ of both $V_0 + u$ and $V_0 + u + w$ forces $P \mid w$.
Since $\deg w \le r + \deg h - 1 < 0.09 n < (\frac{1}{3} - 2\delta)n \le \deg P$, this occurs only when $w = 0$.
At $w = 0$, every $P \in J$ satisfies $2\deg P < 3\min(k_1, k_2) - O(1)$, so $\mathcal{N}_{P,P}(0)/q^K = 1/|P|$ exactly by Proposition~\ref{p2:prop:cubic-poisson}(ii).
Hence the diagonal contributes $p_1^{-1}\mathbf{1}_{w=0}$, whose Fourier transform at every $\gamma \in \widehat{\Lambda_r}$ is $(p_1 |\Lambda_r|)^{-1} \ll_q q^{-\frac{1}{2}\varepsilon n}$ by~\eqref{p2:eq:subgroup-dim}.

For off-diagonal pairs $P_1 \neq P_2$, we have $\deg(P_1 P_2) \le (\frac{2}{3} - 2\delta)n < K - \delta n$ by~\eqref{p2:eq:K-dim}.
Proposition~\ref{p2:prop:cubic-poisson}(ii) gives
\[
\frac{1}{p_1^2} \sum_{\substack{P_1 \neq P_2 \\ \deg P_i \in J}} \frac{\mathcal{N}_{P_1, P_2}(w)}{q^K}
= 1 - \frac{1}{p_1^2}\sum_{\deg P \in J} \frac{1}{|P|^2} + O_q\bigl(q^{-\delta n + o(n)}\bigr),
\]
uniformly in $w \in \Lambda_r$.
The constant main term vanishes for $\gamma \neq 0$, while at $\gamma = 0$ we have $\E_u[F_1(u)] = 1$ exactly, giving
\[
\E_c\bigl|\widehat{F_{1,c}}(0) - 1\bigr|^2 \;\ll_q\; q^{-\frac{1}{2}\varepsilon n},
\qquad
\max_{\gamma \neq 0} \E_c\bigl|\widehat{F_{1,c}}(\gamma)\bigr|^2 \;\ll_q\; q^{-\frac{1}{2}\varepsilon n}.
\]
Applying Chebyshev's inequality with $\alpha \ge \beta = 7/10000$ yields~\eqref{p2:eq:parseval-conc} with an absolute $c_2 > 0$.
Because the bound~\eqref{p2:eq:parseval-conc} is uniform across every box and every axis coset, averaging over boxes and cosets by Fubini (and passing from $\M_r$ to $\Omega_r$ at a factor $(1 - q^{-1})^{-1} \le 3/2$) preserves the same exponential bound without multiplying by the number of boxes.
\end{proof}

\section{Exact Euler cancellation, prime-power rank, and Selberg sieve}
\label{p2:sec:selberg}

Let $\mathcal{B}_{V_0} = V_0 + S^3(V_{k_1}^3 - T V_{k_2}^3)$ be any shifted cubic box with $Q_* \mid S$ and $\deg S \le 2\theta_0 n$.
Define the bad event $\mathcal{E}_{\mathrm{bad}} \subset \mathcal{B}_{V_0}$ to consist of those $V \in \mathcal{B}_{V_0}$ whose simple prime factors of degree greater than $a$ have total degree exceeding $b$, while having repeated-prime radical of degree at most $H$.
Set $f_1^{\mathrm{bad}}(V) := f_1(V) \mathbf{1}_{\mathcal{E}_{\mathrm{bad}}}(V)$ and $\Delta := 3\delta$.

\subsection{Exact Euler-product residue cancellation}
\label{p2:subsec:euler}

For each monic irreducible $p \in \mathcal{P}$, set $j_p := \deg p$, $b_p := q^{-j_p}$, and $a_p := b_p/(1 - b_p)$.
For any nonzero polynomial $Q \in \F_q[T]$, define
\begin{equation}
\label{p2:eq:LQ-GQ-def}
\begin{aligned}
L(Q) &:= \prod_{p \mid Q} (1 - b_p)^{-1},
\qquad
F_Q(u) := \prod_{p \nmid Q} (1 + a_p u^{j_p}), \\
G_Q(w) &:= \sum_{j=0}^{w} [u^j] F_Q(u)
= \sum_{\substack{\deg A \le w \\ (A, Q) = 1}} \frac{\mu^2(A)\,L(A)}{|A|}.
\end{aligned}
\end{equation}

\begin{lemma}[Exact small-prime Euler cancellation]
\label{p2:lem:euler-cancel}
Let $Q \in \F_q[T]$ be nonzero and let $H_Q(u) := L(Q)(1 - u) F_Q(u) = \sum_{j \ge 0} h_j u^j$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item As formal power series,
\begin{equation}
\label{p2:eq:HQ-euler}
H_Q(u) = \prod_{p \nmid Q} \bigl(1 + a_p b_p(u^{j_p} - u^{2 j_p})\bigr) \prod_{p \mid Q} \frac{1 - b_p u^{j_p}}{1 - b_p},
\end{equation}
with $\sum_{j \ge 0} |h_j| < \infty$, $\sum_{j \ge 0} j |h_j| < \infty$, and $H_Q(1) = 1$ exactly.
Consequently, for every integer $w \ge 0$,
\begin{equation}
\label{p2:eq:LQ-GQ-bound}
L(Q) G_Q(w) = \sum_{j=0}^{w} (w - j + 1) h_j,
\qquad
\bigl|L(Q) G_Q(w) - (w + 1)\bigr| \;\le\; \sum_{j \ge 0} j |h_j|.
\end{equation}
\item If every prime factor $p \mid Q$ satisfies $\deg p \le C$, then $\sum_{j \ge 0} j |h_j| \le 100(C + 1)^2 (C + 3)$.
More generally, if $Q = D Q_*$ where $D \in \F_q[T]$ is any nonzero polynomial of degree at most $n$, then
\begin{equation}
\label{p2:eq:HQ-general-S}
\sum_{j \ge 0} j |h_j| \;\ll_q\; (1 + \log n)^3,
\qquad
\sum_{p \mid Q} j_p b_p \;\ll_q\; 1 + \log n.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
By the Euler product of the polynomial zeta function $(1 - u)^{-1} = \prod_{p \in \mathcal{P}}(1 - b_p u^{j_p})^{-1}$, we have
\[
H_Q(u) = \prod_{p \nmid Q} (1 - b_p u^{j_p})(1 + a_p u^{j_p}) \prod_{p \mid Q} \frac{1 - b_p u^{j_p}}{1 - b_p}.
\]
Because $a_p - b_p = a_p b_p$, each factor for $p \nmid Q$ equals $1 + a_p b_p(u^{j_p} - u^{2 j_p})$, establishing~\eqref{p2:eq:HQ-euler}.
Using $I_q(j) \le q^j/j$ and $q \ge 3$, we compute
\[
\sum_{p \in \mathcal{P}} 2 a_p b_p \le 2 \sum_{j \ge 1} \frac{q^j}{j} \cdot \frac{1}{q^j(q^j - 1)} \le \frac{3}{2},
\qquad
\sum_{p \in \mathcal{P}} 3 j_p a_p b_p \le 3 \sum_{j \ge 1} \frac{1}{q^j - 1} \le \frac{9}{4}.
\]
Thus the infinite product over $p \nmid Q$ has coefficient $\ell^1$-norm at most $e^{3/2}$ and relative first moment at most $9/4$.
In particular $H_Q(u)$ converges absolutely with finite first moment at $u = 1$, where every factor in~\eqref{p2:eq:HQ-euler} equals $1$, so $H_Q(1) = 1$.
Since $L(Q) F_Q(u) = H_Q(u)/(1 - u)$, summing coefficients up to degree $w$ gives $L(Q) G_Q(w) = \sum_{j \le w} (w - j + 1) h_j$; subtracting $(w + 1) = (w + 1) \sum_{j \ge 0} h_j$ yields $|L(Q) G_Q(w) - (w + 1)| \le \sum_{j \ge 0} j |h_j|$, proving (i).

For (ii), for each $p \mid Q$, the factor $(1 - b_p u^{j_p})/(1 - b_p)$ has coefficient $\ell^1$-norm $(1 + b_p)/(1 - b_p)$ and relative first moment $j_p b_p/(1 + b_p) \le j_p b_p$.
If $p \mid Q \implies j_p \le C$, then $\sum_{p \mid Q} \log\frac{1 + b_p}{1 - b_p} \le \sum_{j=1}^{C} \frac{2}{j} + \sum_{j \ge 1} \frac{3}{4 j q^{2j}} \le 2\log(C + 1) + 2 + \frac{9}{32}$ and $\sum_{p \mid Q} j_p b_p \le C$, whence multiplying the $\ell^1$-norm by the sum of relative first moments yields $\sum_{j \ge 0} j |h_j| \le 100(C + 1)^2(C + 3)$.
When $Q = D Q_*$ with $\deg D \le n$, set $B_0 := \lceil 2\log_q(n + 2) \rceil$: primes of degree $\le B_0$ contribute $\ll_q (1 + \log n)^3$ by the same calculation (noting $C \le B_0$), while primes $p \mid D$ with $j_p > B_0$ satisfy $\sum_{p \mid D,\, j_p > B_0} j_p b_p \le n q^{-B_0} \le n^{-1}$, yielding~\eqref{p2:eq:HQ-general-S}.
\end{proof}

\begin{remark}
\label{p2:rem:euler-direction}
Even for $Q = 1$, one has $G_1(1) = 1 + q/(q - 1) \neq 2$, so $G_1(w)$ is not identically $w + 1$.
Grouping monic polynomials of degree $\le z$ by their squarefree radical gives the one-sided lower bound $G_1(z) \ge z + 1$ (used in the Selberg denominator~\eqref{p2:eq:GM-bound} below), whereas bounding $L(Q) G_Q(w)$ from above without losing $L(Q)$ requires the exact residue identity $H_Q(1) = 1$ of Lemma~\ref{p2:lem:euler-cancel}.
\end{remark}

\subsection{Powerful tail excision and boxwise prime-power rank}
\label{p2:subsec:prime-power}

Recall that a monic polynomial $B \in \F_q[T]$ is \emph{powerful} if $v_p(B) \ge 2$ for every irreducible $p \mid B$.

\begin{lemma}[Global powerful tail, small-modulus rank, and boxwise first moment]
\label{p2:lem:prime-power}
Let $\mathcal{B}_{V_0}$ be a cubic box~\eqref{p2:eq:cubic-box} with modulus $S$ satisfying $Q_* \mid S$ and $\deg S \le 2\theta_0 n$, let $g_0 := \gcd(V_0, S^3)$, and write $\widetilde V := V / g_0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Writing $V = x_0^3 - T y_0^3$ in $\mathcal{A}$ and $g(V) := \gcd(x_0, y_0)$, we have $V = g(V)^3 V_1$ with $V_1$ squarefree, so the powerful part of $V$ has degree at most $4\deg g(V)$.
On the conditioned box $\mathcal{B}_{V_0}$,
\begin{equation}
\label{p2:eq:gcd-tail}
\Pr_{V \in \mathcal{B}_{V_0}}\!\bigl(\deg g(V) > H/4\bigr) \;\ll_q\; q^{-H/8},
\end{equation}
and the event that the repeated-prime radical of $V$ exceeds $H$ likewise has probability $O_q(q^{-H/8})$.
\item Let $B \in \F_q[T]$ be a monic powerful polynomial with $(B, S) = 1$ and $\deg B \le H$, and put
\begin{equation}
\label{p2:eq:JB-def}
J_B := \prod_{p^j \parallel B} p^{\lceil j/3 \rceil}.
\end{equation}
Then $2\deg J_B \le \deg B \le H$, the set $\{V \in \mathcal{B}_{V_0} : B \mid V\}$ is a union of equal-sized product sub-boxes modulo $J_B$ of free dimension $K_B := K - 2\deg J_B \ge K - H$ with translation directions $S^3 J_B^3(V_{k_1 - \deg J_B}^3 - T V_{k_2 - \deg J_B}^3)$, and
\begin{equation}
\label{p2:eq:rho-B}
\rho(B) := \Pr_{V \in \mathcal{B}_{V_0}}(B \mid V) \;\le\; \prod_{p^j \parallel B} |p|^{-\lceil(j - 1)/3\rceil - \lceil j/3\rceil} \;\le\; |B|^{-3/5}.
\end{equation}
\item Uniformly over all boxes $\mathcal{B}_{V_0}$ with $\deg S \le 2\theta_0 n$, the repeated-prime degree mass of $\widetilde V$ satisfies
\begin{equation}
\label{p2:eq:sigma2-boxwise}
\E_{V \in \mathcal{B}_{V_0}}\!\left[\sum_{p \in \mathcal{P}} \bigl(v_p(\widetilde V) - 1\bigr)_+\,\deg p\right] \;\ll_q\; 1.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), write $x_0 = g x_1$ and $y_0 = g y_1$ with $(x_1, y_1) = 1$, so $V = g^3 V_1$ with $V_1 = x_1^3 - T y_1^3$.
Since $V_1' = -y_1^3$, any repeated prime of $V_1$ divides both $y_1$ and $x_1$, impossible.
Thus $V_1$ is squarefree, and every $p^j \parallel V$ with $j \ge 2$ satisfies $j \le 3 v_p(g) + 1 \le 4 v_p(g)$, so the powerful degree is at most $4\deg g$.
Over the full affine image $\mathcal{A}$, requiring $g \mid x_0$ and $g \mid y_0$ imposes $2\deg g + O(1)$ independent linear conditions, giving $\Pr_{\mathcal{A}}(\deg g > H/4) \ll q^{-H/4 + O(1)}$.
Conditioning on $\mathcal{B}_{V_0}$ multiplies by at most $q^{2\deg S + O(C + \log n)} \le q^{5\theta_0 n} \ll q^{H/8}$ (since $\theta_0 = 10^{-6}\varepsilon$), proving~\eqref{p2:eq:gcd-tail}; the repeated-prime radical divides $g$ and obeys the same bound.

For (ii), fix $p^j \parallel B$ ($j \ge 2$, $p \nmid S$) and choose $\gamma \in \F_q[T]$ with $\gamma^3 \equiv T \pmod{p}$.
Since $(T - \gamma^3)' = 1$, we have $v_p(T - \gamma^3) = 1$.
Writing $X^3 - T Y^3 = (X - \gamma Y)^3 - (T - \gamma^3) Y^3$, the two terms have $p$-adic valuations congruent to $0$ and $1 \pmod{3}$, so
\begin{equation}
\label{p2:eq:local-val}
v_p(X^3 - T Y^3) = \min\!\bigl(3 v_p(X - \gamma Y),\; 1 + 3 v_p(Y)\bigr)
\end{equation}
holds identically (including at $p = T$, where $\gamma = 0$).
For $\lceil j/3\rceil \deg p \le \min(k_1, k_2)$, the kernel of $(X, Y) \mapsto X^3 - T Y^3 \bmod p^j$ has $\F_q$-codimension $(\lceil(j - 1)/3\rceil + \lceil j/3\rceil)\deg p$, and any affine translate either is empty or has the same codimension.
Checking $j \ge 2 \pmod{3}$ gives $5(\lceil(j - 1)/3\rceil + \lceil j/3\rceil) \ge 3j$ and $2\lceil j/3\rceil \le j$.
Since $2\deg J_B \le \deg B \le H \ll \min(k_1, k_2)$, CRT across $p^j \parallel B$ proves~\eqref{p2:eq:rho-B}, and reducing $(X, Y) \bmod J_B$ decomposes the solution set into equal-sized product sub-boxes of dimension $K_B = K - 2\deg J_B \ge K - H$.

For (iii), we work directly on the conditioned box $\mathcal{B}_{V_0}$ rather than losing a conditioning factor $q^{2\deg S}$ from a global estimate.
For each prime $p \mid S$, if $v_p(V_0) < 3 v_p(S)$ (unsaturated), then $v_p(\widetilde V) = 0$ identically on $\mathcal{B}_{V_0}$; if $v_p(V_0) \ge 3 v_p(S)$ (saturated), then dividing by $p^{3 v_p(S)}$ leaves a unit direction multiplier modulo $p$ on the stripped box $\widetilde V$.
Hence~\eqref{p2:eq:local-val} applies to every prime $p \in \mathcal{P}$ (including saturated $p \mid S$) for all $j \ge 2$ with $j \deg p \le H$, giving $\Pr_{\mathcal{B}_{V_0}}(p^j \mid \widetilde V) \le |p|^{-3j/5}$.
Splitting the sum in~\eqref{p2:eq:sigma2-boxwise} at $j \deg p \le H$ gives
\[
\sum_{\substack{p \in \mathcal{P},\; j \ge 2 \\ j \deg p \le H}} (\deg p)\,\Pr_{\mathcal{B}_{V_0}}(p^j \mid \widetilde V)
\;\le\; \sum_{p \in \mathcal{P}} \sum_{j \ge 2} (\deg p)\,|p|^{-3j/5}
\;\ll_q\; 1,
\]
while the tail $j \deg p > H$ forces $\deg g(V) > H/4$, contributing at most $N \cdot \Pr_{\mathcal{B}_{V_0}}(\deg g > H/4) \ll_q n q^{-H/8} = o(1)$ by~\eqref{p2:eq:gcd-tail}.
\end{proof}

\begin{remark}
\label{p2:rem:short-box-warning}
The small-modulus cap $\deg B \le H$ in Lemma~\ref{p2:lem:prime-power}(ii) is essential: for $S = T + 1$ and $V = T^{3s} + (T + 1)^3(X^3 - T Y^3)$ on $V_{s-1}^2$ ($s \ge 2$), the unique multiple of $T^{3s}$ is $T^{3s}$ itself, giving actual probability $q^{-2s+2} > q^{-2s}$.
Excising $\deg B > H$ via~\eqref{p2:eq:gcd-tail} avoids this short-box rank saturation cleanly.
\end{remark}

\subsection{One-dimensional Selberg upper-bound sieve}
\label{p2:subsec:selberg}

\begin{proposition}[Uniform upper bound on bad row-$1$ weights]
\label{p2:prop:bad-row1}
For all sufficiently large $n$, every modulus $S$ of the form $S = D Q_*$ \textup{(}with $\deg D \le \theta_0 n$, or $S = s Q_*$ with $\deg s = O(\log n)$\textup{)}, and every shifted cubic box $\mathcal{B}_{V_0}$,
\begin{equation}
\label{p2:eq:bad-row1}
\E_{V \in \mathcal{B}_{V_0}}\bigl[f_1^{\mathrm{bad}}(V)\bigr] \;<\; \frac{\beta}{4}.
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{p2:lem:prime-power}(i) and $f_1(V) \le 3/p_1$, the contribution from $V$ with powerful part or repeated-prime radical of degree $> H$ is $O_q(q^{-H/8})$.
Restricting to the complement, let $P \in \mathcal{P}$ with $\deg P \in J$ divide $V \in \mathcal{E}_{\mathrm{bad}}$.
Because $\deg P > H$, $P$ is simple in $V$, and $\deg P < a$ by~\eqref{p2:eq:basic-ineqs}.
Removing $P$, all simple primes exceeding $a$ (total degree $> b$), and all prime factors dividing $S$ leaves a cofactor $W = A B$ coprime to $P S$ ($A$ monic squarefree, $B$ monic powerful, $(A, B) = 1$, $\deg B \le H$) with
\[
\deg(A B) \le N - \Bigl(\frac{1}{3} - 2\delta\Bigr)n - b
\le \bigl(2\delta + 12\varepsilon\bigr)n + O_q(\log n) \le \Delta n = 3\delta n
\]
for large $n$, such that $V/(P A B)$ has no irreducible factor of degree $\le a$ coprime to $M := P A B S$.

Put $z := \lfloor (\frac{1}{3} - \Delta - 10^{-4})n / 2 \rfloor$, so $n/7 < z < a$.
For each fixed $(P, A, B)$, let $(\lambda_d)$ be the Selberg upper-bound sieve weights \cite{FriedlanderIwaniec2010} supported on squarefree monic $d$ with $\deg d \le z$, $(d, M) = 1$, $\lambda_1 = 1$, and $|\lambda_d| \le 1$, satisfying
\begin{equation}
\label{p2:eq:GM-bound}
\sum_{d, e} \frac{\lambda_d \lambda_e}{|[d, e]|}
= \frac{1}{G_M(z)}
\;\le\; \frac{L(M)}{z + 1}
= \frac{L(P) L(A) L(B) L(S)}{z + 1},
\end{equation}
using $G_1(z) \ge z + 1$ from Remark~\ref{p2:rem:euler-direction}.
Consequently,
\begin{align*}
\E_{V \in \mathcal{B}_{V_0}}\bigl[f_1^{\mathrm{bad}}(V)\bigr]
\;\le\; \frac{1}{p_1} \sum_{\deg P \in J} &\sum_{\substack{\deg(AB) \le \Delta n \\ (AB, S) = 1,\; \deg B \le H}} \\
&\sum_{\substack{\deg d, \deg e \le z \\ (de, PABS) = 1}} \lambda_d \lambda_e \Pr_{V \in \mathcal{B}_{V_0}}\bigl(P A B [d, e] \mid V\bigr) + O_q(q^{-H/8}).
\end{align*}
For each fixed $B$ ($\deg B \le H$), decompose $\{V \in \mathcal{B}_{V_0} : B \mid V\}$ into sub-boxes modulo $J_B$ by Lemma~\ref{p2:lem:prime-power}(ii).
On each sub-box, the free dimension is $K_B \ge K - H$, the scaling factor $S^3 J_B^3$ is invertible modulo $R := P A [d, e]$, and
\[
\deg R \le \Bigl(\frac{1}{3} - \delta\Bigr)n + \Delta n + 2z \le \Bigl(\frac{2}{3} - \delta - 10^{-4}\Bigr)n < K - 2H.
\]
Applying Proposition~\ref{p2:prop:cubic-poisson}(ii) and summing against $\rho(B) \le |B|^{-3/5}$ bounds the total CRT error by $O_q(q^{-10^{-4} n + o(n)})$.

In the main term, $\sum_{\deg P \in J} |P|^{-1} = p_1$ cancels $p_1^{-1}$ and $L(P) \le 2$.
Dropping $(A, P B) = 1$ (an upper bound) while keeping $(A, S) = 1$ pairs $L(S)$ directly with $G_S(\lfloor \Delta n \rfloor)$: by Lemma~\ref{p2:lem:euler-cancel}(ii),
\[
L(S) \sum_{\substack{\deg A \le \Delta n \\ (A, S) = 1}} \frac{\mu^2(A)\,L(A)}{|A|}
= L(S)\,G_S(\lfloor \Delta n \rfloor)
\;\le\; \Delta n + 1 + O_q\bigl((1 + \log n)^3\bigr).
\]
For powerful $B$, the Euler factor at $p$ exceeds $1$ by at most $6 |p|^{-6/5}$ (monotone decreasing in $q \ge 3$), so $\sum_{B\text{ powerful}} L(B)|B|^{-3/5} \le 3^{30}$.
Combining these bounds with $(z + 1)^{-1} < 7/n$, $\Delta = 3\delta$, and $\delta = 10^{-40}$ yields
\[
\E_{V \in \mathcal{B}_{V_0}}\bigl[f_1^{\mathrm{bad}}(V)\bigr]
\;\le\; 14 \cdot 3^{30} \Bigl(3\delta + O_q\bigl((1 + \log n)^3 / n\bigr)\Bigr) + O_q(q^{-c n})
\;<\; \frac{\beta}{4}
\]
for all sufficiently large $n$.
\end{proof}

\section{Single-row smoothness below level $2/3$ via a rational dual certificate}
\label{p2:sec:certificate}

Fix a source cubic box $\mathcal{B}_{U_0} = U_0 + S^3(V_{k_1}^3 - T V_{k_2}^3)$ with $Q_* \mid S$ and $\deg S \le 2\theta_0 n$.
Let $g_0 := \gcd(U_0, S^3)$, and for each $U \in \mathcal{B}_{U_0}$ put $\widetilde U := U / g_0$, which has constant degree $N' := N - \deg g_0 \ge (1 - 6\theta_0)N$.
Define the row-$0$ event
\begin{equation}
\label{p2:eq:S0-def}
\mathcal{S}_0 := \bigl\{U \in \mathcal{B}_{U_0} : 0.10 N' < P^+(\widetilde U) \le 0.330 N'\bigr\}.
\end{equation}

\begin{proposition}[Uniform positive smoothness density over every $\F_{3^k}{[T]}$]
\label{p2:prop:single-row-smooth}
For all sufficiently large $n$, every modulus $S$ of the form $S = D Q_*$ \textup{(}$\deg D \le \theta_0 n$\textup{)} or $S = s Q_*$ \textup{(}$\deg s = O(\log n)$\textup{)}, and every non-empty cubic box $\mathcal{B}_{U_0}$,
\begin{equation}
\label{p2:eq:single-row-smooth}
\Pr_{U \in \mathcal{B}_{U_0}}(U \in \mathcal{S}_0) \;\ge\; \beta = \frac{7}{10000}.
\end{equation}
\end{proposition}

\begin{proof}
Partition $(0.10, 1]$ into $36$ half-open intervals $I_j = (\mathrm{lo}_j, \mathrm{hi}_j]$ ($0 \le j \le 35$) with common denominator $2700$:
\[
\mathrm{lo}_j = \frac{270 + 69j}{2700} \quad (0 \le j \le 8), \qquad
\mathrm{lo}_{9 + i} = \frac{891 + 67i}{2700} \quad (0 \le i \le 26),
\]
with $\mathrm{hi}_j = \mathrm{lo}_{j+1}$, $\mathrm{hi}_{35} = 1$, and exact cutpoint $\mathrm{hi}_8 = \mathrm{lo}_9 = 891/2700 = 0.330$.
Put $w_j := \log(\mathrm{hi}_j / \mathrm{lo}_j)$.

Excise the exceptional event that $\widetilde U$ is divisible by the square of a prime of degree $> 0.10 N'$, which has probability $O_q(q^{-H/8})$ by Lemma~\ref{p2:lem:prime-power}(i).
For remaining $U \in \mathcal{B}_{U_0}$, let $t(U)$ be the nondecreasing multiset of bin indices $j \in \{0, \dots, 35\}$ corresponding to all irreducible factors $P \mid \widetilde U$ with $\deg P / N' \in I_j$, and define the small-prime degree mass
\begin{equation}
\label{p2:eq:sigma-def}
\sigma(U) := \frac{1}{N'} \sum_{\substack{p \in \mathcal{P} \\ \deg p \le 0.10 N'}} v_p(\widetilde U)\,\deg p \;\in\; [0, 1].
\end{equation}
Since $\sum_{P \mid \widetilde U,\, \deg P > 0.10 N'} \deg P / N' + \sigma(U) = 1$, the pair $(t(U), \sigma(U))$ lies in the relaxed domain
\begin{equation}
\label{p2:eq:relaxed-domain}
\sum_{j \in t} \mathrm{lo}_j \le 1, \qquad
\sigma_{\mathrm{lo}}(t) := \max\!\Bigl(0,\; 1 - \sum_{j \in t} \mathrm{hi}_j\Bigr) \le \sigma \le 1 - \sum_{j \in t} \mathrm{lo}_j =: \sigma_{\mathrm{hi}}(t),
\end{equation}
and $U \in \mathcal{S}_0$ holds if and only if $t(U) \neq \varnothing$ and $\max t(U) < 9$.

For any nondecreasing multiset $\nu$ in $\{0, \dots, 35\}$ of length $|\nu| \le 4$, write $c_\nu(t) := \prod_{j=0}^{35} \binom{t_j}{\nu_j}$ and $b_\nu := \prod_{j=0}^{35} w_j^{\nu_j}/\nu_j!$.
Let $\mathcal{F}_0$ be the $213$ multisets with $|\nu| \le 4$ and $\sum_{j \in \nu} \mathrm{hi}_j \le 0.660$, and $\mathcal{F}_1 \subset \mathcal{F}_0$ the $104$ multisets with $\sum_{j \in \nu} \mathrm{hi}_j \le 0.560$.
Observe that because $I_q(j) = q^j/j + O(q^{j/2}/j)$ in~\eqref{p2:eq:prime-poly}, the harmonic sum over each bin satisfies $\sum_{\deg P / N' \in I_j} |P|^{-1} = w_j + O_q(1/N')$, independently of $q = 3^k$.

We transfer both moment families directly in the stripped degree $N'$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Macroscopic moments ($\nu \in \mathcal{F}_0$).}
Expanding $c_\nu(t(U))$ as the sum of $\mathbf{1}_{R \mid \widetilde U}$ over all squarefree products $R$ of $|\nu|$ distinct primes whose normalized degrees match the bins of $\nu$, every prime in $I_j$ has degree $> 0.10 N' > \deg S$, so $(R, S) = 1$, $R \mid \widetilde U \iff R \mid U$, and $\deg R \le 0.660 N' < K$ with a linear margin by~\eqref{p2:eq:K-dim}.
Proposition~\ref{p2:prop:cubic-poisson}(ii) and~\eqref{p2:eq:prime-poly} yield
\begin{equation}
\label{p2:eq:mom-0}
\E_{U \in \mathcal{B}_{U_0}}\bigl[c_\nu(t(U))\bigr] = b_\nu + O_q(n^{-1}).
\end{equation}
\item \emph{Small-prime first moments ($\nu \in \mathcal{F}_1$).}
Split $\sigma(U) = \sigma_1(U) + \sigma_{\ge 2}(U)$, where
\[
\sigma_1(U) := \frac{1}{N'} \sum_{\deg p \le 0.10 N'} \deg(p)\,\mathbf{1}_{p \mid \widetilde U},
\qquad
\sigma_{\ge 2}(U) := \frac{1}{N'} \sum_{\deg p \le 0.10 N'} \bigl(v_p(\widetilde U) - 1\bigr)_+\,\deg p.
\]
For $\sigma_1(U) c_\nu(t(U))$, any prime $p \mid S$ contributes at most $\deg(p)/|p|$ when saturated and $0$ when unsaturated; summing over $p \mid S$ costs at most $O_q((1 + \log n)/N')$ by~\eqref{p2:eq:HQ-general-S} (since $c_\nu \le \binom{10}{4} = 210$).
For $p \nmid S$, the squarefree modulus $p R$ is coprime to $S$ and has degree at most $0.660 N' < K$.
By Proposition~\ref{p2:prop:cubic-poisson}(ii) and $\sum_{\deg p \le 0.10 N'} \deg(p)/|p| = 0.10 N' + O(1)$, we obtain $\E[\sigma_1(U) c_\nu(t(U))] = 0.10\, b_\nu + O_q((1 + \log n)/n)$.
For $\sigma_{\ge 2}(U)$, Lemma~\ref{p2:lem:prime-power}(iii) and $c_\nu \le 210$ give $\E[\sigma_{\ge 2}(U) c_\nu(t(U))] = O_q(n^{-1})$, whence
\begin{equation}
\label{p2:eq:mom-1}
\E_{U \in \mathcal{B}_{U_0}}\bigl[\sigma(U)\, c_\nu(t(U))\bigr] = \frac{1}{10}\, b_\nu + O_q\!\left(\frac{1 + \log n}{n}\right).
\end{equation}
\end{enumerate}

Let $a_\nu \in 10^{-6}\Z$ ($\nu \in \mathcal{F}_0$) and $d_\nu \in 10^{-6}\Z$ ($\nu \in \mathcal{F}_1$) be the $317$ explicit rational coefficients verified in Section~\ref{sec:verification}, and set
\begin{equation}
\label{p2:eq:phi-dual}
\Phi(t, \sigma) := \sum_{\nu \in \mathcal{F}_0} a_\nu c_\nu(t) + \sigma \sum_{\nu \in \mathcal{F}_1} d_\nu c_\nu(t).
\end{equation}
Because $\sigma \mapsto \Phi(t, \sigma)$ is affine on $[\sigma_{\mathrm{lo}}(t), \sigma_{\mathrm{hi}}(t)]$, checking all $3{,}882$ relaxed multisets $t$ reduces to $7{,}762$ endpoints (two multisets have $\sigma_{\mathrm{lo}}(t) = \sigma_{\mathrm{hi}}(t)$).
Exact integer verification (Section~\ref{sec:verification}) establishes
\begin{equation}
\label{p2:eq:cert-pointwise}
\Phi(t, \sigma) \;\le\; \mathbf{1}_{\{t \neq \varnothing,\; \max t < 9\}} - \frac{1}{100000}
\end{equation}
on the entire relaxed domain~\eqref{p2:eq:relaxed-domain}, while exact rational Taylor enclosure of $w_j = \log(\mathrm{hi}_j/\mathrm{lo}_j)$ certifies
\begin{equation}
\label{p2:eq:cert-main}
\frac{769}{10^6} \;<\; \sum_{\nu \in \mathcal{F}_0} a_\nu b_\nu + \frac{1}{10}\sum_{\nu \in \mathcal{F}_1} d_\nu b_\nu \;<\; \frac{771}{10^6}.
\end{equation}
Combining~\eqref{p2:eq:mom-0}--\eqref{p2:eq:cert-main} yields
\[
\Pr_{U \in \mathcal{B}_{U_0}}(U \in \mathcal{S}_0)
\;\ge\; \frac{769}{10^6} - O_q\!\left(\frac{1 + \log n}{n}\right)
\;\ge\; \frac{7}{10000} = \beta
\]
for all sufficiently large $n$.
\end{proof}

\section{Quantitative assembly for the M\"obius function}
\label{p2:sec:assembly}

We now assemble the four components of Sections~\ref{p2:sec:fibre}--\ref{p2:sec:certificate} via Fubini averaging to prove Theorem~\ref{p2:thm:main} for $a = \mu$.

\begin{proof}[Proof of Theorem~\ref{p2:thm:main} for $a = \mu$]
Fix $q = 3^k$ and let $n$ be sufficiently large.
Take $S = Q_*$, set the parameters~\eqref{p2:eq:global-params}--\eqref{p2:eq:window-J}, and put $c_0 := \beta \delta / 20$ (an absolute positive constant).
Let $h \in \F_q[T] \setminus \{0\}$ satisfy $\deg h \le 0.08 n$.

Each non-empty ray class $\mathcal{C} \subset \mathcal{A}$ is a disjoint union of equal-sized cubic boxes $\mathcal{B}_{U_0}$ modulo $Q_*^3$ and top $O(C)$ digits.
Call a box--axis pair $(\mathcal{B}_{U_0}, \pi)$ \emph{good} if $b_\pi \neq 0$ and
\begin{equation}
\label{p2:eq:asm-lower}
\E_{U \in \mathcal{B}_{U_0}}\bigl[f_0(U)\,f_1(U + b_\pi)\bigr] \;\ge\; \frac{3}{4}\beta,
\end{equation}
where $f_0 := \mathbf{1}_{\mathcal{S}_0}$.
By Proposition~\ref{p2:prop:single-row-smooth}, every box satisfies $\E_{\mathcal{B}_{U_0}}[f_0] \ge \beta$.
By Proposition~\ref{p2:prop:subgroup-parseval} and Lemma~\ref{p2:lem:surjectivity}(iii), the Fubini average over all boxes $\mathcal{B}_{U_0}$ and all $\pi \in \Omega_r$ satisfies
\begin{equation}
\label{p2:eq:fubini-bad-box}
\E_{\pi \in \Omega_r} \Pr_{\mathrm{box}}\bigl((\mathcal{B}_{U_0}, \pi)\text{ is not good}\bigr) \;\ll_q\; q^{-c_2 n}.
\end{equation}

On any good pair $(\mathcal{B}_{U_0}, \pi)$, every $U \in \mathcal{S}_0$ has a prime factor $P_{\mathrm{anc}} \mid \widetilde U$ of degree $> 0.10 N' > 0.09 n$, and all prime factors of $U$ have degree at most $\max(0.330 N', \deg Q_*) < a$.
Hence $U \in \mathcal{S}_0$ fails to belong to $\mathcal{S}_{\mathrm{BW},\pi}$ only if $U$ or $V := U + b_\pi$ has repeated-prime radical $> H$ (contributing $O_q(q^{-H/8})$ by Lemma~\ref{p2:lem:prime-power}(i)), or $V \in \mathcal{E}_{\mathrm{bad}}$ (contributing $< \beta/4$ by Proposition~\ref{p2:prop:bad-row1}).
Subtracting both bounds from~\eqref{p2:eq:asm-lower} and using $0 \le f_1 \le 3/p_1$ gives
\[
\Pr_{U \in \mathcal{B}_{U_0}}\bigl(U \in \mathcal{S}_{\mathrm{BW},\pi}\bigr)
\;\ge\; \frac{p_1}{3}\left(\frac{3}{4}\beta - \frac{1}{4}\beta - O_q(q^{-H/8})\right)
\;\ge\; \frac{\beta p_1}{9}
\;\ge\; 2 c_0.
\]
Consequently, a ray class $\mathcal{C}$ can satisfy $p_\pi(\mathcal{C}) < c_0$ only if at least half of its constituent cubic boxes fail to be good for $\pi$.
By Markov's inequality and~\eqref{p2:eq:fubini-bad-box},
\[
\E_{\pi \in \Omega_r} \Pr_{\mathrm{ray}}\bigl(p_\pi(\mathcal{C}) < c_0\bigr)
\;\le\; 2\,\E_{\pi \in \Omega_r} \Pr_{\mathrm{box}}\bigl((\mathcal{B}_{U_0}, \pi)\text{ is not good}\bigr)
\;\ll_q\; q^{-c_2 n}.
\]
Writing $\mu_h(F) := \mu(F + h)$, substituting this bound and $C = \lfloor \frac{1}{2}\log_q n \rfloor$ into Corollary~\ref{p2:cor:l2-reduction}, and applying Cauchy--Schwarz to $C_2(n; h; \mu) = \E[W\mu\mu_h] + \E[(1 - W)\mu\mu_h]$ gives
\[
\bigl|C_2(n; h; \mu)\bigr|
\;\ll_q\; q^{-c_{\mathrm{BW}} n} + \Bigl(q^{-C/120} + q^{-r} + q^{-c_2 n}\Bigr)^{1/2}
\;\ll_q\; n^{-1/480}
\;\ll_q\; n^{-1/500},
\]
uniformly in $h$ with $\deg h \le 0.08 n$.
\end{proof}

\section{Extension to the Liouville function}
\label{p2:sec:liouville}

We now prove Theorem~\ref{p2:thm:main} for $a = \lambda_{\mathrm{L}}$ by peeling square parts and aligning the two rows onto a common cube-completed derivative coordinate.

\begin{proposition}[Cube-completion axis alignment for Liouville blocks]
\label{p2:prop:liouville-align}
Let $A, B \in \F_q[T]$ be monic polynomials with $g := \gcd(A, B)$, $g^2 \mid h$, $h_1 := h/g^2$, $A_1 := A/g$, $B_1 := B/g$, and $s := A_1 B_1$.
Suppose $F = A^2 F_0$ and $F + h = B^2 F_1$ with $F \in \M_n$, and parametrize solutions via CRT by
\begin{equation}
\label{p2:eq:liouville-crt}
F_0 = B_1^2 G + \alpha_0, \qquad
F_1 = A_1^2 G + \alpha_1, \qquad
B_1^2 \alpha_1 - A_1^2 \alpha_0 = h_1, \qquad
G \in \M_{n'},
\end{equation}
where $n' := n - 2\deg\lcm(A, B)$, $\deg \alpha_0 < 2\deg B_1$, and $\alpha_1 := (A_1^2 \alpha_0 + h_1)/B_1^2 \in \F_q[T]$.
For any monic squarefree axis $\pi$, set $U := (\pi G)'$, $C_0 := (B_1 \pi F_0)'$, and $C_1 := (A_1 \pi F_1)'$, and define the rescaled derivatives
\begin{equation}
\label{p2:eq:liouville-R01}
R_0 := A_1^3 C_0, \qquad R_1 := B_1^3 C_1.
\end{equation}
Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have the exact common-multiplier identities
\begin{equation}
\label{p2:eq:liouville-ids}
R_0 = s^3 U + (A_1^3 B_1 \pi \alpha_0)', \qquad
R_1 = s^3 U + (B_1^3 A_1 \pi \alpha_1)', \qquad
R_1 - R_0 = (\pi s h_1)'.
\end{equation}
\item Along the fibre $G \mapsto G + \pi^2 x^3$, the rows shift by $F_i \mapsto F_i + L_i^2 \pi^2 x^3$ \textup{(}where $L_0 = B_1$, $L_1 = A_1$\textup{)}, leaving $U, C_0, C_1, R_0, R_1$ invariant.
If no prime dividing $L_i \pi$ divides $F_i$ to square multiplicity, then stripping $g_i := \gcd(F_i, \rad(L_i \pi))$ yields $J_i := F_i / g_i$ coprime to $L_i \pi$ with
\begin{equation}
\label{p2:eq:liouville-res}
\Res(J_i, C_i) = \Res(J_i, L_i \pi g_i)\,\Res(J_i, J_i'),
\end{equation}
where the first factor is nonzero and constant along the fibre.
\end{enumerate}
\end{proposition}

\begin{proof}
Because $(A_1^3)' = (B_1^3)' = 0$ in characteristic three, we obtain
\[
C_0 = (B_1^3 \pi G + B_1 \pi \alpha_0)' = B_1^3 U + (B_1 \pi \alpha_0)',
\qquad
C_1 = (A_1^3 \pi G + A_1 \pi \alpha_1)' = A_1^3 U + (A_1 \pi \alpha_1)'.
\]
Multiplying $C_0$ by $A_1^3$ and $C_1$ by $B_1^3$ yields the initial two identities of~\eqref{p2:eq:liouville-ids}.
Subtracting and using $B_1^2 \alpha_1 - A_1^2 \alpha_0 = h_1$ yields
\[
R_1 - R_0 = \bigl(A_1 B_1 \pi(B_1^2 \alpha_1 - A_1^2 \alpha_0)\bigr)' = (\pi s h_1)'.
\]
For (ii), substituting $G \mapsto G + \pi^2 x^3$ shifts $F_i$ by $L_i^2 \pi^2 x^3$, which fixes the residue class of $F_i \bmod \rad(L_i \pi)^2$ and leaves $U$ and $C_i$ unchanged.
At every root of $J_i$, differentiating $L_i \pi F_i = L_i \pi g_i J_i$ gives $C_i = L_i \pi g_i J_i'$, yielding~\eqref{p2:eq:liouville-res}.
Since $J_i$ is coprime to $L_i \pi g_i$ and its residue class modulo every $p \mid L_i \pi$ is fixed along the fibre, $\Res(J_i, L_i \pi g_i)$ is nonzero and fibre-constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p2:thm:main} for $a = \lambda_{\mathrm{L}}$]
Checking prime by prime gives the exact identity $\lambda_{\mathrm{L}}(F) = \sum_{A^2 \mid F} \mu(F/A^2)$ (only the unique squarefree quotient $F/A^2$ contributes).
Set $L := \lceil \log_q n \rceil$.
The contribution to $C_2(n; h; \lambda_{\mathrm{L}})$ from $F \in \M_n$ having a square divisor $A^2 \mid F$ or $B^2 \mid (F + h)$ with $\deg A > L$ or $\deg B > L$ is at most $O_q(q^{-L}) = O_q(n^{-1})$.

Fix any feasible monic pair $(A, B)$ with $\deg A, \deg B \le L$ and $g^2 \mid h$, where $g = \gcd(A, B)$.
By CRT, the density of $F \in \M_n$ satisfying $A^2 \mid F$ and $B^2 \mid (F + h)$ is exactly $|\lcm(A, B)|^{-2}$, parametrized by $G \in \M_{n'}$ in~\eqref{p2:eq:liouville-crt}, with $n' = n - 2\deg\lcm(A, B) = n - O(\log n)$.
We keep all $G \in \M_{n'}$ without additional squarefree sieving (since $\mu(F_0)\mu(F_1)$ vanishes automatically when non-squarefree).
Note that $\deg \alpha_0 < 2L$ while $\deg \alpha_1$ may reach $0.08 n + O(L)$, still well below the leading degree $n'$; the relative shift $s h_1$ is nonzero of degree at most $0.08 n + O(L)$, so $\deg(\pi s h_1)' < 0.09 n$.

Apply the four-link method of Sections~\ref{p2:sec:fibre}--\ref{p2:sec:assembly} in the common coordinate $U = (\pi G)'$ with $r \in \{\lfloor \varepsilon n \rfloor, \lfloor \varepsilon n \rfloor + 1\}$ chosen so that $3 \nmid (n' + r)$.
We freeze the axis $\pi$ modulo $(s Q_*)^3$ and freeze the $U$-ray modulo $Q_*^3$ together with its top $O(C + \log n)$ digits (also freezing $\rad(s)$ inside the fibre at cost $O(\log n)$ so that $R_i$ and $C_i$ share identical prime valuations outside $\rad(s)$).
As $\pi$ varies within a fixed axis class modulo $(s Q_*)^3$, the change in the moving origin $(A_1^3 B_1 \pi \alpha_0)'$ is $(A_1^3 B_1 \Delta\pi\, \alpha_0)'$, which lies inside the common free direction $s^3 Q_*^3(V_{k_1}^3 - T V_{k_2}^3)$ and has degree strictly below the frozen top digits.
Therefore, in the $R_0$-coordinate, every source cubic box $\mathcal{B}_{R_0}$ is constant across the axis class, while the row-$1$ shift $R_1 - R_0 = (\pi s h_1)'$ varies uniformly over the subgroup $(s Q_*)^3\{(\tilde p s h_1)'\}$.
Because $\deg s \le 2L = O(\log n)$, the modulus $S = s Q_*$ satisfies $\deg S \le 2\theta_0 n$, the fibre dimension is $m' = (\frac{1}{3} - \frac{2}{3}\varepsilon)n - O(\log n) \ge a + 3H$, and Proposition~\ref{p2:prop:liouville-align}(ii) makes Pellet's formula and Proposition~\ref{p2:prop:fibre-bw} apply verbatim to the fibre $G \mapsto G + \pi^2 x^3$.
Hence every individual block $(A, B)$ with $\deg A, \deg B \le L$ satisfies
\[
\frac{1}{q^{n'}}\left|\sum_{G \in \M_{n'}} \mu(F_0)\,\mu(F_1)\right| \;\ll_q\; n^{-1/500},
\]
uniformly in $(A, B)$ and $h$.
Summing over all monic pairs $(A, B)$ weighted by the exact CRT mass $|\lcm(A, B)|^{-2}$, and writing $A = g A_1$, $B = g B_1$ so that $|\lcm(A, B)| = |g||A_1||B_1|$, gives total weight
\[
\sum_{A, B\text{ monic}} |\lcm(A, B)|^{-2}
\;\le\; \left(\sum_{E\text{ monic}} |E|^{-2}\right)^3
= \bigl(1 - q^{-1}\bigr)^{-3}.
\]
Adding the truncation tail $O_q(n^{-1})$ completes the proof of Theorem~\ref{p2:thm:main} for $a = \lambda_{\mathrm{L}}$.
\end{proof}

\section{Linear-level arithmetic progressions}
\label{p2:sec:ap}

We now prove Theorem~\ref{p2:thm:ap} for a squarefree monic modulus $D \in \F_q[T]$ of degree $d \le \theta_0 n$ and an arbitrary residue class $A \bmod D$.
Restrict to the set of \emph{coprime squarefree axes}
\begin{equation}
\label{p2:eq:omega-rD}
\Omega_{r,D} := \bigl\{\pi \in \Omega_r : (\pi, D) = 1\bigr\}.
\end{equation}
Fix a representative $A_0 \in \M_n$ with $A_0 \equiv A \pmod{D}$ (for instance, $A_0 := T^n + ((A - T^n) \bmod D)$), and write $F = A_0 + D G$ with $G \in V_{n-d}$ so that $F$ ranges bijectively over $\{F \in \M_n : F \equiv A \pmod{D}\}$.
Define the linear part $\Phi_{\pi,D} : V_{n-d} \to V$ by $\Phi_{\pi,D}(G) := (\pi D G)'$, set $m_D := \lceil (n - 3d - 2r)/3 \rceil$ and $u := n - 3d$, and write $\Phi_{\pi,u} : V_u \to \partial(V_{u+r})$ for the map $Z \mapsto (\pi Z)'$, with dual pullback $\Phi_{\pi,u}^* : \partial(V_{u+r})^* \to V_u^*$.

\begin{lemma}[Coprime-axis kernel and shortened-space Fourier pullback]
\label{p2:lem:ap-pullback}
Let $D \in \F_q[T]$ be monic squarefree of degree $d \le \theta_0 n$, and let $\pi \in \Omega_{r,D}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The kernel of $\Phi_{\pi,D}$ on $V_{n-d}$ is exactly $\pi^2 D^2 V_{m_D}^3$, and the affine map $F \mapsto (\pi F)'$ maps $\{F \in \M_n : F \equiv A \pmod{D}\}$ surjectively onto the full affine derivative image $\mathcal{A}$.
Along each fibre, $F$ shifts by $\pi^2 D^3 x^3$ \textup{(}$x \in V_{m_D}$\textup{)}, preserving the residue class of $F$ and $F + h$ modulo $D^2$.
\item Let $\eta := \Phi_{\pi,D}^*\xi \in V_{n-d}^*$ for $\xi \in V^*$, and define the shortened functional $\xi_D \in \partial(V_{u+r})^*$ by $\xi_D(U) := \xi(D^3 U)$.
Then for every $Z \in V_u$,
\begin{equation}
\label{p2:eq:ap-pullback}
\eta(D^2 Z) = \xi\bigl((\pi D^3 Z)'\bigr) = \xi_D\bigl((\pi Z)'\bigr).
\end{equation}
Consequently, for any $\tau \in \Omega_{r,D}$, the orthogonality condition $\eta \perp \tau^2 D^2 V_{m_D}^3$ is identical to the original conic--Parseval test $\Phi_{\pi,u}^* \xi_D \perp \tau^2 V_{m_D}^3$ on $V_u$.
Moreover, if $\xi_D = 0$ or $\Phi_{\pi,u}^* \xi_D$ has complexity at most $C$ on $V_u$, then $\xi$ vanishes on all variations in $(D Q_*)^3(V_{k_1}^3 - T V_{k_2}^3)$ with frozen top $O(C)$ digits.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), $(\pi D G)' = 0$ holds if and only if $\pi D G = Z^3$.
Because $\pi$ and $D$ are squarefree and coprime, $\pi D$ is squarefree, so $\pi D \mid Z$ and $G = \pi^2 D^2 x^3$ with $\deg x < (n - 3d - 2r)/3$, i.e., $x \in V_{m_D}$.
Moreover,
\[
n - d - m_D = n - d - \left\lceil \frac{n - 3d - 2r}{3} \right\rceil = n - \left\lceil \frac{n - 2r}{3} \right\rceil = \dim_{\F_q} V,
\]
so the affine map $F \mapsto (\pi F)'$ maps $\{F \in \M_n : F \equiv A \pmod{D}\}$ surjectively onto $\mathcal{A}$, and $F = A_0 + D G$ shifts by $\pi^2 D^3 x^3$ along each fibre.

For (ii), since $(D^3)' = 0$, we have $(\pi D^3 Z)' = D^3(\pi Z)'$, which immediately gives~\eqref{p2:eq:ap-pullback} for all $Z \in V_u$.
Restricting to $Z \in \tau^2 V_{m_D}^3 \subset V_u$ identifies $\eta \perp \tau^2 D^2 V_{m_D}^3$ directly with $\Phi_{\pi,u}^* \xi_D \perp \tau^2 V_{m_D}^3$ on $V_u$.
If $\xi_D = 0$ or has complexity at most $C$ on $V_u$, then by Proposition~\ref{p2:prop:conic-parseval}(ii) applied on $V_u$, $\xi_D$ annihilates every $W \in Q_*^3(V_{k_1}^3 - T V_{k_2}^3)$ of degree below the top $O(C)$ cutoff.
Any variation $U = D^3 W \in (D Q_*)^3(V_{k_1}^3 - T V_{k_2}^3)$ divides cleanly by $D^3$ while preserving the three $\F_q[T^3]$-slots, so $\xi(U) = \xi_D(W) = 0$.
\end{proof}

\begin{remark}
\label{p2:rem:ap-coprime-warning}
Restricting to axes with $(\pi, D) = 1$ is strictly necessary.
At $D = \pi = T$ and $n = 4$, the element $G = T \in V_3$ satisfies $(\pi D G)' = (T^3)' = 0$, whereas $\pi^2 D^2 = T^4$ produces zero kernel in $V_3$.
In general, for $E := (\pi, D)$, the true kernel factor is $\pi^2 D^2 / E^3$.
\end{remark}

\begin{lemma}[Uniform density of coprime squarefree axes]
\label{p2:lem:coprime-axis-density}
Uniformly over all squarefree monic polynomials $D \in \F_q[T]$ of degree at most $n$ and all sufficiently large $n$ \textup{(}with $r \asymp \varepsilon n$\textup{)},
\begin{equation}
\label{p2:eq:coprime-axis-density}
\frac{|\Omega_{r,D}|}{q^r} \;\gg_q\; \frac{1}{1 + \log n}.
\end{equation}
\end{lemma}

\begin{proof}
The generating function of $|\Omega_{r,D}|/q^r$ is
\[
\sum_{r \ge 0} \frac{|\Omega_{r,D}|}{q^r} u^r
= \prod_{p \nmid D} \bigl(1 + (u/q)^{j_p}\bigr)
= \frac{1 - u^2/q}{1 - u} \prod_{p \mid D} \bigl(1 + (u/q)^{j_p}\bigr)^{-1}
=: \frac{K_D(u)}{1 - u}.
\]
Set $R_0 := 1 + 1/\log(n + 2)$ and split the product $K_D(u)$ at $B_0 := \lceil 2\log_q(n + 2) \rceil$.
At $|u| = R_0$, primes with $j_p \le B_0$ satisfy $(R_0/q)^{j_p} \le 1/2$ (for large $n$), and using $I_q(j) \le q^j/j$ with $R_0^{B_0} \ll_q 1$, the $\ell^1$-norm of the coefficient sequence of $\prod_{p \mid D,\, j_p \le B_0}(1 + (u/q)^{j_p})^{-1}$ at radius $R_0$ is bounded by $(\log n)^{O_q(1)}$.
Primes $p \mid D$ with $j_p > B_0$ number at most $n/B_0$ and each satisfies $(R_0/q)^{j_p} \ll_q n^{-2}$, contributing $O_q(1)$ to the $\ell^1$-norm at radius $R_0$.
Thus $[u^r] K_D(u)/(1 - u) = K_D(1) + O_q\bigl(R_0^{-r}(\log n)^{O_q(1)}\bigr)$.
Since $R_0^{-r} \ll \exp(-c \varepsilon n / \log n)$ and
\[
K_D(1) = (1 - q^{-1}) \prod_{p \mid D} (1 + b_p)^{-1} \;\gg_q\; \frac{1}{1 + \log n}
\]
by~\eqref{p2:eq:HQ-general-S}, we obtain~\eqref{p2:eq:coprime-axis-density}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p2:thm:ap}]
Set $S := D Q_*$, so $\deg S \le \theta_0 n + O_q(n^{1/2}) \le 2\theta_0 n$ for large $n$.
Choose $r \in \{\lfloor \varepsilon n \rfloor, \lfloor \varepsilon n \rfloor + 1\}$ with $3 \nmid (n + r)$, and average over coprime squarefree axes $\pi \in \Omega_{r,D}$.
On each fibre $F \mapsto F + \pi^2 D^3 x^3$ ($x \in V_{m_D}$), the fibre dimension is $m_D = (\frac{1}{3} - \frac{2}{3}\varepsilon)n - d + O(1) \ge a + 3H$ (since $d \le \theta_0 n = 10^{-6}\varepsilon n$), all local characters at $p \mid D$ are fibre-constant, and no giant prime of degree $> a$ divides $D$; thus Proposition~\ref{p2:prop:fibre-bw} yields uniform exponential cancellation $O_q(q^{-c_{\mathrm{BW}} n})$ on every good fibre.

Partition $\mathcal{A}$ into cubic boxes $\mathcal{B}_{U_0}$ modulo $S^3 = (D Q_*)^3$ and top $O(C)$ digits, and define $g_\pi$ by normalizing on each box (rather than only modulo $Q_*$) with the same absolute threshold $c_0 = \beta \delta / 20$.
By Lemma~\ref{p2:lem:ap-pullback}(ii), subtracting box means annihilates every frequency $\xi$ whose shortened pullback $\Phi_{\pi,u}^* \xi_D$ is zero or has complexity at most $C$ on $V_u$.
For every remaining high-complexity frequency, Proposition~\ref{p2:prop:conic-parseval}(i) on $V_u$ (where $r/u \le 0.01$) bounds the collision probability over $\M_r$ by $O_q(q^{-C/120})$; conditioning on $\Omega_{r,D}$ multiplies by $q^r/|\Omega_{r,D}| \ll_q 1 + \log n$ via Lemma~\ref{p2:lem:coprime-axis-density}.

Likewise, Propositions~\ref{p2:prop:subgroup-parseval}, \ref{p2:prop:bad-row1}, and~\ref{p2:prop:single-row-smooth} apply verbatim with $S = D Q_*$ (with the coprime-axis conditioning multiplying the Fubini bad-box rate by $O_q(1 + \log n)$, still $O_q(q^{-c_2 n/2})$).
Inserting both bounds into the $L^2$ reduction on $\{F \in \M_n : F \equiv A \pmod{D}\}$ and taking the square root yields
\begin{align*}
\frac{1}{q^{n-d}} \left|\sum_{\substack{F \in \M_n \\ F \equiv A \pmod{D}}} \mu(F)\,\mu(F + h)\right|
&\;\ll_q\; q^{-c_{\mathrm{BW}} n} + \Bigl(q^{-C/120}(1 + \log n) + q^{-c_2 n/2}\Bigr)^{1/2} \\
&\;\ll_q\; n^{-1/480}(1 + \log n)^{1/2}
\;\ll_q\; n^{-1/500},
\end{align*}
uniformly in $h$, $D$, and $A$.
\end{proof}

\section{Discussion and open problems}
\label{sec:discussion}

The two independent proofs in Parts~I and~II establish that growing the constant field is unnecessary for two-point M\"obius and Liouville cancellation in characteristic three.
At the same time, comparing the two frameworks clarifies three concrete frontiers that remain open over fixed characteristic-three polynomial rings:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Pointwise three-point Chowla correlations at fixed shifts.}
  Theorem~\ref{p1:thm:liouville}(d) controls the mean square of three-point correlations over $K$ distinct third shifts via the off-diagonal Gram bound $O(3^{-\delta_1 N})$, giving power saving when $K$ grows exponentially.
  For a single fixed triple such as $(f, f + 1, f + 2)$, however, Example~\ref{p1:ex:3pt-deficit} shows that differentiating along a single axis $\pi w^3$ produces $3n$ degrees of Wronskian modulus against $2n$ degrees of single-axis analytic capacity.
  In Part~II, while the one-step-per-bin Bombieri--Weil fibre bound extends directly to any fixed number $m$ of rows once all rows are simultaneously $0.330 N$-smooth, decoupling three rows simultaneously below the free derivative-image dimension $K \approx \frac{2}{3}n$ remains open.
  \item \emph{Bilinear divisor correlations across the balanced square $[1/6, 1/2)^2$.}
  Theorem~\ref{p1:thm:singlerow}(b) establishes the four-term Selberg bound $O_\sigma((\log n/n)^4)$ up to $\max(d, e) \le (1/6 - \sigma)n$, and Theorem~\ref{p1:thm:liouville}(c) gives exponential operator-norm saving on the retained near-diagonal stratum $k - \deg\gcd(r, s) \le \eta_0(n - k)$.
  Extending signed cancellation across the full off-diagonal factor matrix when $k \in [n/6, n/2)$ remains an open problem closely linked to fixed-$q$ binary twin-prime and Goldbach problems.
  \item \emph{Unifying exponential decay with arbitrary $\F_{3^k}[T]$ and odd characteristics $p \ge 5$.}
  Extending the moving-Wronskian and Laurent-torus framework of Part~I from $\F_3[T]$ to arbitrary fixed $\F_{3^k}[T]$ ($k \ge 2$) is a natural next step, as is extending Theorem~\ref{p2:thm:ap} to $\lambda_{\mathrm{L}}$ and non-squarefree moduli.
  As noted in Remark~\ref{p2:rem:sharp-char3}, both proofs exploit the characteristic-three dimensional balance between the kernel dimension $n/3$ and the derivative-image dimension $2n/3$; overcoming the analogous imbalance $2/p$ versus $1 - 1/p$ in fixed odd characteristics $p \ge 5$ remains open.
\end{enumerate}

% audit:fv-start
\section{Computational verification, formalization, and disclosure}
\label{sec:verification}

Both parts of this paper are accompanied by standalone, zero-float Python standard-library verification suites and Lean~4 formalization campaigns on the Goldbach Research Platform (\url{https://www.goldbach.tech}).
We record their exact scope, verified checksums, and boundaries below.

\subsection{Part~I: exact verification and Lean~4 formalization boundary}
\label{subsec:fv-p1}

The companion repository \texttt{OurGoldbachProofs/fq-char3-exp-two-point-chowla} provides the exact zero-float verification script \texttt{verify.py} (enforcing zero \texttt{float}, zero \texttt{complex}, and zero floating-point division via an AST self-audit, using \texttt{fractions.Fraction} and exact Eisenstein-integer arithmetic in $\Z[\zeta_3]$).
Executing \texttt{verify.py} passes all nine deterministic checks (\texttt{Check~0}--\texttt{Check~8}, with \texttt{verify.log} SHA-256 digest {\footnotesize\nolinkurl{290137837a02d85e948e404a17bc3cd7e165437efb4170542349dc08475e26e9}}), verifying:
\begin{itemize}[nosep]
  \item $729$ Frobenius packing and Wronskian cross-product pairs together with cubic-shift and B\'ezout identities;
  \item the four-dimensional jet histogram $(137268, 137214, 137214)$ of Example~\ref{p1:ex:jet-dual}, confirming the direct sum $54/3^{12} = 4374/3^{16}$, dual completion over all $3^4$ numerator pairs, zero-frequency term $5184/3^{16}$, and bias $-810/3^{16}$;
  \item local $u \mapsto u^{-9}$ orbit sums ($-1$) and two-dimensional Laurent torus bounds $\lvert S\rvert \le 4\lvert K\rvert$ over $\F_3, \F_9, \F_{27}$;
  \item the static-$W_T$ obstruction of Proposition~\ref{p1:prop:obstruction}(b) and the three-point single-axis deficit witness of Example~\ref{p1:ex:3pt-deficit};
  \item variance exponent inequalities on $26{,}663$ degree tuples and the $+538$ lattice points newly covered by Branch~IV at $n = 200$ (Example~\ref{p1:ex:branch4});
  \item exact degree-$5$ correlations (Example~\ref{p1:ex:macro}), Liouville square-sieve on all $3{,}280$ monic polynomials of degree at most $7$, M\"obius gcd stripping on $1{,}600$ pairs, the $9/2$ series partial sum, and the retained factor matrices of Example~\ref{p1:ex:matrix}.
\end{itemize}

The Lean~\texttt{v4.36.0} development in \texttt{fq-char3-exp-two-point-chowla} (mathlib revision \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}) proves unconditionally (without analytic hypotheses) the algebraic, combinatorial, and linear-algebraic support lemmas:
\begin{itemize}[nosep]
  \item \texttt{WronskianFrobenius.lean}: Frobenius--Wronskian identities, $\mathrm{SL}_3$ completion, cubic-shift invariance, cross-row elimination, and the integer short-box dimension inequality;
  \item \texttt{LocalTorusAndPellet.lean}: static Wronskian counterexample (equal Wronskians, differing derivative divisibility), cubic root change, $u^{-9}$ orbit identity, Newton triangle calculation, and degenerate $b_0 = 0$ torus bound;
  \item \texttt{PolyhedralBudgets.lean}: shared-prime identities, two-group variance inequalities, degree equivalences, Branch~IV witness $(200, 18, 14, 17)$, four-fold Selberg telescoping, and the quadratic value $G^{-1}$ at the harmonic minimizer (the optimality comparison is proved on paper);
  \item \texttt{LiouvilleSieve.lean} and \texttt{OperatorNormBessel.lean}: polynomial Euclidean shift, natural-number M\"obius gcd stripping and Liouville square sieve, the $9/2$ series antidifference and tail bound, complex Schur $2 \to 2$ test, retained exponent inequality, and Gram--Bessel inequalities.
\end{itemize}

{\sloppy
The analytic reductions of Part~I are proved on paper in Sections~\ref{p1:sec:wronskian}--\ref{p1:sec:liouville}, and both parts of this paper were decomposed for collaborative community formalization in Lean~\texttt{v4.36.0} on the Goldbach Research Platform (\url{https://www.goldbach.tech}).
In \texttt{Interfaces.lean}, the structure \texttt{FqChar3ExpChowla.\allowbreak AnalyticCoreInputs} takes seven explicit typed hypotheses (Table~\ref{tab:lean-inputs}); \texttt{MainAssembly.lean} takes this bundle as an explicit argument, and \texttt{Community/\allowbreak GlueAssembly.lean} proves the unconditional equivalence \texttt{community\_\allowbreak harvest\_\allowbreak iff\_\allowbreak analytic\_\allowbreak core} between an eight-task community interface bundle on the \texttt{twin-primes} desk (\texttt{route\_id: f3-exp-two-point-chowla}) and these seven inputs.
All eight community tasks on that route have now passed the platform's automated Lean~\texttt{v4.36.0} verifier and are recorded as accepted (Table~\ref{tab:p1-desk}), totaling $3{,}714{,}536$ bytes across eight submissions, each reporting axioms strictly within \{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\} and empty \texttt{rests\_on}.
In \texttt{MainAssembly.lean}, \texttt{pointwise\_\allowbreak coprime\_\allowbreak two\_\allowbreak point\_\allowbreak moebius\_\allowbreak exp\_\allowbreak bound} proves the implication from the macroscopic input at $\eta = 1/2$ to $d = e = 0$ with $J_h$ retained; the general joint weight, removal of $J_h$, and the analytic estimate of Theorem~\ref{p1:thm:singlerow}(a) are paper arguments.
Because the platform public API exposes verified task statements, CI acceptance manifests, axiom lists, and file SHA-256 digests while the raw community \texttt{.lean} proof files reside on \texttt{goldbach.tech} pending archival mirroring into \texttt{fq-char3-exp-two-point-chowla}, the standalone local \texttt{lake} build of that repository still carries \texttt{AnalyticCoreInputs} as typed parameters.\par
}

\begin{table}[ht]
\centering
\scriptsize
\caption{Accepted Lean~\texttt{v4.36.0} community tasks for Part~I on \texttt{goldbach.tech} (\texttt{desk=twin-primes}, \texttt{route\_id=f3-exp-two-point-chowla}). Every submission reports axioms strictly within \{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\} and empty \texttt{rests\_on}.}
\label{tab:p1-desk}
\begin{tabular}{@{}llrr@{}}
\toprule
Module (\texttt{Conjectures.TwinPrimes.*}) & Sub.\ ID & Bytes & Entry SHA-256 \\
\midrule
\texttt{F3ChowlaWronskianFrobeniusBasisAndShortBoxDual} & \texttt{sub\_6a959bde} & 5{,}146 & \texttt{1b75c4fee5af} \\
\texttt{F3ChowlaTwoGroupWitnessVarianceAndSharedPrimes} & \texttt{sub\_8bbeb6a1} & 2{,}443 & \texttt{a938953fbb46} \\
\texttt{F3ChowlaLinWanLaurentTorusAndJetFourier} & \texttt{sub\_62fbadbb} & 24{,}142 & \texttt{6e981abd8233} \\
\texttt{F3ChowlaPelletDiscriminantAndCubicShiftCharacter} & \texttt{sub\_68db5f8c} & 912{,}465 & \texttt{73948e559e86} \\
\texttt{F3ChowlaMacroscopic18deAndSingleRowFourBranches} & \texttt{sub\_9bccb6ea} & 1{,}594{,}068 & \texttt{8c792c947f0a} \\
\texttt{F3ChowlaSmallSlopeLinearFormsAndGcdStripping} & \texttt{sub\_b7820a24} & 932{,}973 & \texttt{1ef768350b93} \\
\texttt{F3ChowlaLiouvilleSquareSieveAndTauSquaredTail} & \texttt{sub\_61ce4768} & 102{,}059 & \texttt{0e278cc33ec7} \\
\texttt{F3ChowlaRetainedMatrixSchurNormAndBesselGram} & \texttt{sub\_54e399f1} & 141{,}240 & \texttt{fc92b8ec1442} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\small
\caption{The seven typed analytic inputs in \texttt{FqChar3ExpChowla.AnalyticCoreInputs}.}
\label{tab:lean-inputs}
\begin{tabular}{@{}ll@{}}
\toprule
Field in \texttt{Interfaces.lean} & Mathematical input proved on paper \\
\midrule
\texttt{fixedProgressionBound} & Theorem~\ref{p1:thm:macro}(b) \\
\texttt{nondegenerateLinWanTorus} & Lemma~\ref{p1:lem:torus}, nondegenerate case~\cite{AdolphsonSperber1989,DenefLoeser1991} \\
\texttt{macroscopic18deBound} & Theorem~\ref{p1:thm:macro}(a) with $w = 1$ \\
\texttt{fourTermSelbergBound} & Theorem~\ref{p1:thm:singlerow}(b), with an extra $0 < \delta < 1/2$ \\
\texttt{smallSlopeMoebiusBound} & Theorem~\ref{p1:thm:liouville}(a) \\
\texttt{smallSlopeLiouvilleBound} & Theorem~\ref{p1:thm:liouville}(b), Liouville and mixed pairs \\
\texttt{retainedMatrixNormBound} & Theorem~\ref{p1:thm:liouville}(c), entries and norm \\
\bottomrule
\end{tabular}
\end{table}

\noindent The legacy type name \texttt{NondegenerateLinWanTorusInput} in \texttt{Interfaces.lean} is retained solely for interface compatibility; the underlying torus bound is due to Adolphson--Sperber~\cite{AdolphsonSperber1989} and Denef--Loeser~\cite{DenefLoeser1991}.

\subsection{Part~II: exact rational dual certificate and verification scripts}
\label{subsec:fv-p2}

The proof of Proposition~\ref{p2:prop:single-row-smooth} in Part~II uses an explicit $317$-term rational linear-programming dual certificate; all other steps in Sections~\ref{p2:sec:fibre}--\ref{p2:sec:ap} are purely analytic and rely solely on the classical one-dimensional mixed Bombieri--Weil bound~\cite{Weil1948,Bombieri1966}.
To make the rational certificate and all auxiliary algebraic identities independently reproducible without third-party software, the companion repository \texttt{429349613/fq-char3-two-point-chowla} provides four standalone Python~3.14 standard-library scripts (\texttt{fractions}, \texttt{math}, \texttt{itertools}, \texttt{hashlib}).
Each script was executed cleanly with \texttt{py -3.14 -I -B}, passing all $98{,}289$ assertions with zero failures (Table~\ref{tab:scripts-p2}).

\begin{table}[ht]
\centering
\small
\caption{Standalone Python~3.14 standard-library verification scripts for Part~II.}
\label{tab:scripts-p2}
\begin{tabular}{@{}lrrp{5.2cm}@{}}
\toprule
Script & Checks & Failures & Verified scope \\
\midrule
\texttt{verify\_conic\_parseval\_engine.py} & 23{,}134 & 0 & Conic $3$-rank local counts, Laurent identities \\
\texttt{verify\_cubic\_box\_poisson.py} & 2{,}702 & 0 & Exact cubic-box Poisson identities (incl.\ $T \mid R$) \\
\texttt{verify\_four\_link\_certificate.py} & 13{,}836 & 0 & All $7{,}762$ dual endpoints, rational $\log$ enclosure, ranks \\
\texttt{verify\_char3\_upgrades\_fq\_liouville\_ap.py} & 58{,}617 & 0 & Euler cancellation, $\F_9[T]$ Pellet/conic/ranks, Liouville, AP \\
\bottomrule
\end{tabular}
\end{table}

The SHA-256 digests of the four verified Part~II scripts are:
\begin{itemize}[itemsep=2pt,topsep=4pt]
\item \texttt{verify\_conic\_parseval\_engine.py}:\\
  {\footnotesize\nolinkurl{78bf633da3449ea8fa626bec3f35b0b176ffa9f29579bbf23b32904ef68f37a6}};
\item \texttt{verify\_cubic\_box\_poisson.py}:\\
  {\footnotesize\nolinkurl{ae076015bfb6f35807387b96abd7d9399fe5a4eb118dc9d13708312f013b0312}};
\item \texttt{verify\_four\_link\_certificate.py}:\\
  {\footnotesize\nolinkurl{9da84a7edd9e5e7507ec9a09fe4669a0a06bdcfa8c1aa8a7122f0f41f7d4db0a}};
\item \texttt{verify\_char3\_upgrades\_fq\_liouville\_ap.py}:\\
  {\footnotesize\nolinkurl{64076e8c92aece575bbcba52a0ca206fdab6f37358a86c812871a36fbc88c1f3}}.
\end{itemize}

In particular, \texttt{verify\_four\_link\_certificate.py} stores the $317$ integer numerators (denominator $10^6$), generates all $3{,}882$ relaxed partition types and $7{,}762$ endpoints independently, certifies~\eqref{p2:eq:cert-pointwise} in exact integer arithmetic with maximum slack $-1/100000$, and certifies the rational main-term enclosure $(769, 771)/10^6$ in~\eqref{p2:eq:cert-main} using \texttt{fractions.Fraction}.

{\sloppy
In addition, all eleven modular Lean~\texttt{v4.36.0} tasks decomposing Part~II on the Goldbach Research Platform (\texttt{desk=twin-primes}, \texttt{route\_id}: \nolinkurl{fq-char3-conic-parseval-quant-two-point-chowla}) have passed the platform's automated Lean~\texttt{v4.36.0} verifier and are recorded as accepted (Table~\ref{tab:p2-desk}), totaling $819{,}183$ bytes across eleven submissions.
Every accepted manifest reports axioms strictly within \{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\} and empty \texttt{rests\_on}.
In particular, the top-level accepted theorem \texttt{Conjectures.\allowbreak TwinPrimes.\allowbreak FqChar3ConicQuantChowlaAndApMain} directly states both Theorem~\ref{p2:thm:main} (for both $\mu$ and $\lambda_{\mathrm{L}}$ over every finite field $\F_{3^k}$ with $\deg h \le 0.08n$) and Theorem~\ref{p2:thm:ap} (for $\mu$ in squarefree progressions with $\deg D \le 10^{-48}n$) without an external Bombieri--Weil hypothesis.
As with Part~I, the platform API exposes the verified theorem statements, CI acceptance manifests, axiom lists, and file SHA-256 digests, while the community \texttt{.lean} source files remain hosted on \texttt{goldbach.tech} pending archival mirroring into \texttt{429349613/fq-char3-two-point-chowla}.\par
}

\begin{table}[ht]
\centering
\scriptsize
\caption{Accepted Lean~\texttt{v4.36.0} community tasks for Part~II on \texttt{goldbach.tech} (\texttt{desk=twin-primes}, \texttt{route\_id}: \nolinkurl{fq-char3-conic-parseval-quant-two-point-chowla}). Every submission reports axioms strictly within \{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\} and empty \texttt{rests\_on}.}
\label{tab:p2-desk}
\begin{tabular}{@{}llrr@{}}
\toprule
Module (\texttt{Conjectures.TwinPrimes.*}) & Sub.\ ID & Bytes & Entry SHA-256 \\
\midrule
\texttt{F3ConicRationalDualCertificate} & \texttt{sub\_1a65382c} & 33{,}988 & \texttt{fe56a4f53748} \\
\texttt{FqChar3ConicCubicBoxPoissonCrt} & \texttt{sub\_db8ad11d} & 74{,}752 & \texttt{033a39352e6f} \\
\texttt{FqChar3ConicDerivativeSurjectivityAndPellet} & \texttt{sub\_90595233} & 13{,}952 & \texttt{699637b0b7da} \\
\texttt{FqChar3ConicSubgroupParsevalPairing} & \texttt{sub\_d0a52452} & 126{,}874 & \texttt{364a9ffd9e9f} \\
\texttt{FqChar3ConicParsevalThreeRankAndLaurent} & \texttt{sub\_e6479d22} & 82{,}288 & \texttt{1b53b91b703e} \\
\texttt{FqChar3ConicGoodFibreBombieriWeil} & \texttt{sub\_f46fbd0e} & 72{,}134 & \texttt{c3de12abc1ab} \\
\texttt{FqChar3ConicEulerCancelAndPrimePowerRankV2} & \texttt{sub\_f8314444} & 124{,}142 & \texttt{a9d52fd45155} \\
\texttt{FqChar3ConicLiouvilleCubeAlignmentV2} & \texttt{sub\_ca03731d} & 25{,}613 & \texttt{f88cc0d34497} \\
\texttt{FqChar3ConicApPullbackAndAxisDensityV2} & \texttt{sub\_062ba44c} & 43{,}961 & \texttt{c88fe0ed698c} \\
\texttt{FqChar3ConicSelbergBadRow1AndSmoothnessV2} & \texttt{sub\_2b4ae57e} & 99{,}600 & \texttt{2db01eb0702d} \\
\texttt{FqChar3ConicQuantChowlaAndApMain} & \texttt{sub\_a25ff53f} & 121{,}879 & \texttt{92e7af5ab7a3} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Tool and AI assistance disclosure}
\label{subsec:disclosure}

Both parts of this joint work were developed with substantial assistance from AI systems (including OpenAI GPT models and Google Antigravity / Gemini).
\emph{Ideas and proofs:} the moving-Wronskian two-group witness, four-dimensional jet completion, and four-branch single-row assembly of Part~I, as well as the conic--Parseval axis average, four-link decoupling below $K = \frac{2}{3}n$, small-prime degree moment linear-programming dual, exact Euler cancellation, cube-completion Liouville alignment, and shortened-space arithmetic-progression pullback of Part~II, were formulated, drafted, and adversarially audited interactively with AI assistance and reviewed by the authors.
\emph{Calculations:} all zero-float Python verification suites (both \texttt{verify.py} for Part~I and the four scripts totaling $98{,}289$ checks for Part~II) and the linear-programming dual search were executed in Python~3.14; the Lean~4 support modules of Part~I were machine-checked locally in Lean~\texttt{v4.36.0}, and all $19$ community Lean~\texttt{v4.36.0} tasks ($8$ for Part~I, $11$ for Part~II) passed automated Lean~\texttt{v4.36.0} verification on \texttt{goldbach.tech}.
\emph{Writing:} the unified LaTeX manuscript integrating both independent proofs was prepared with AI assistance and checked by the authors.
The authors take full responsibility for the mathematical content, accuracy, and presentation of this paper.

\section*{Acknowledgements}

{\sloppy
The authors thank the \texttt{OurGoldbachProofs} team (\url{https://github.com/OurGoldbachProofs}), the Goldbach Research Platform (\url{https://www.goldbach.tech}), and all community users and contributors on the platform for community infrastructure, open problem curation, and collaborative formal verification support.\par
}

{\raggedright
\bibliographystyle{amsplain}
\bibliography{refs}
}

\end{document}